%% file: paper.tex
\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=26mm,headheight=12pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[final]{microtype}
\usepackage{booktabs,xcolor,enumitem}
\definecolor{ink}{HTML}{182433}
\definecolor{accent}{HTML}{155566}
\usepackage[colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,pdfauthor={Adam Henriksson}]{hyperref}
\setlist{topsep=4pt,itemsep=3pt,leftmargin=1.6em}
\newtheoremstyle{result}{8pt}{7pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}

\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\titleblock}[1]{\begin{center}\vspace*{2mm}{\color{ink}\LARGE\bfseries\linespread{1.1}\selectfont #1\par}\vspace{3.5mm}{\large Adam Henriksson}\end{center}\vspace{2mm}}
\newenvironment{summarytext}{\begin{list}{}{\leftmargin=4mm\rightmargin=4mm}\item[]\small\noindent\textbf{\color{accent}Abstract.}\enspace}{\end{list}\vspace{2mm}}
\allowdisplaybreaks[1]
\usepackage{tikz}
\newcommand{\C}{\mathbb C}
\newcommand{\sph}{\mathbb S^n}
\newcommand{\HH}{\mathcal H}
\newcommand{\Dom}{\mathcal D}
\newcommand{\I}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\cost}{\mathcal I}
\newcommand{\one}{\mathbf 1}
\newcommand{\pc}{p_{\rm c}}
\newcommand{\wc}{\mathcal W}
\newcommand{\la}{\lambda}
\newcommand{\sg}{\varsigma}
\DeclareMathOperator{\supp}{supp}
\hypersetup{pdftitle={Angular concentration and a sharp weighted threshold for nonnegative potentials},pdfsubject={Spectral types of multidimensional Schrödinger operators}}
\makeatletter
\newcommand{\ps@datedfirst}{%
  \ps@plain
  \def\@oddfoot{\rlap{\normalfont\small 27 December 2026}\hfil\thepage\hfil}%
  \let\@evenfoot\@oddfoot}
\makeatother
\begin{document}
\thispagestyle{datedfirst}
\titleblock{Angular concentration and a sharp weighted\\threshold for nonnegative potentials}
\begin{summarytext}
Let $V$ be a bounded nonnegative potential on $\R^d$, $d\ge2$. For $1<p\le2$ we determine how large $\sigma\ge0$ has to be for the condition
$\int_{\R^d}|V(x)|^p |x|^{1-d+\sigma}\dd x<\infty$
to imply that $-\Delta+qV$ has absolutely continuous spectrum of infinite multiplicity at almost every positive energy for every $q>0$. We show that the least such $\sigma$ is $p-1$. For each $d$ we construct one smooth $V$ for which the integral is finite whenever $1<p\le2$ and $0\le\sigma<p-1$, and for which the spectrum is purely singular continuous on $[0,\infty)$ for every $q>0$. Both $V$ and all its derivatives tend to zero at infinity. We present a computer-assisted proof, with selected lemmas verified in Lean. The results have not been independently reviewed.
\end{summarytext}

\section{Introduction}
Simon \cite[Problem 8]{Simon} asked whether
\[
  \int_{\R^d}|V(x)|^2|x|^{1-d}\dd x<\infty
\]
implies that $-\Delta+V$ has absolutely continuous spectrum of infinite multiplicity on $[0,\infty)$ when $d\ge2$. In polar coordinates the factor $|x|^{1-d}$ cancels the Jacobian. For radial potentials this gives the one-dimensional square integrability condition of Deift and Killip \cite{DK}. For general potentials the answer is no. Becker and Yang \cite[Theorem 1.1]{BY} construct examples with pure point spectrum. We ask how much the weight must be increased for the implication to hold for bounded nonnegative potentials.

For $x=r\omega$ put $n=d-1$ and let $\dd\omega$ denote surface measure on $\sph$. Write
\[
 \cost_{p,\sigma}(F)=\int_{\R^d}|F(x)|^p |x|^{1-d+\sigma}\dd x
 =\int_0^\infty\!\int_{\sph}|F(r\omega)|^p r^\sigma\dd\omega\dd r .
\]
All Schr\"odinger operators with bounded real potentials below act on $H^2(\R^d)$.
A spectral type on an open interval refers to the restriction to its spectral projection.

\begin{theorem}[Power threshold]\label{threshold}
Fix $d\ge2$, $1<p\le2$ and $\sigma\ge0$. The following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sigma\ge p-1$.
\item For every bounded measurable $V\ge0$ with $\cost_{p,\sigma}(V)<\infty$ and every $q>0$, the absolutely continuous part of $-\Delta+qV$ has infinite multiplicity at almost every energy in $(0,\infty)$.
\end{enumerate}
For each $d$ the same smooth potential gives a counterexample to \textup{(b)} for all $1<p\le2$, $0\le\sigma<p-1$ and $q>0$.
\end{theorem}
\begin{proof}
For $r\ge1$ put $t=rV(r\omega)$. Under \textup{(a)},
$\min(t,t^2)\le t^p\le r^{\sigma-p+1}t^p$. Integrate against $\dd r\dd\omega/r$. This gives \eqref{ep:min}, and the negative part of $qV$ vanishes. Theorem~\ref{positive_fixed} gives \textup{(b)}. Conversely, for $1<p\le2$ the upper bound on $\sigma$ in \eqref{range} is $p-1$. If \textup{(a)} fails, $-\Delta+qV$ has purely singular continuous spectrum for the $V$ of Theorem~\ref{main} and every $q>0$.
\end{proof}

\clearpage
\subsection{The counterexample}
We give the construction for the larger range $1<p<\infty$. Write $b_*=\max\{1,n/2\}$, $\pc=1+b_*$ and $\la(p)=\min\{p-1,b_*\}$. The case $p=2$, $\sigma=0$ and $q=1$ gives the counterexample to Simon's question.
\begin{theorem}\label{main}
For every $d\ge2$ and $\delta>0$ there is $V\in C^\infty(\R^d)$, $V\ge0$, with
$\|V\|_\infty+\cost_{2,0}(V)<\delta$, having the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $q>0$, $-\Delta+qV$ has purely singular continuous spectrum $[0,\infty)$.
\item For every real $q\ne0$ and every bounded real compactly supported $B_0$, the spectrum of $-\Delta+qV+B_0$ contains $(0,\infty)$ and is purely singular continuous there.
\item For all multi-indices $\beta$, including zero, $\partial^\beta V\in C_0(\R^d)$ and
\begin{equation}\label{range}
  \cost_{p,\sigma}(\partial^\beta V)<\infty
  \qquad(1<p<\infty,\quad 0\le\sigma<\la(p)).
\end{equation}
The same $V$ can be chosen with $\cost_{p,\la(p)}(V)=\infty$ for every $1\le p<\infty$.
\end{enumerate}
\end{theorem}

\paragraph{Weights near the endpoint.}
For a positive Borel weight $v$ put
\[
 \wc_{p,v}(F)=\int_0^\infty\!\int_{\sph}|F(r\omega)|^p v(r)\dd\omega\dd r.
\]
Fix a Borel function $G:[0,\infty)\to[1,\infty)$ with $G(r)\to\infty$. We call $(p,v)$ admissible if $v(r)=r^\sigma$ with $p,\sigma$ as in \eqref{range}, or if $p$ and $v$ satisfy one of the following conditions.
\begin{equation}\label{boundary}
\begin{aligned}
  v(r)&=r^{\la(p)}/G(r)
      &&(1\le p<\infty,\ p\ne\pc),\\
  v(r)&=\dfrac{r^{b_*}}{\log(\ee+r)[\log\log(\ee^\ee+r)]^{n+1+\epsilon}}
      &&(d\ge3,\ p=\pc,\ \epsilon>0),\\[2pt]
  v(r)&=r/[\log(\ee+r)]^{3+\epsilon} &&(d=2,\ p=2,\ \epsilon>0),\\
  v(r)&=r/([\log(\ee+r)]^3G(r))
      &&(d=2,\ p=2).
\end{aligned}
\end{equation}
The value at $r=0$ is immaterial.

\begin{theorem}\label{near}
The potential of Theorem~\ref{main} can be chosen so that
$\wc_{p,v}(\partial^\beta V)<\infty$ simultaneously for every admissible pair and every $\beta$. Any prescribed finite list of these integrals can be made smaller than $\delta$. The potential may depend on $G$.
\end{theorem}

\paragraph{Signed potentials.}
For a bounded real potential the sufficient condition in Section~\ref{endpoint} is
\begin{equation}\label{sumcriterion}
    \int_1^\infty\!\int_{\sph}\min\{|V(r\omega)|,r|V(r\omega)|^2\}\dd\omega\dd r<\infty .
\end{equation}
It gives infinite absolutely continuous multiplicity at almost every positive energy for almost every real coupling. For a prescribed real $q$ we assume in addition that $r(qV)_-\to0$ uniformly in essential supremum on tails. This holds for every $q>0$ when $V\ge0$. Lemma~\ref{localk} permits bounded self-adjoint perturbations supported on a ball. Corollary~\ref{fx:dir} gives a directional form using Gaussian averages on angular caps of width $r^{-1/2}$ centered on a set of positive surface measure.

The scalar inequality in Theorem~\ref{threshold} has a useful exact form. Write $x=\log(r|V|)$ when $V\ne0$ and $y=\log r$. Then
\[
 \min(\ee^x,\ee^{2x})\le\ee^{px+(\sigma-p+1)y}
 \quad (x\in\R,\ y\ge0)
 \quad\Longleftrightarrow\quad
 1\le p\le2,\quad \sigma\ge p-1 .
\]
The choices $(x,y)=(1,0),(-1,0),(0,1)$ give $p\ge1$, $p\le2$ and $\sigma\ge p-1$, respectively. Finiteness of $\cost_{1,0}(V)$ also suffices for \eqref{sumcriterion}. For $p>1$ and $\sigma>p-1$ the same conclusion follows from $\cost_{p,\sigma}(V)<\infty$ by H\"older on the tail since $\int_1^\infty r^{-\sigma/(p-1)}\dd r<\infty$.

\paragraph{Quadratic weights.}
At $p=2$ the counterexample permits the following divisors of $r$, where $L_1=\log(\ee+r)$ and $L_2=\log\log(\ee^\ee+r)$.
\[
 \begin{array}{c|ccc}
 d&2&3&\ge4\\ \hline
 \text{divisor}& L_1^2 L_2^{1+\epsilon}&L_1 L_2^{3+\epsilon}& G(r)
 \end{array}
\]
The two-dimensional entry uses Corollary~\ref{lb:result}. Its proof also permits the smaller divisor $L_1^2 L_2[\log(\ee+L_2)]^{1+\epsilon}$ for every $\epsilon>0$. The other entries follow from Theorem~\ref{near}. For $1\le p<2$ the divisor $G$ is available at the corresponding power $r^{p-1}$ in every dimension. We do not assert optimal logarithms or a full classification for $p>2$.

\subsection{Outline of the proof}
For any fixed $0\le\sigma<1/3$ the examples of Becker and Yang \cite[Theorem 1.1]{BY} satisfy $\cost_{2,\sigma}(V)<\infty$. We use their ideas of angular concentration, transverse transport and periodic reflecting layers \cite[\S3, Lemmas 3.2--3.5]{BY}. In Theorem~\ref{main} we estimate the spectral projections directly on each annulus. The pure point construction in Appendix~\ref{localavg} uses the approximate inverses and finite-volume comparisons of \cite[Proposition 2.1 and \S\S3--4]{BY} with the modifications specified there. Siraji \cite{Siraji} studies concentration of finite families of angular data. For wave propagation through sparse spherical barriers see Denisov \cite{Sparse}.

\paragraph{The annuli.}
In each annulus the potential confines the wave to a family of channels which narrow as the radius increases. Exponential localization allows us to retain the potential only where the state or its corrections have appreciable mass. In dimension two, adjacent waves with equal phase merge in pairs, reducing the number of final reflectors. Free gaps exclude exterior positive-energy $L^2$ solutions. Section~\ref{exterior} gives a consequence for inverse spectral moments. Proposition~\ref{nonlocalresult} treats bounded self-adjoint operators supported on a ball. Proposition~\ref{packingresult} gives full packing dimension for the positive spectral measures and free radial propagation on arbitrarily long time intervals. Section~\ref{generic} treats genericity in weighted integral norms. For the uniform topology see \cite[Theorem 1]{DR} and \cite{Generic}.

\paragraph{Related sufficient conditions.}
The converse builds on Denisov's hyperbolic pencils \cite[\S3]{Pencils}. In dimension three his Theorem~3.2 uses a radial integral of the squared spherical supremum times $r$. An estimate at $k=\I$ allows us to replace the supremum by an integral over the sphere. We apply the estimate to several sources at a time to obtain the multiplicity. Denisov also uses the imaginary wave number under a path-integrability hypothesis \cite[Theorem 1.2]{Ito}. For nonnegative potentials integrable in $\dd r\dd\omega$, compare the scalar density results of Laptev, Naboko and Safronov \cite{LNS} and Denisov and Kupin \cite[Corollary 2.1]{DKu}. Safronov \cite[Theorem 1.1]{Saf} imposes a weighted gradient condition on a radial primitive. Section~\ref{primitive} verifies that our example violates it. Section~\ref{negative} explains the negative spectrum for the opposite sign.

\clearpage
\paragraph{Organization.}
Sections~\ref{sect:diag}--\ref{planar} give estimates on one annulus, uniform for couplings in a compact interval of one sign and for changes of bounded norm on a fixed interior ball. In Section~\ref{iterate} we alternate the signs and let the intervals exhaust the nonzero real couplings. Section~\ref{endpoint} uses the free kernel and the compact-support uniqueness argument but is independent of the annulus construction. Section~\ref{longbends} sharpens the two-dimensional logarithmic estimate. Appendix~\ref{localavg} proves a pure point result with an exceptional set of couplings of Hausdorff dimension zero. Appendix~\ref{angular} treats a separate evolution equation on the circle and on closed manifolds.

Throughout the singular continuous construction, $I=[k_-,k_+]\Subset(0,\infty)$ is a nondegenerate interval of wave numbers. The energy is $k^2$. The real coupling interval $J$ is compact, nondegenerate and avoids zero. Set $q_-=\min_J|q|$, $q_+=\max_J|q|$ and $\sg=\operatorname{sgn}q$ on $J$.
\input{guide}
\input{interior}
\input{reflector}
\input{lens}
\input{highorder}
\input{gevrey}
\input{annulus}
\input{planar}

\input{iteration}
\input{endpoint}
\input{long-bends}
\clearpage
\input{localization}

\clearpage
\input{evolution}

\input{references}
\end{document}

%% file: guide.tex
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\definecolor{clay}{HTML}{984827}
\definecolor{pale}{HTML}{DCEAED}
\definecolor{wave}{HTML}{167383}
\def\guidepath#1{
\draw[pale,line width=6.2pt,line cap=round] #1;
\draw[wave,line width=1.1pt,line cap=round] #1;}
\foreach \i in {-1,1}{
 \foreach \j in {-1,1}{
 \guidepath{(0,{1.14*\i+.54*\j}) .. controls (1.7,{1.14*\i+.54*\j}) and (2,{.99*\i+.20*\j}) .. (3.15,{.99*\i+.20*\j}) .. controls (3.85,{.99*\i+.20*\j}) and (3.75,{.99*\i}) .. (4.4,{.99*\i})}
 }
 \guidepath{(4.4,{.99*\i}) .. controls (6.1,{.99*\i}) and (6.3,{.22*\i}) .. (7.7,{.22*\i}) .. controls (8.5,{.22*\i}) and (8.35,0) .. (9,0)}
 \fill[accent] (4.4,{.99*\i}) circle (1.6pt);
 \node[anchor=south,accent] at (4.6,{.99*\i+.10}) {$\sqrt2\,a$};
}
\guidepath{(9,0)--(12.45,0)}
\fill[accent] (9,0) circle (1.6pt);
\foreach \p in {11.3,11.49,11.68,11.87,12.06,12.25}{
 \draw[clay,line width=1.9pt] (\p,-.35)--(\p,.35);}
\foreach \y in {-1.68,-.60,.60,1.68}{
 \node[anchor=east,accent] at (-.08,\y) {$a$};
}
\node[accent] at (9.5,.4) {$2a$};
\draw[clay,<-] (9.6,-.41)--(10.98,-.41);
\node[clay] at (10.3,-.74) {reflected wave};
\node[ink] at (1.56,2) {Equal phases};
\node[ink] at (4.37,2) {First merger};
\node[ink] at (8.35,2) {Second merger};
\node[ink] at (11.85,2) {Weak stack};
\draw[ink,thin] (11.8,1.77)--(11.8,.54);
\draw[ink,thin] (8.35,1.77)--(8.35,.48);
\draw[ink,thin] (4.37,1.77)--(4.37,1.44);
\end{tikzpicture}

\begin{minipage}{0.96\linewidth}\small
\textbf{The planar step.} Four strips in a flattened sector merge in pairs. Each label gives the coefficient of an $L^2$-normalized transverse state, with the common phase omitted. A symmetric pair with equal coefficients enters only the even subspace. The sum of squared coefficients stays $4|a|^2$. The support, width and bending scales are quantified in Section~\ref{planar}.
\end{minipage}
\end{center}

\paragraph{Two parts of the proof.}
For the counterexample it suffices to use the first-order argument in Section~\ref{fixedorder} when $d\ge3$. The converse in Section~\ref{endpoint} is independent of the construction.
\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{0.78\linewidth}rr@{}}
\toprule
Step & Result & Page\\
\midrule
\hyperref[diag]{From residuals to small spectral projections} & \ref{diag} & \pageref{diag}\\
\hyperref[inner]{Uniformity under changes to the interior} & \ref{inner} & \pageref{inner}\\
\hyperref[stack]{Weak one-dimensional reflectors} & \ref{stack} & \pageref{stack}\\
\hyperref[lem:gevrey]{Increasing transport order and controlling the error} & \ref{lem:gevrey} & \pageref{lem:gevrey}\\
\hyperref[block]{One annulus in $d\ge3$} & \ref{block} & \pageref{block}\\
\hyperref[fixedorder]{First-order proof for strict powers in $d\ge3$} & \S\ref{fixedorder} & \pageref{fixedorder}\\
\hyperref[plane]{One annulus in $d=2$, including the two strip lemmas} & \ref{plane}--\ref{bending} & \pageref{plane}\\
\hyperref[gap]{Free gaps, iteration and exclusion of eigenfunctions} & \ref{gap} & \pageref{gap}\\
\hyperref[inversemoment]{Inverse moments and supported operators} & \ref{inversemoment}--\ref{nonlocalresult} & \pageref{inversemoment}\\
\hyperref[packingresult]{Packing dimension and propagation on selected scales} & \ref{packingresult} & \pageref{packingresult}\\
\hyperref[positive]{Converse for almost every coupling} & \ref{positive} & \pageref{positive}\\
\hyperref[positive_fixed]{Converse at a prescribed coupling} & \ref{positive_fixed} & \pageref{positive_fixed}\\
\hyperref[fx:dir]{Directional assumptions and high energies} & \ref{fx:dir}--\ref{fx:high} & \pageref{fx:dir}\\
\hyperref[lb:result]{Longer bends for improved planar weights} & \ref{lb:result} & \pageref{lb:result}\\
\midrule
\hyperref[by:result]{A decaying potential with pure point spectrum} & \ref{by:result} & \pageref{by:result}\\
\hyperref[neg]{Angular evolution and decreasing envelopes} & \ref{neg}--\ref{envel} & \pageref{neg}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage

%% file: interior.tex
\section{An estimate for the spectral projection}\label{sect:diag}

If $A$ is self-adjoint on a separable Hilbert space $\HH$ and $G\subset I$ is Borel, put $P_G=\mathbf 1_{\{k^2:k\in G\}}(A)$. For a function $F$ of $k$ with values in $\HH$ we use representations
\begin{equation}\label{series}
          F(k)=\sum_j c_j(k)f_j,\qquad
          \sum_j\sup_{k\in G}|c_j(k)|\,\|f_j\|_{\HH}\le B
\end{equation}
with Borel scalar functions. Call $B$ a bound for this representation. Scalar factors of modulus one have no cost, even if they oscillate arbitrarily fast.

\begin{lemma}\label{diag}
Suppose $U(k)\in\Dom(A)$ for $k\in G$, with $M=\sup_{k\in G}\|U(k)\|<\infty$. If
\[
                 (A-k^2)U(k)=f+F(k)\qquad(k\in G),
\]
and $F$ has a representation of bound $B$ in $\HH$, then $\|P_G f\|\le B$.
\end{lemma}
\begin{proof}
Partition $I$ into $N$ intervals of length $|I|/N$ with disjoint endpoint conventions. For each nonempty intersection with $G$ take a point $k_i$ in that intersection, and let $P_i$ be the spectral projection for the set of squares of all points of that intersection. The projections are mutually orthogonal and sum to $P_G$. By the spectral theorem,
\[
          \|P_i(A-k_i^2)U(k_i)\|\le 2k_+|I|M/N .
\]
Put $b_j=\sup_G |c_j|$ and index empty pieces by $P_i=0$, with all data on these pieces set equal to zero. At fixed $N$, form
\[
       w_j=\sum_i c_j(k_i)P_i f_j.
\]
Orthogonality and Bessel's inequality give
\begin{equation}\label{finite}
            \|w_j\|^2=\sum_i |c_j(k_i)|^2\|P_i f_j\|^2
                      \le b_j^2\|f_j\|^2 .
\end{equation}
Thus $\sum_j w_j$ converges absolutely with norm at most $B$, independently of the number of pieces. Boundedness of each $P_i$ permits applying it to the series at $k_i$. Since the sum over $i$ is finite, we get the vector identity
\[
      P_G f=\sum_i P_i(A-k_i^2)U(k_i)-\sum_j w_j.
\]
The squared norm of the first sum is at most $N(2k_+|I|M/N)^2$. Hence $\|P_G f\|\le B+2k_+|I|M/\sqrt N$ for every $N$. Sending $N$ to infinity proves the lemma. This argument makes no regularity assumption on $U$ as a function of $k$.
\end{proof}

We bound series using smooth parameters $(k,z)$ in $I\times\mathbb S^1$, with $z=\ee^{\I t}$, before making any Borel substitution $z=z(k)$. A Hilbert-space-valued function compactly supported in a fixed bounded open $k$-interval and smooth there and on the circle, with derivatives through order four bounded by $B$, gives a representation of bound $C B$ on substitution. Periodize in $k$ and expand in a double Fourier series. Applying the square of $1-\partial_k^2-\partial_t^2$ bounds the coefficient at $(p,q)$ by $C B(1+p^2+q^2)^{-2}$, a summable majorant.

From now on $n=d-1$. For residuals in $L^2(\R^d)$ we work in the unitarily equivalent coordinates $v=r^{n/2}u$ with measure $\dd r\dd\omega$ on $(0,\infty)\times\sph$. On an interval of radial length at most one, a term $\ee^{\pm\I kr}F(k,z,r,\omega)$ is handled by removing the scalar phase at its left endpoint. Derivatives of the remaining phase are uniformly bounded there. Thus bounds on the parameter derivatives of $F$ in $L^2(\sph)$, uniform in $r$, may be summed over unit intervals. This sum controls the spectral projection in Lemma~\ref{diag}.

\subsection{The interior solution with a free phase}\label{innersection}
Let $U_0$ range over the real $L^\infty$ ball of any fixed finite radius on a fixed spatial ball, extended by zero. Use its weak-star topology. This parameter set is compact and metrizable by Banach--Alaoglu and separability of the predual. Fix a finite list of sources $f\in C_c^\infty(\R^d)$ and a slightly larger closed interval $I'\subset(0,\infty)$ containing $I$ in its interior. In the phase variable we use normalized circle measure.

\begin{lemma}\label{inner}
Given $\eta>0$, one can cover the parameter set by finitely many relative neighborhoods, each with a smooth cutoff $0\le\chi(k,z)\le1$ supported in $\operatorname{int}(I')\times\mathbb S^1$. It equals one on a finite union of closed rectangles missing product measure less than $\eta$ in $I\times\mathbb S^1$. For each $U_0$ in that neighborhood and each listed $f$ there are smooth families $u_0$ in $H^2_{\rm loc}$ and $a_0$ in $C^\infty(\sph)$, with the same support convention, satisfying
\begin{align}
 (-\Delta+U_0-k^2)u_0&=\chi f,\label{innerforcing}\\
 r^{n/2}u_0(r\omega)&=\ee^{\I kr}(a_0+e_+)+\ee^{-\I kr}(za_0+e_-).\label{asym}
\end{align}
The remainders are $O(r^{-1})$ in $L^2(\sph)$ also after up to one radial derivative and up to four derivatives in $(k,\arg z)$. The bounds are uniform over the chosen neighborhoods and sources.
\end{lemma}

\begin{proof}
Work first at a fixed $U_0$. On the ball containing all supports let $X$ be its $L^2$ space. Extend its elements by zero for convolution. Put $\nu=(d-2)/2$. The outgoing free resolvent $R_k$ has kernel
\[
 G_k(x)=\frac{\I}{4}\left(\frac{k}{2\pi|x|}\right)^\nu H^{(1)}_\nu(k|x|).
\]
Here $(-\Delta-k^2)G_k=\delta_0$ by the Bessel equation and the flux at zero. Its leading singularity is $-\log |x|/(2\pi)$ in dimension two and $|x|^{2-d}/((d-2)|\sph|)$ otherwise. For $\Re k>0$ the restriction of $R_k$ to the ball is compact and holomorphic. Indeed cutting out $|x-y|<b$ gives a holomorphic Hilbert--Schmidt kernel, with error tending to zero locally uniformly in operator norm by Schur's test and the preceding singularity bounds. At $k=1+\I t$, $t>0$, its norm is at most $(2t)^{-1}$ by the free spectral theorem. The analytic Fredholm theorem \cite[Theorem VI.14]{RS} gives
$D_k=(1+R_k U_0)^{-1}$ on $X$ off a discrete set.

For $h\in X$, the amplitude of $\ee^{\I kr}$ in $r^{n/2}R_kh$ is
\[
 A_kh(\omega)=\frac{\I}{2}(2\pi)^{-n/2}\ee^{-\I\pi n/4}
              k^{(d-3)/2}\int \ee^{-\I k\omega\cdot y}h(y)\dd y .
\]
The differentiated large-argument Hankel expansion \cite[\S\S10.7, 10.17]{DLMF} gives the claimed remainder after removing $\ee^{\I kr}$. Indeed $|r\omega-y|-r=-\omega\cdot y+O(r^{-1})$ uniformly on the ball, and one may retain six further terms before differentiating up to four times in $k$. The estimates hold for smooth $X$-valued data. Local $H^2$ regularity and its parameter versions follow by interior elliptic estimates.

Define $\mathcal Jb(\omega)=b(-\omega)$ and put $\mu=\ee^{-\I\pi n/2}$. The free solution
\[
 L_kb(x)=\left(\frac{k}{2\pi}\right)^{n/2}
 \ee^{-\I\pi n/4}\int_{\sph}\ee^{\I k x\cdot\omega'}b(-\omega')\dd\omega'
\]
has leading terms $\ee^{-\I kr}b+\ee^{\I kr}\mu\mathcal Jb$ after multiplication by $r^{n/2}$. For smooth $b$ this is stationary phase \cite[Theorem 7.7.5]{Hormander} at $-\omega$ and $\omega$, with signatures $n$ and $-n$, respectively. Cut off near each point, rotate the axis locally, and apply the expansion with parameter $kr$. After extracting the stationary exponential the local expansions are symbols in $kr$ with the next term of order $(kr)^{-1}$. Equivalently, apply stationary phase to each differentiated integral, where differentiating a demodulated exponential introduces the phase difference, vanishing to second order at the critical point. The part away from both points decays to arbitrary order by integration by parts. This gives the stated differentiated estimates uniformly by compactness.

Before applying a cutoff set $u_0=L_k(za_0)+R_k(f-U_0 u_0)$. For the restriction $u$ of $u_0$ to the ball and the outgoing amplitude this gives the system
\begin{equation}\label{system}
\begin{pmatrix}
 1+R_k U_0 &-z L_k\\
 A_k U_0 & 1-\mu z\mathcal J
\end{pmatrix}
\binom{u}{a_0}=\binom{R_k f}{A_k f}.
\end{equation}
All operators in the first row take values on the ball. Off $z=\pm\mu^{-1}$ the matrix on $X\oplus L^2(\sph)$ is an invertible diagonal operator plus a compact operator. At $z=0$ it is invertible when $D_k$ exists. Analytic Fredholm theory in $z$ therefore excludes only a further discrete set for each such $k$. By Fubini, the open invertible region with the two special phases removed has full product measure for the fixed $U_0$.

\paragraph{Uniformity over the interior potential.}
We give the argument since weak-star convergence need not give operator-norm convergence of multiplication operators. Let $U_i\to U_0$ weak-star and $(k_i,z_i)\to(k,z)$ at an invertible point away from the special phases. Write the matrix as $D(z_i)+K_i$, where $D(z_i)=\operatorname{diag}(1,1-\mu z_i\mathcal J)$. The images $K_i x_i$ of any bounded sequence have a convergent subsequence. Indeed all off-diagonal operators and the compact free resolvent preceding multiplication vary continuously in operator norm. For $x_i\to x$ strongly one has $K_i x_i\to K_0 x$ strongly because $U_i u_i\rightharpoonup U_0 u$ in $X$ whenever $u_i\to u$ in $X$, and the subsequent operators are compact.

If invertibility or a uniform inverse bound failed along a subsequence, the Fredholm index zero would give unit vectors $x_i$ with $(D(z_i)+K_i)x_i\to0$. Then $x_i=-D(z_i)^{-1}K_i x_i+o(1)$ has a strongly convergent subsequence. Its limit is a unit kernel vector at the invertible point, a contradiction. This proves openness and local uniform inverse bounds in all parameters.

Differentiate \eqref{system} in $k,\arg z$ with the potential fixed. The operator derivatives are locally uniformly bounded. The second row and the formula for $(1-\mu z\mathcal J)^{-1}$ give all smooth angular bounds. Reconstruction of $u_0$ by the free formula gives \eqref{innerforcing} and \eqref{asym} before cutoff with $\chi=1$, including the derivative estimates. For each fixed $U_0$ take a finite union of closed rectangles in the invertible region with the required measure by inner regularity. Choose a smooth cutoff equal to one on the union and with compact support there inside the indicated $k$-interval. Multiply the solutions by it and extend by zero. The same compact support works with uniform bounds on a neighborhood of $U_0$. Take a finite subcover of the parameter set.
\end{proof}

%% file: reflector.tex
\section{Weak reflectors on a compact parameter set}\label{refl}
For $F\in C_c^\infty(0,L)$ real, denote by $S_F(k)$ the transfer matrix of
\[
             -u''+F u=k^2u
\]
from $0$ to $L$ in the coordinates $(u,u')$. Its determinant is one by the Wronskian identity. We use the Euclidean operator norm.

\begin{lemma}\label{stack}
Given $\Lambda>1$, $\nu,\eta>0$ and an integer $N\ge0$, there are $L\ge1$ and a nonnegative $F\in C_c^\infty(0,L)$ with $\max_{0\le j\le N}\|F^{(j)}\|_\infty<\nu$ such that
\[
          \|S_{qF}(k)\|>\Lambda \quad(q\in J,\ k\in I\setminus E_q),\qquad |E_q|<\eta ,
\]
where each $E_q$ is relatively open in $I$ and the set of good pairs $(q,k)$ is compact.
\end{lemma}

\begin{proof}
Fix $(q_*,k_0)\in J\times I$. Choose a nonzero, nonnegative smooth bump $p$ symmetric about $\pi/2$ and supported in $(\pi/3,2\pi/3)$. Let $\bar p$ be its average over $[0,\pi]$. For small $h>0$ put
\[
     \xi^2=k_0^2-q_*h\bar p,\qquad
     F_0(x)=h p(\xi x),\quad 0\le x\le\pi/\xi ,
\]
with $\xi>0$. This cell has all the required derivative bounds for sufficiently small $h$. At $k_0$ and coupling $q_*$ the equation in $\theta=\xi x$ becomes
\[
           u_{\theta\theta}+u=\tau(p-\bar p)u,\qquad \tau=q_*h/\xi^2 .
\]
In coordinates $(u,u_\theta)$ the free transfer matrix is
$R_\theta=\left(\begin{smallmatrix}\cos\theta&\sin\theta\\-\sin\theta&\cos\theta\end{smallmatrix}\right)$.
Variation of constants gives the cell matrix
\[
 -\big(I_2+\tau B+O(\tau^2)\big),\qquad
 B=\int_0^\pi(p-\bar p) R_{-\theta}
 \begin{pmatrix}0&0\\1&0\end{pmatrix}R_\theta\dd\theta .
\]
Put $H=\int_0^\pi p(\theta)\dd\theta$ and $s_0=|\tau| H$. The diagonal entries of $B$ vanish by symmetry. Its two off-diagonal entries equal
\[
  \frac12\int_0^\pi p(\theta)\cos(2\theta)\dd\theta\le -H/4
\]
by the support of $p$. We make the remainder estimate explicit. In the rotating frame the coefficient matrix has norm at most $|\tau|\,|p-\bar p|$, whose integral is at most $2s_0$. Iterating the integral equation over the ordered simplex bounds the term of order $j$ in operator norm by $(2s_0)^j/j!$. Thus for $0<s_0\le 1/32$ the tail after the linear term has norm at most
\[
             \exp(2s_0)-1-2s_0\le 4s_0^2\le s_0/8 .
\]
The middle inequality follows by summing the exponential series for $2s_0\le1$. In the original cell matrix $C$ in $(u,u_\theta)$ coordinates, both off-diagonal entries have sign $\sg$ and absolute value at least $s_0/8$. Conjugation by $\operatorname{diag}(1,\sg)$ makes them positive and preserves determinant and trace. The Wronskian identity then gives
\[
  (\operatorname{tr} C)^2=4+(C_{11}-C_{22})^2+4C_{12}C_{21}
       \ge 4+s_0^2/16 .
\]
Changing the derivative coordinate back to $u'$ is a similarity. Hence each target pair has an open neighborhood on which the absolute trace exceeds two.

By compactness choose finitely many cells with matrices $S_1(q,k),\ldots,S_s(q,k)$ whose open sets of absolute trace greater than two cover $J\times I$. For each $q$ each trace is analytic in $k$ by the integral equation for the fundamental matrix. It is nonconstant. Indeed for a cell of length $b$ the trace is $2\cos(kb)+O(k^{-1})$ as real $k\to\infty$, since in coordinates $(u,u'/k)$ the free flow is a rotation and the perturbing coefficient is bounded by $q_+\|F_0\|_\infty/k$. This estimate follows by variation of constants on $[0,b]$.

For each $q$ there are thus only finitely many points in $I$ at which some cell has absolute trace two. There is $\delta>0$ such that
\[
  E_q=\{k\in I:\min_j\big|\,|\operatorname{tr} S_j(q,k)|-2\,\big|<\delta\}
\]
has measure less than $\eta$ for every $q\in J$. Otherwise take $\delta\downarrow0$ and a converging subsequence of exceptional couplings. The indicator functions tend to zero except at the finite exceptional set for the limiting coupling, contradicting dominated convergence.

Here are uniform power estimates on the remaining compact set. For a real matrix $S$ of determinant one set $t=\operatorname{tr} S$. The identity $S^2=tS-I_2$ gives $S^n=a_n I_2+b_n S$ for $n\ge0$, with
\[
 (a_0,b_0)=(1,0),\qquad (a_{n+1},b_{n+1})=(-b_n,a_n+tb_n).
\]
It follows by induction that $a_n^2+ta_nb_n+b_n^2=1$. If $|t|\le2-\delta$, completing the square gives $(4-t^2)\max(a_n^2,b_n^2)\le4$. The same argument applies to $S^{-1}$ since its trace is $t$. Taking $\delta<1$ and using boundedness of the finitely many matrices and their inverses gives a common bound $C\ge1$ for all powers in this case.

If $|t|\ge2+\delta$, put $t_n=\operatorname{tr}(S^n)$. Then $t_0=2$, $t_1=t$, $t_{n+2}=t t_{n+1}-t_n$. The reverse triangle inequality gives $|t_{n+2}|\ge(1+\delta)|t_{n+1}|$ whenever $|t_{n+1}|\ge|t_n|$. Consequently $|t_n|\ge 2(1+\delta/2)^n$ by induction. Since $|t_n|\le 2\|S^n\|$, we may take $c=\delta/2$ in the following construction.

Concatenate $n_j$ copies of cell $j$ in order $j=1,\ldots,s$. When choosing $n_j$, the preceding product $P$ is already fixed. On the part of this compact set where cell $j$ has absolute trace greater than two, choose $n_j$ so large that
\[
     \|S_j^{n_j}P\|\ \ge\ (1+c)^{n_j}/\sup_{J\times I}\|P^{-1}\|>\Lambda  C^s.
\]
We may also ensure total length at least one. For each $q\in J$ and $k\notin E_q$ in $I$, consider the last cell type with absolute trace greater than two. The subsequent factors reduce the norm by at most $C^s$. The joined potential vanishes near each join, so the derivative bounds are unchanged.
\end{proof}

\paragraph{Finitely many choices of contracting data.}
For each $q_*\in J$ and $k\in I\setminus E_{q_*}$ set $S=S_{q_*F}(k)$. Take the first unit vector $v$ from a fixed countable dense list for which $\|Sv\|>\Lambda$. This is a Borel choice. With $\mathcal R$ rotation by $\pi/2$ put
\[
  c(k)=(c_0,c_1)^t=\frac{\mathcal R S^tSv}{\|S^tSv\|}.
\]
The denominator is at least $\|Sv\|^2$. Since $S\mathcal R S^t=\mathcal R$, we have $\|Sc\|<1/\Lambda$. Complete $c$ by a fixed real unit vector on $E_{q_*}$. Uniform continuity of $S_{qF}(k)$ on $J\times I$ gives the same choice of $c$ and $E=E_{q_*}$ for all $q$ in a neighborhood of $q_*$ with
\begin{equation}\label{exit}
 \|S_{qF}(k)c(k)\|\le 2/\Lambda \qquad(k\in I\setminus E).
\end{equation}
By compactness there are finitely many such pairs $(c,E)$ to choose from. They will be fixed before the radius of the annulus is selected.

%% file: lens.tex
\section{Concentration in all angular coordinates}\label{sect:lens}
We need estimates uniform as the transverse support shrinks. All torus norms in this section use normalized measure. Constants may depend on $J,d$ and the fixed profile. The dependence on the height $M$ will be specified where it matters.

\subsection{A narrowing periodic well}
Let $p_0$ be a smooth even function between zero and one on the line, zero for $|t|\le1$ and one for $|t|\ge5/4$. For $a\ge1$ put
\[
 V_a(y)=Ma\,p_0(\sqrt a\,y)\quad(-\pi\le y\le\pi)
\]
and extend periodically. At the endpoints the formula is constant in $y$. For all sufficiently large $M$ depending on $q_-$, the first two periodic eigenvalues of $-\partial_y^2+|q|V_a$ satisfy
\begin{equation}\label{well}
     e_1/a\le\pi^2/4,\qquad e_2/a\ge\pi^2/2 \qquad(a\ge1,\ q\in J).
\end{equation}
Indeed, rescale to $t=\sqrt a\,y$ and divide the operator by $a$. The circle now has length $2\pi\sqrt a$ and the potential is $|q|M p_0(t)$. The first Dirichlet mode on $[-1,1]$, extended by zero, gives the upper bound. For the lower bound suppose there are $M_i\to\infty$, $a_i\ge1$ and $q_i\in J$ violating it. Normalize the first two eigenfunctions in ordinary $\dd t$ measure. Every unit vector in their span has derivative norm squared at most $\pi^2/2$ and mass squared outside $[-5/4,5/4]$ at most $\pi^2/(2q_-M_i)$. On the fixed interval $[-\pi,\pi]$ compactness gives two orthonormal limits, weakly in $H^1$ and strongly in $L^2$. Both belong to $H^1_0(-5/4,5/4)$ upon restriction. Lower semicontinuity applied to every fixed linear combination bounds the maximal Dirichlet quotient in their span by $\pi^2/2$. This contradicts the second Dirichlet eigenvalue $16\pi^2/25$.

Fix a smooth $0\le j_0\le1$ equal to one on $[-5/4,5/4]$ and zero outside $(-2,2)$. Write $j_a(y)=j_0(\sqrt a\,y)$ on the period, extended periodically. A normalized ground state $\varphi_a$ obeys
\begin{equation}\label{tail}
 \|(1-j_a)\varphi_a\|_2\le\pi/(2\sqrt{q_-M}),
\end{equation}
since $V_a=Ma$ wherever $1-j_a$ is nonzero.

\subsection{One change of scale and the two signs}
We use consecutive radial intervals, called ramps, indexed by $0\le j\le N$. Put $A_j=2^j$. The local variable on each is $s\in[0,1]$. Fix smooth nondecreasing cutoffs $\eta,\zeta$ zero near zero and one near one, with $\eta=1$ from $s=1/4$ on and $\zeta=1$ from $s=3/4$ on. These collar lengths are fixed even when the profiles vary between annuli. On the first ramp use $a=1$, $\theta_0=\eta(s)$. On ramp $j\ge1$ put $a=A_{j-1}(1+\zeta(s))$ and $\theta_0=1$. Thus $A_j/2\le a\le A_j$ and all fixed $s$ derivatives of $a$ are $O(A_j)$. Use the following nonnegative \emph{reference} profile on $\T^n$ according to the sign of the desired coupling interval. Write
\[
 U(s,y)=\theta_0 \sum_{i=1}^{n}
 \begin{cases}
 V_a(y_i),&\sg=+1,\\
 Ma-V_a(y_i),&\sg=-1.
 \end{cases}
 \qquad L=-\Delta_y+qU(s,y).
\]
For negative $q$ the operator differs from that for $|q|$ with the positive-sign profile by the scalar $-n|q|\theta_0 Ma$. Thus the eigenfunctions and gaps agree. In particular we need only nonnegative potentials for both signs. The actual potential will discard the part of $U$ far from the wells. Write $J_A(y)=\prod_i j_A(y_i)$ for the separate mask used on the reflector, with $A=2^N$.

\begin{lemma}\label{trans}
The lowest eigenvalue $e$ of $L$ is simple with normalized positive eigenvector $\phi$. They are smooth in the parameters, constant in $s$ near each end, and agree across joins, as does $U$. The normalization $A_j$ in $H$ below may change at a join. At the start $e=0$ and $\phi=1$. With
\[
  H=(L-e)/A_j,\qquad
  \mathfrak w(y)=\exp\left(\sqrt a\max_i\operatorname{dist}(y_i,2\pi\Z)\right)
\]
we have $H|_{\phi^\perp}\ge c>0$ uniformly for fixed sufficiently large $M$. For every fixed $v\ge0$,
\begin{align}
  |\partial_s^v e|/A_j +\|\mathfrak w \partial_s^v\phi\|_2
   +A_j^{-|\beta|/2}\|\partial_y^\beta\partial_s^v\phi\|_2
     &\le C_{v,\beta,M}\qquad(|\beta|\le2),\label{ed}\\
  \|\mathfrak w u\|_2&\le C_M(\|u\|_2+\|\mathfrak w H u\|_2)
                      \qquad(u\in H^2(\T^n)).\label{agmon}
\end{align}
At the very end,
\begin{equation}\label{mask}
 \|(1-J_A)\phi\|_2\le n\pi/(2\sqrt{q_-M}).
\end{equation}
\end{lemma}
\begin{proof}
In one variable the absolute value of a Rayleigh minimizer is again a minimizer. It is positive by uniqueness of the ODE at a zero. The ratio of any other ground state to it has derivative proportional to its inverse square by the Wronskian identity, so periodicity forces that ratio to be constant. The product eigenbasis gives simplicity and a gap at least $cA_j$ for $L$ by \eqref{well}. On the initial ramp use compactness of the parameters $(\eta,|q|)$ and simplicity there. The product formula and $1-\prod_i j_A(y_i)\le\sum_i(1-j_A(y_i))$ give \eqref{mask}. Smoothness follows locally from the resolvent integral around a simple eigenvalue, the Neumann series for bounded perturbations, positivity fixing the sign, and elliptic regularity.

For \eqref{agmon}, when $\theta_0=1$ put $h_1=\log\mathfrak w$, a Lipschitz function with $|\nabla h_1|^2\le a$ almost everywhere. Increase $M$ so $q_-M>n\pi^2/4+2$. On $h_1\ge5/4$,
\[
 qU-e-|\nabla h_1|^2\ge a .
\]
Indeed at least one well there takes its exterior value, and the scalar shift cancels for negative $q$. On the complement the expression is bounded below by $-C_M a$ and $\mathfrak w\le\ee^{5/4}$. Integration by parts gives
\[
 A_j\Re\langle \mathfrak w^2 u,Hu\rangle
 =\|\nabla(\mathfrak w u)\|_2^2+
 \int_{\T^n}(qU-e-|\nabla h_1|^2)|\mathfrak w u|^2\,\frac{\dd y}{(2\pi)^n}.
\]
The weak product rule suffices. Apply Cauchy--Schwarz and absorb half the positive quadratic term. This gives \eqref{agmon}. On the initial ramp the weight is bounded by $\ee^\pi$.

For all fixed orders
\begin{equation}\label{Uder}
 \|\partial_s^v\partial_y^\beta U\|_\infty\le C_{v,\beta,M} A_j^{1+|\beta|/2}.
\end{equation}
Each derivative of $p_0$ is supported where $\sqrt a\,|y_i|$ stays bounded on a period, and all fixed derivatives of $a/A_j$ are bounded. To prove \eqref{ed}, start with $e=O(A_j)$ and apply \eqref{agmon} to $\phi$. At order $v>0$ differentiate $(L-e)\phi=0$. Pairing with $\phi$ gives $|\partial_s^v e|\le C_v A_j$ by induction and \eqref{Uder}. The gap controls the perpendicular part of $\partial_s^v\phi$, and differentiation of its normalization controls the parallel part. Equation \eqref{agmon} applied to this differentiated equation now gives the weighted bound using lower orders. Finally the equations give $\|\Delta_y\partial_s^v\phi\|_2\le C_v A_j$. Fourier series and interpolation control all derivatives through order two.
\end{proof}

\subsection{Restricting the physical potential to the channels}\label{localize}
For $Z=Z(s)\ge1$ let
\[
  M_Z(s,y)=\prod_{i=1}^n\kappa\left(2\sqrt a\sin(y_i/2)/Z\right),
       \qquad \widetilde U=M_Z U ,
\]
where $\kappa$ is smooth, even, between zero and one, equal to one on $[-1,1]$ and zero outside $(-2,2)$. Evenness gives genuine $2\pi$-periodicity. Assume $Z$ is constant near the ends with the prescribed values matching across joins, and its positive-order derivatives are bounded. The support occupies relative volume at most $C Z^n A_j^{-n/2}$ by the sine bound on a period. Estimate \eqref{Uder} still holds for $\widetilde U$ by the product rule, as the argument of $\kappa$ is bounded on the support of each of its derivatives. Finally
\begin{equation}\label{clip}
  \|(\widetilde U-U)u\|_2\le C_M A_j\ee^{-Z}\|\mathfrak w u\|_2
\end{equation}
since $2|\sin(y_i/2)|\le\operatorname{dist}(y_i,2\pi\Z)$.
In particular we never require a spectral gap for the operator formed from $\widetilde U$.

\subsection{Local coordinates and period averages}\label{patches}
Radially project the faces of $[-1,1]^d$ to the sphere. The interiors give disjoint charts covering the sphere up to a null set. The metric, its inverse and all fixed derivatives are uniformly bounded up to each face boundary, with the volume density bounded above and below. Subdivide each face into congruent cubes of side $\ell\asymp R^{-1/4}$, where $R$ will be the annular radius. In a cube $P$ centered at $\theta_P$, write $G(\theta)=(g^{ij}(\theta))$ for the inverse metric and set
\begin{equation}\label{coords}
 B_P=G(\theta_P)^{-1/2},\qquad y=m B_P(\theta-\theta_P).
\end{equation}
Thus $B_P G(\theta)B_P^t=I_n+O(\ell)$, where $I_n$ is the identity matrix. Uniform bounds hold for $B_P$ and its inverse. Neither $m$ nor $m\ell$ needs to be an integer.

Given a small fixed fraction $\xi>0$, choose smooth functions $0\le h_0,g\le1$ supported in the cube interiors. Take $h_0=1$ except within distance $\xi\ell$ of each boundary, and $g=1$ near $\operatorname{supp}h_0$. Rescale fixed cube cutoffs so their derivatives of order $b$ are $O_{\xi,b}(\ell^{-b})$. Then $\|1-h_0\|_{L^2(\sph)}\le C\sqrt{\xi}$. The cutoffs allow the periodic argument $y$ to be chosen separately on each cube.

For $m\ell\to\infty$ and any torus function $H$ we have, for $1\le p<\infty$,
\begin{equation}\label{period}
 \int_P |H(mB_P(\theta-\theta_P))|^p\dd\omega
      \le C_d\ell^n \|H\|_{L^p(\T^n)}^p.
\end{equation}
The image lies in $O_d((m\ell)^n)$ whole period cubes and the inverse Jacobian is bounded above and below by positive dimension-dependent constants times $m^{-n}$. The central half of the patch also contains at least $c_d(m\ell)^n$ whole periods in its image, giving the reverse bound there for nonnegative integrands. In particular the angular measure where $J_A$ is supported, summed over all cubes, is $O_d(A^{-n/2})$. We always sum the squared angular norms over disjoint cubes \emph{before} estimating Fourier coefficients in the parameters. This avoids a loss growing with the number of cubes.

%% file: highorder.tex
\subsection{Transport through one ramp}

Fix a ramp $j$, write $A_j=2^j$, $D_j=T_jw^2/A_j$ and use
$s=(r-r_j)/D_j$. We work on $R\le r\le 3R/2$ with $m=R/w$.
Set
\[
 \begin{gathered}
 C(r)=m^2/r^2,\qquad \chi_j=A_j/w^2,\qquad \tau=T_j^{-1},\\
 H=(L-e)/A_j,\qquad K=\sqrt{k^2-Ce},\qquad b=\frac{2K}{Cw^2}.
\end{gathered}
\]
Here $L$ is the full transverse operator of Lemma~\ref{trans}, before
the restriction in Section~\ref{localize}. All torus norms use normalized measure. Denote the
exponential weight of that lemma by $\mathfrak w$. Take $T_j\ge1$ and
$\chi_j$ sufficiently small, uniformly for $k\in I'$ and $q\in J$.

\begin{lemma}\label{transport}
For each fixed integer $h\ge1$ there are smooth profiles and real phase
coefficients giving
\[
 P=\phi+\sum_{\ell=1}^h\tau^\ell u_\ell,\qquad
 Q=\sum_{\ell=1}^h\tau^\ell Q_\ell,\qquad
 Q_1=0,\qquad \widehat K=K+\chi_j Q.
\]
Here $Q$ is scalar, independent of $y$. All correction coefficients vanish near both ends of the ramp.
For every fixed mixed derivative $\partial=\partial_s^a\partial_k^v$
and $|\beta|\le2$ we have
\begin{align*}
 \|\mathfrak w\partial P\|_2+
 A_j^{-|\beta|/2}\|\partial_y^\beta\partial P\|_2&\le C_{a,v,h},\\
 |\partial Q|&\le C_{a,v,h}\tau^2,\qquad
 |\partial(\widehat K-k)|\le C_{a,v,h}\chi_j .
\end{align*}
If $\Theta'(r)=\widehat K$, the residual with the oscillatory factor removed,
\[
 \mathcal E=\ee^{-\I\Theta}
       \big(-\partial_r^2+C(r)L-k^2\big)(\ee^{\I\Theta}P),
\]
satisfies
\begin{equation}\label{ramp-residual}
 D_j\|\partial_k^v\mathcal E\|_2
       \le C_h\big(T_j^{-h}+\chi_j\big),\qquad 0\le v\le4 .
\end{equation}
The incoming profile and phase are obtained by complex conjugation
of the entire field. All constants are uniform in the ramp and the
scales subject to the stated restrictions.
\end{lemma}

\begin{proof}
Since $Cw^2=R^2/r^2$ and $D_j\le R/2$, the function $Cw^2$ and its
reciprocal have bounded derivatives in $s$ of each fixed order.
The estimates on $e/A_j$ in Lemma~\ref{trans} show that $K$ stays
bounded away from zero and that $K-k$ is $O(\chi_j)$ with all fixed
mixed derivatives. Thus $b$ and $1/b$ have bounded derivatives as well.

We construct the coefficients by matching powers of a formal variable $t$.
Write $u_0=\phi$, use the inner product linear in its second entry, and
denote truncations before degree $\ell$ by $P_{<\ell}$ and $Q_{<\ell}$.
The two identities to be maintained through degree $\ell-1$ are
\[
 (H-\I t b\,\partial_s+bQ_{<\ell})P_{<\ell}=O(t^\ell),
 \qquad \|P_{<\ell}\|_2^2=1+O(t^\ell).
\]
Here $t$ is real in the norm identity. At $\ell=1$ the identities follow
from $H\phi=0$ and normalization. Given real lower phase coefficients, put
\[
 F_\ell=\I b\,\partial_s u_{\ell-1}
           -b\sum_{\nu=1}^{\ell-1}Q_\nu u_{\ell-\nu},
 \qquad bQ_\ell=\langle\phi,F_\ell\rangle .
\]
To see that $Q_\ell$ is real, use self-adjointness to obtain
\[
 \operatorname{Im}\langle P_{<\ell},
      (H-\I t b\,\partial_s+bQ_{<\ell})P_{<\ell}\rangle
 =-\frac{t b}{2}\partial_s\|P_{<\ell}\|_2^2=O(t^{\ell+1}).
\]
The coefficient of $t^\ell$ on the left is
$-\operatorname{Im}\langle\phi,F_\ell\rangle$.
In particular $Q_1=0$ since $\phi$ is real and normalized.
Writing $\Pi$ for the orthogonal projection onto $\phi$, define
\[
 u_\ell=(H|_{\phi^\perp})^{-1}(1-\Pi)F_\ell
       -\frac{\phi}{2}\sum_{\nu=1}^{\ell-1}
                              \langle u_\nu,u_{\ell-\nu}\rangle .
\]
The sum is real by pairing the two orders of each inner product.
The perpendicular part solves $Hu_\ell=F_\ell-bQ_\ell\phi$.
The parallel part makes the norm coefficient at degree $\ell$ zero.
This proves both identities one order further. Near each end $\phi$ is
constant in $s$, so the recurrence gives zero corrections there even
when $C(r)$ varies.

We detail the uniformity of this construction. For $Hu=f$ with
$u\perp\phi$, the gap and the weighted estimate in Lemma~\ref{trans}
give
\[
 \|u\|_2\le C\|f\|_2,\qquad
 \|\mathfrak w u\|_2\le C(\|u\|_2+\|\mathfrak w f\|_2).
\]
For mixed derivatives of this equation, every positive-order derivative
of $H$ is a bounded multiplier with uniform bound. The perpendicular
part of the differentiated solution is therefore controlled by the gap
and lower derivatives, and the parallel part by differentiating
$\langle\phi,u\rangle=0$. Applying the weighted estimate to the
differentiated equation gives the same control with $\mathfrak w$ on
the outside. No derivative lands on the weight. Smooth dependence of
the reduced inverse follows, for example, by inverting $H+\Pi$ and
subtracting $\Pi$. Induction on $\ell$, and within each inverse on the
derivative order, now bounds all fixed mixed derivatives of $Q_\ell$
and the weighted norms of those of $u_\ell$. At each step the preceding
profile is available with one additional $s$ derivative. The equations
also bound $\|\Delta_y\partial u_\ell\|_2$ by a constant times $A_j$,
since $(qU-e)/A_j$ is uniformly bounded. Fourier series and interpolation
give the claimed spatial derivative bounds. This proves the profile
and speed estimates.

Evaluating the polynomial identities at $t=\tau$ gives
\[
 \|(H-\I\tau b\,\partial_s+bQ)P\|_2=O_h(\tau^{h+1})
\]
with the same estimate after up to four $k$ derivatives of the expression
inside the norm. Indeed all remaining coefficients are bounded by the
estimates just proved. Using $K^2=k^2-Ce$ and $D_j\chi_j=1/\tau$,
direct differentiation gives
\begin{align*}
 D_j\mathcal E
 &=\frac{Cw^2}{\tau}(H-\I\tau b\,\partial_s+bQ)P
             -\I K_sP-D_j^{-1}P_{ss}\\
 &\quad+\chi_j\big(\tau^{-1}Q^2P-2\I QP_s-\I Q_sP\big).
\end{align*}
Here $D_j^{-1}=\chi_j\tau$, $K_s=O(\chi_j)$ and $Q=O_h(\tau^2)$
with the required derivatives. This yields \eqref{ramp-residual}.
The operator is real, so conjugation gives the other sign.
\end{proof}

Choose the primitive $\Theta$ continuously across the ramps. At a join,
the transverse data are constant and agree on the two sides,
$P=\phi$ and $\widehat K=K$. Thus both the field and its first radial
derivative match. Moreover $\partial_k\widehat K=1+O_h(\chi_j)$ and
$\partial_k^2\widehat K=O_h(\chi_j)$. After decreasing the upper bound
on $\max_j\chi_j$ we have $\partial_k\widehat K\ge1/2$. For
$\Theta(R)=kR$ and final radius $B\le3R/2$ it follows that
\[
 \partial_k\Theta(B)\ge R,\qquad
 |\partial_k^2\Theta(B)|\le C_h\sum_{j=0}^N D_j\chi_j=O_h(R).
\]
On any radial interval $[x,x']$ of length at most one, the derivatives
through order four in $k$ of $\exp(\pm\I(\Theta(r)-\Theta(x)))$ are
uniformly bounded by integration of the speed estimates.

%% file: gevrey.tex
\subsection{Uniform estimates for a growing transport order}
\label{sec:gevrey}

For the critical power we need to increase the order in
Lemma~\ref{transport} within a single annulus. We give the
dependence of its estimates on this order. The letter $s$ still
denotes position on a ramp. Use $\gamma>1$ for the Gevrey order.

\begin{lemma}\label{lem:gevrey}
Choose $p_0,\eta,\zeta$ in Section~\ref{sect:lens} with
\begin{equation}\label{eq:gevcut}
   \|f^{(a)}\|_\infty\le C B^a(a!)^\gamma,\qquad a\ge0.
\end{equation}
For an arbitrary number $\nu\ge1$ put
\[
  h=\lceil 1+\log\nu\rceil,\qquad
  T_j=T_0(1+\log\nu)^\gamma,\qquad \tau=T_j^{-1}.
\]
Suppose $T_0$ is sufficiently large, $D_j\le R/2$ and $\chi_j$
sufficiently small as in Lemma~\ref{transport}. The profile and
speed bounds there hold through four $k$ derivatives and every
fixed number of $s$ derivatives with constants independent of
$\nu,T_0$ and the ramp. The residual satisfies
\begin{equation}\label{eq:gevramp}
 D_j\|\partial_k^v\mathcal E\|_2
   \le C\big(T_0^{-1}\nu^{-3}+\chi_j\big),\qquad 0\le v\le4 .
\end{equation}
In particular the error in reinstating the clipped potential,
after multiplication by $D_j$, is at most $C T_j\ee^{-Z(s)}$
in the same norms. The constants can depend on $\gamma$, the
chosen cutoffs and the fixed data of Lemma~\ref{transport}.
\end{lemma}

\begin{proof}
\emph{Cutoffs and elementary estimates.}
For existence put $\rho=1/(\gamma-1)$ and take
$f(x)=\exp(-x^{-\rho})$ on $x>0$, zero otherwise. On the complex
disk of radius $\delta x$ about $x>0$, with fixed $\delta>0$
small, the branch positive on the real axis satisfies
$\Re z^{-\rho}\ge c x^{-\rho}$. The Cauchy estimate gives
\[
 |f^{(a)}(x)|\le a!(\delta x)^{-a}\exp(-c x^{-\rho})
       \le C B^a(a!)^{1+1/\rho}.
\]
For the last inequality maximize $u^{a/\rho}\exp(-cu)$ and use
$a!\ge(a/\ee)^a$. The first bound also proves smoothness at
zero. Integrating a normalized multiple of $f(x)f(1-x)$ gives a
nondecreasing cutoff. Translations, fixed dilations and reflection
where the function is constant near the join give the required
profiles.

We recall the elementary closure estimates to keep the constants
uniform. At a fixed base point, if derivatives of order $a$ are
bounded by $C B^a(a!)^\gamma$, the coefficients of the formal
Taylor series are bounded by $C B^a(a!)^{\gamma-1}$. These
estimates persist under bounded bilinear products. They also
persist under scalar composition when the outer derivatives have
the same bounds on the range of the inner function. In fact the
terms of degree $a>0$ with $l$ inner increments are indexed by
ordered positive integers $a_1+\cdots+a_l=a$. Their factorials
are controlled by
\[
       l!\prod_{i=1}^l a_i!\le a!,
\]
since the multinomial coefficient counts at least the $l!$
possible orders of the $l$ distinct constant blocks. There are
$2^{a-1}$ ordered compositions in total, so it suffices to
increase $B$ by a fixed factor. This is a calculation with finite
Taylor polynomials and requires no convergence of the Taylor
series. It works also for an analytic outer map on a normed
space whose degree $l$ terms are bounded multilinear products
of norm at most $C B^l$, including the Neumann expansion of
an inverse. In what follows we use these bounds at each base
point, with the norms frozen there.

The derivative bounds for the multiplier $qU/A_j$ have the form
\eqref{eq:gevcut} in the $s$ variable, uniformly in $j$. Indeed
$a(s)/A_j$ takes values in $[1/2,1]$ and satisfies the same
bounds, as does its square root. In each nonconstant term of the
chain rule for $p_0(\sqrt{a(s)}\,y_i)$ one has
$\sqrt{A_j}|y_i|\le C$, using the principal period. Outside
this range the composition is constant. The factors $C(r)w^2$
and its reciprocal have uniform analytic derivative bounds in
$s$ since $r=r_j+sD_j$ and $D_j/R\le1/2$.

\emph{The eigenpair and reduced inverse.}
At a base point $s_*$ freeze the weight
$\mathfrak w_*=\mathfrak w(s_*)$. Use the two norms
\[
 \|f\|_X=\|\mathfrak w_* f\|_2,\qquad
 \|u\|_Y=\|u\|_X+A_j^{-1}\|\Delta_y u\|_2 .
\]
Each ramp has finite $A_j$, so these spaces have the ordinary
underlying sets $L^2$ and $H^2$. No comparison constant growing
with $A_j$ will be used. Let $H_*=H(s_*)$. On $|z|=r_0$ choose
$r_0$ smaller than half the uniform gap and so small that
$C_M r_0<1/2$ in \eqref{agmon}. Then
\[
        \|(H_*-z)^{-1}\|_{X\to Y}\le C .
\]
Indeed for $(H_*-z)u=f$ the unweighted inverse is bounded by the
gap and the distance $r_0$ from zero. In \eqref{agmon} absorb
$C_M |z|\|u\|_X$. The equation gives the bound on
$A_j^{-1}\Delta_y u$ since $(qU-e)/A_j$ is uniformly bounded.

Write $D(s)=q(U(s)-U(s_*))/A_j$. It acts on $X$ by multiplication,
and its derivatives obey \eqref{eq:gevcut}. Expand
$(H_*+D(s)-z)^{-1}$ by the Neumann series at $s_*$.
Each coefficient of degree $l$ in the increment $D$ is a product
of $l$ multipliers and $l+1$ fixed resolvents, bounded by $C^{l+1}$
from $X$ to $Y$ after taking out the multiplier norms. Thus the
closure estimate and the contour integral give uniform bounds
of type \eqref{eq:gevcut} for all $s$ derivatives of
$\Pi(s)$ in $X\to Y$. The same holds for
$(e(s)-e(s_*))\Pi(s)/A_j$ by inserting $z$ in the contour integral.
Indeed the fixed contour encloses just the perturbed lowest
eigenvalue for sufficiently small real increments, by the gap
and the uniform multiplier bound.

With $\phi_*=\phi(s_*)$, positivity gives locally
\[
  \phi(s)=\frac{\Pi(s)\phi_*}
     {\langle\phi_*,\Pi(s)\phi_*\rangle^{1/2}} .
\]
The scalar in the denominator before taking a square root equals
one at the base point, and $\|\phi_*\|_X$ is uniformly bounded by
\eqref{agmon}. Applying the same scalar pairing and division to
the two contour integrals bounds the derivatives of $e/A_j$.
Thus $\phi$ in $Y$ and $e/A_j$ satisfy \eqref{eq:gevcut}.
For the reduced inverse put
\[
    \mathcal T=(H+\Pi)^{-1}-\Pi.
\]
At $s_*$ the inverse here is bounded from $X$ to $Y$ by the gap,
\eqref{agmon} and the bound on $\Pi$. Explicitly,
$(H_*+\Pi_*)u=f$ implies $H_*u=(1-\Pi_*)f$.
The increments of $H+\Pi$ are now bounded in $X\to X$ with
the required derivative bounds. A second Neumann expansion gives
\eqref{eq:gevcut} for $\mathcal T$ in $X\to Y$. In all these
estimates one takes derivatives of the functions or operators
and then evaluates the norm at $s_*$. No derivative of the weight
is taken.

For the $k$ variable use the norm
\[
   |f|_{4,E}=\sum_{v=0}^4 \frac{1}{v!}
                  \sup_{k\in I'}\|\partial_k^v f(k)\|_E,
\]
where $E$ denotes the range space, omitted for scalars. Each
bounded bilinear operation satisfies the same bound on these
norms by the product rule, including the sesquilinear inner
product with real parameters. The preceding bounds therefore
hold also in these norms. In addition $b,1/b$ and
$(K-k)/\chi_j$ satisfy \eqref{eq:gevcut} in the scalar $k$ norm.
Indeed $Ce=\chi_j(Cw^2)e/A_j$, and the square root stays uniformly
away from zero. The scalar functions of $(Cw^2)e/A_j$ used here
are analytic on disks of uniform radius about their real values,
with bounded $k$ derivatives through order four. For the last
quotient use $(K-k)/\chi_j=-(Cw^2)e/[A_j(K+k)]$.

\emph{Bounds for all transport coefficients.}
Fix $B$ large enough for these base estimates. For a sequence
$f_l$, $l\ge0$, say its bound is $M_f$ if for all $a,l\ge0$,
at every base point,
\begin{equation}\label{eq:gevbound}
 |\partial_s^a f_l|_{4,E}
       \le M_f\, B^a L^l ((a+l)!)^\gamma ,
\end{equation}
where $L$ is another large constant to be fixed. The same
terminology applies to a finite sequence extended by zero.
Regard a base factor as a sequence supported at degree zero.
For products formed by convolution in $l$, the bound is at most
$C_\gamma M_f M_g$ times the bilinear norm. In fact, for
$n=a+l$, the sum of the factorial ratios in the Leibniz rule is
\begin{align*}
 \sum_{i=0}^l\sum_{b'=0}^a
      \binom a{b'}\binom n{i+b'}^{-\gamma}
 &\le \sum_{m=0}^n\binom nm^{1-\gamma}
 \le \frac{2}{1-2^{1-\gamma}} .
\end{align*}
Insert $\binom li\ge1$ and apply Vandermonde's identity for the
first inequality. For the second, $\binom nm\ge2^m$ when
$m\le n/2$, by the product formula. Also the sequence with
degree $l$ entry $\partial_s f_{l-1}$ for $l\ge1$, zero at
degree zero, has bound $(B/L)M_f$.

We claim that the positive-degree sequences of $u_l$ in $Y$ and
$Q_l$ in the scalar norm both admit a fixed small bound $\delta$
in \eqref{eq:gevbound}. Suppose this holds below degree $l$.
In the formulas of Lemma~\ref{transport} the differentiated
predecessor contributes at most $C(B/L)(1+\delta)$, since
$u_0=\phi$ has a uniform degree-zero bound. All sums involving
two positive degrees have bound at most $C\delta^2$. Multiplication
by $b,1/b,\phi$ and application of $\mathcal T$ cost only fixed
constants by the convolution estimate, using the inclusion
$Y\hookrightarrow X$ and the ordinary inner product bounded on
$X\times X$. In particular the degree $l$ estimates for $Q_l$
and $u_l$ both have right side in \eqref{eq:gevbound} with
\[
      M_f=C\big((B/L)(1+\delta)+\delta^2\big).
\]
Here $C$ is independent of $l,a,L,\delta$. Take $\delta$ small
and then $L$ large so this is at most $\delta$. This proves the
claim simultaneously for all derivative orders by induction on
the transport degree.

\emph{Truncation.}
Put $\vartheta=\tau L(2h)^\gamma\le 4^\gamma L/T_0$.
Take $T_0$ so large that $\vartheta\le\ee^{-3}$. For each fixed
$a$, \eqref{eq:gevbound} and
$(l+a)!\le l!(l+a)^a$ show that the profiles truncated at $h$
obey the uniform bounds of Lemma~\ref{transport}. More explicitly,
for $d_0=1$ or $2$ and $d_0\le l\le h$,
\[
 \tau^l L^l((l+a)!)^\gamma
 \le (\tau L)^{d_0}(d_0!)^\gamma(l+a)^{a\gamma}
                                 \vartheta^{l-d_0}.
\]
Use $d_0=2$ for $Q$ since $Q_1=0$. The $Y$ norm controls the
scaled spatial derivatives through order two by Fourier series
and interpolation. The asserted speed bounds follow immediately.

The coefficients through degree $h$ of
$(H-\I t b\,\partial_s+bQ(t))P(t)$ vanish by the polynomial
identities of Lemma~\ref{transport}, where $P(t),Q(t)$ are the
truncated polynomials before substituting $t=\tau$. Above that
degree only the differentiated last coefficient and the products
$bQ(t)P(t)$ occur. Their degree $l$ coefficients, $h<l\le2h$,
are bounded by $C L^l(l!)^\gamma$ in $|\cdot|_{4,X}$ by the same
convolution estimate. Thus after substitution and division by
$\tau$ the norm is at most
\[
 C\sum_{l=h+1}^{2h}\tau^{l-1} L^l(l!)^\gamma
 \le C L\sum_{l=h+1}^{2h}\vartheta^{l-1}
 \le C'\vartheta^h
 \le C'' T_0^{-1}\nu^{-3}.
\]
Here $l!\le(2h)^{l-1}$ and $h-1\ge\log\nu$.
All the other terms in the formula for $D_j\mathcal E$ in
Lemma~\ref{transport} are $O(\chi_j)$ in the indicated $k$ norm
by the uniform profile and speed bounds. Finally \eqref{clip}
and $D_j C(r)A_j=O(T_j)$ prove the clipping assertion.
\end{proof}

%% file: annulus.tex
\section{One annulus in dimension at least three}\label{ann}
The scale of the first ramp controls the integral at small $p$. At large $p$ it is the last ramp and the reflector that matter. We allocate extra length to the intermediate ramps, where the accumulated transport error would otherwise be too large.

\begin{proposition}\label{block}
Let $d\ge3$. Fix $I,J$, the class of interior potentials $U_0$ and a finite list of sources as in Lemma~\ref{inner}. Let $0<\epsilon<1$, $P_*\ge2$ an integer, and $\mathcal P$ a finite list of admissible pairs. There is a nonnegative $V_*\in C_c^\infty(\R^d)$ supported in an arbitrarily distant annulus with outer radius $R_*$, such that for $|\beta|\le P_*$ and $(p,v)\in\mathcal P$,
\begin{equation}\label{costblock}
 \|\partial^\beta V_*\|_\infty<\epsilon,\qquad
 \wc_{p,v}(\partial^\beta V_*)<\epsilon .
\end{equation}
For each $q\in J$ and $U_0$ there is a Borel $G_{q,U_0}\subset I$, $|I\setminus G_{q,U_0}|<\epsilon$, with
\begin{equation}\label{project}
 \|\one_{\{k^2:k\in G_{q,U_0}\}}(-\Delta+Y) f\|_2<\epsilon
\end{equation}
for every listed $f$ and every bounded real $Y$ agreeing with $U_0+qV_*$ on the ball of radius $R_*$. We may also require
\begin{equation}\label{lowerblock}
 \cost_{p,\la(p)}(V_*)\ge c_{p,d}>0\qquad (1\le p\le P_*),
\end{equation}
where the lower bound is independent of the interior data, the tolerances and the other choices.
\end{proposition}

\begin{proof}
Use Lemma~\ref{inner} with tolerance $\eta_*<\min(\epsilon/4,|I|/4)$. Choose the patch fraction $\xi<1/4$ small. Take $\Lambda$ large and $\nu<\epsilon/4$ in Lemma~\ref{stack} with tolerance $\eta_*$ and order $P_*$. This fixes $F,L$ and the finite list of pairs $(c,E)$ in \eqref{exit}. We have $0\le F\le1$ and can ensure $F\ne0$ by taking $\Lambda$ larger than the uniform bound on the free transfer matrices for $k\in I$ and arbitrary lengths. Choose $\gamma$ and the transverse cutoffs as specified below. Now choose $M\ge1$ large in Section~\ref{sect:lens}. We justify this order below. All estimates are uniform over $q,U_0$ and the finite lists.

\subsection*{Scales and potential}
For a fixed $1<\gamma<2$, use the cutoffs of Lemma~\ref{lem:gevrey} in the transverse well and first ramp. Choose $\gamma$ smaller than $1+\epsilon'$ for every iterated logarithm increment $\epsilon'$ in the list. Set $A_j=2^j$ and $A=2^N$. Put
\begin{equation}\label{schedule}
\begin{gathered}
 \nu_j=1+\min(j,N-j),\quad T_j=T_0(1+\log\nu_j)^\gamma,\\
 h_j=\lceil 1+\log\nu_j\rceil,\qquad
 Z_j=Z_0+4\log\nu_j\qquad (0\le j\le N).
\end{gathered}
\end{equation}
Use transport order $h_j$ on ramp $j$. Here $T_0\ge1$ and $Z_0\ge4$ are large constants independent of $N$. Put $Z_{N+1}=Z_N$ and interpolate from $Z_j$ to $Z_{j+1}$ on ramp $j$ by a fixed smooth cutoff constant near both ends. Adjacent values differ by at most $4\log2$, so $Z(s)$ has uniformly bounded positive-order derivatives. At most two indices have a given value of $\nu_j$, whence
\begin{equation}\label{sumT}
 \sum_j\nu_j^{-3}\le4,\quad
 \sum_j T_j\ee^{-Z_j}\le C_\gamma T_0\ee^{-Z_0},\quad
 \sum_j T_j\le T_0(N+1)(1+\log(N+1))^\gamma.
\end{equation}
Choose $0<c_*<1$ so $c_* T_0\sum_{j\ge0}(1+\log(1+j))^\gamma 2^{-j}\le1/2$ and $c_*T_0\le1/8$. For a large fixed $K_*$ and then arbitrarily large $N$ put
\begin{equation}\label{scales}
\begin{gathered}
 R=K_*2^N,\qquad w^2=c_*R,\qquad m=R/w,\qquad C(r)=m^2/r^2,\\
 \chi_j=A_j/w^2,\quad D_j=T_j/\chi_j,\quad r_0=R,\quad
 r_{j+1}=r_j+D_j,\quad B=r_{N+1}.
\end{gathered}
\end{equation}
Then $B\le3R/2$, $\sum_j\chi_j\le 2/(c_* K_*)$ and $D_j\ge1$ for large $K_*$. Impose also
\begin{equation}\label{reflower}
                 K_*^{b_*}\int_0^L F(x)^{P_*}\dd x\ge1 .
\end{equation}
Use $\ell\asymp R^{-1/4}$, so $m\ell\asymp_{c_*} R^{1/4}$.

On each patch use \eqref{coords}. On ramp $j$ let $s=(r-r_j)/D_j$ and use $\widetilde U$ from Section~\ref{localize}. Extend by zero to the left of $R$ and constantly to the right of $B$. Take $b_0(r)$ smooth between zero and one, equal to one up to $B$ and zero from $B+1$ on, by translation of a fixed cutoff. Extend $F$ by zero. Define
\begin{equation}\label{potential}
 V_*(r,\omega)=g(\omega)
 \left[b_0(r)C(r)\widetilde U(s,y)+J_A(y)F(r-B)\right],
 \qquad R_*=B+L+1 .
\end{equation}
Use zero at the origin. The profiles are flat in $s$ near joins and agree there. The functions vanish near every patch boundary.

\subsection*{Derivative and integral bounds}
Each Cartesian differentiation acts by a direction cosine times $\partial_r$ and a smooth angular vector field times $r^{-1}$. On ramp $j$, derivatives on the profile cost at most a constant times $D_j^{-1}$ or $\sqrt{A_j}/w$ per derivative by \eqref{Uder}. These are bounded by $\chi_j$ and $\sqrt{\chi_j}$, respectively. On $g$ the cost is $O_\xi((R\ell)^{-1})$. Geometric coefficients and $C(r)$ have the usual extra inverse powers of $r$ upon differentiation, and derivatives of $b_0$ are bounded. Hence through order $P_*$ the lens term and its derivatives have supremum $O(\chi_j)$ on ramp $j$, also on the final unit transition using $j=N$. The support fraction is at most $C(1+Z_j)^n A_j^{-b_*}$ by \eqref{period}. For the reflector, the term with all derivatives on $F$ is bounded by $\nu$. The other terms are bounded by $C_{F,\xi,P_*}(\sqrt{\chi_N}+(R\ell)^{-1})$. This proves the supremum claim for large $K_*$ and then large $N$.

For a power weight $r^\sigma$ the integral of the $p$th power of any such lens derivative is bounded by
\begin{align}
 C R^\sigma\sum_{j=0}^N D_j \chi_j^p(1+Z_j)^n A_j^{-b_*}
 &=C R^\sigma w^{-2(p-1)}
     \sum_{j=0}^N T_j(1+Z_j)^n 2^{j(p-\pc)} .\label{lenscost}
\end{align}
The extra unit interval is absorbed by $D_N\ge1$. For $p<\pc$ the sum on the right is bounded independently of $N$ since $\nu_j\le1+j$. For $p>\pc$ reverse the sum using $\nu_j\le1+N-j$ and obtain $O(2^{N(p-\pc)})$. At equality use \eqref{sumT}. Thus \eqref{lenscost} is bounded by
\begin{equation}\label{powers}
 C R^{\sigma-\la(p)}
 \begin{cases}
  1,&p\ne\pc,\\
  (N+1)(1+\log(N+1))^{n+\gamma},&p=\pc .
 \end{cases}
\end{equation}
The reflector derivatives have support of angular measure $O(A^{-b_*})$ and radial length at most $L$, giving $O(R^{\sigma-b_*})$. These estimates have constants independent of $N$ after fixing $K_*$. For strict powers the resulting bounds tend to zero. At equality away from $\pc$ divide by $\inf_{r\ge R}G(r)\to\infty$. At $\pc$ divide by $\log(\ee+R)[\log\log(\ee^\ee+R)]^{n+1+\epsilon'}$ and use $\gamma<1+\epsilon'$ and $\log R\asymp N$. This proves \eqref{costblock} by the triangle inequality.

For $1\le p\le\pc$ consider $3/8\le s\le1/2$ on ramp zero in the central halves of the patches. Here $M_Z=1$, $a=1$, $\theta_0=1$, and $g=1$. For either sign, $U\ge M$ on a fixed positive fraction of each period. The lower bound following \eqref{period} gives
\[
  \cost_{p,p-1}(V_*)\ge c_{p,d} R^{p-1}D_0 w^{-2p}
       = c_{p,d} T_0 c_*^{1-p}.
\]
For $\pc\le p\le P_*$ use the same central patches on the reflector. There $J_A=1$ on a fraction at least $c_d A^{-b_*}$. Thus $\cost_{p,b_*}(V_*)\ge c_d K_*^{b_*}\int_0^L F^p\dd x\ge c_d$ by \eqref{reflower}. This proves \eqref{lowerblock}.

\subsection*{Phase and exceptional energies}
Take $\Theta(R)=kR$ and $\Theta'=\widehat K$ from Lemma~\ref{transport} on each ramp. Let $e_N(q)$ denote the ground-state eigenvalue at the end of ramp $N$, and put $K_1=(k^2-C(B)e_N(q))^{1/2}$. For $k\in I$ use a pair $(c,E)$ valid at $q$ and put
\[
 d_0=\frac{2\I K_1}{\I K_1 c_0+c_1},\qquad
 \rho=\frac{\I K_1 c_0-c_1}{\I K_1 c_0+c_1},\qquad
 z_R(k)=\ee^{2\I\Theta(B)}\rho .
\]
The real unit vector $c$ makes the squared modulus of the denominator $K_1^2 c_0^2+c_1^2$ uniformly positive. Thus $|d_0|\le C_I$, $|\rho|=1$ and
\begin{equation}\label{match}
          1+\rho=d_0c_0,\qquad \I K_1(1-\rho)=d_0 c_1 .
\end{equation}

The graph measures $\dd k\,\delta_{z_R(k)}$ converge to product measure uniformly in the choices at $q$. To see this, test a nonzero circle Fourier mode $l$ with a continuous coefficient in $k$. The shift $\alpha=C(B)e_N(q)$ is independent of $k$ and belongs to a fixed compact interval inside $(-k_-^2/2,k_-^2/2)$ for large $K_*$. For each of the finitely many $c(k)$, the factor $\rho^l$ formed with $K_1=\sqrt{k^2-\alpha}$ depends continuously on $\alpha$ in $L^1(I)$ by the denominator bound. Thus the amplitudes, including the continuous coefficient, lie in a compact subset of $L^1(I)$. Approximate them to any fixed accuracy by finitely many $C^1$ functions. For $H(k)=\Theta(B)$ we have $H'\ge R$ and $|H''|\le C_\gamma R$ by Section~\ref{sect:lens}. Integration by parts bounds the integral of each approximation against $\ee^{2\I lH}$ by $O_l(R^{-1})$. This proves the assertion by finite Fourier approximation. The finitely many closed rectangle unions of Lemma~\ref{inner} have null boundary, so continuous majorants and minorants give the same conclusion for their indicators. For the selected cutoff and pair, set
\begin{equation}\label{good}
 G_{q,U_0}=\{k\in I\setminus E:\chi(k,z_R(k))=1\}.
\end{equation}
Then $|I\setminus G_{q,U_0}|\le |E|+\eta_*+o(1)<\epsilon$. The phase used here is Borel. This argument allows the entrance speed to differ from $k$ even in the limit.

\subsection*{Joining the interior to the moving profile}
In the coordinates $v=r^{n/2}u$ the expression for the operator on the annulus, after subtracting $k^2$, is
\begin{equation}\label{radial}
  -\partial_r^2+r^{-2}(-\Delta_{\sph}+n(n-2)/4)+q V_*-k^2 .
\end{equation}
Choose $R$ outside all earlier supports by more than two units. Use $u_0$ up to $R-1$. Write $a_+=h_0 a_0$ and $a_-=za_+$. On $[R-1,R]$ interpolate in the $v$ coordinates with a fixed translated smooth cutoff from $r^{n/2}u_0$ to $\sum_{\alpha=\pm1}\ee^{\alpha\I kr}a_\alpha$. Evaluate $z=z_R(k)$ on $G_{q,U_0}$ only after estimating parameter derivatives with $z$ independent.

The commutator of the radial cutoff uses the difference of the fields and their first radial derivatives. By \eqref{asym}, after removing the two phases these are bounded in $L^2(\sph)$ by $C\sqrt{\xi}+C/R$ through four parameter derivatives. The free outer expression contributes at most $C_\xi/(R\ell)^2$ from the angular operator. Thus the representation bound \eqref{series} for the join is at most
\begin{equation}\label{join}
 C\sqrt{\xi}+C/R+C_\xi/(R\ell)^2 .
\end{equation}
The first constant depends only on the interior data.

On ramp $j$ use the field
\[
   \ee^{\I\Theta(r)}a_+ P(s,k,q,y)
       +\ee^{-\I\Theta(r)}a_-\overline{P(s,k,q,y)} .
\]
The fields match near $R$ and across joins. On their support $g=1$. The principal angular term with frozen metric is $-C(r)\Delta_y$, with the exact radial factor. First use the full $U$. After removing the exponential, the radial and frozen angular terms including the potential are precisely $a_+\mathcal E$ and $a_-\overline{\mathcal E}$ from Lemma~\ref{transport}, now with \eqref{eq:gevramp}. Restoring the restriction to $\widetilde U$ adds a term bounded in angular norm by $C_\gamma\chi_j\ee^{-Z_j}$ by \eqref{clip}, \eqref{period} and the weighted profile bound.

For the other terms, the metric error on two profile derivatives is $O(\ell)$ in the rescaled coordinates by \eqref{coords}. A single derivative on the profile costs $O(m\sqrt{A_j})$ in angular norm, and $b$ derivatives on $a_\pm$ cost $O_\xi(\ell^{-b})$ for $b\le2$. Thus the remaining terms, including the bounded first-order coefficients of the angular Laplacian and the scalar term of \eqref{radial}, are bounded by
\[
 C_\gamma C(r)\left(\ell A_j+\frac{\sqrt{A_j}}{m\ell}
                      +\frac{1}{(m\ell)^2}\right)
 \le C_{\gamma,c_*}\chi_j R^{-1/4}.
\]
All bounds apply through four derivatives in $(k,\arg z)$ on the phase-free factors. On each ramp partition into intervals of lengths between $1/2$ and one. Remove the scalar exponential at the left endpoint of each interval. The remaining exponential has bounded derivatives by Lemmas~\ref{transport} and \ref{lem:gevrey}. The order may change at a join because the corrections vanish on the collars. Using \eqref{period} over all patches before the Fourier estimate of Section~\ref{sect:diag}, the representation bound summed over the ramp is at most
\[
 C_\gamma\big(T_0^{-1}\nu_j^{-3}+\chi_j+T_j\ee^{-Z_j}\big)+C_{\gamma,c_*}T_j R^{-1/4}.
\]
Here and below constants may depend on the previously fixed data, cutoffs and $M$. The first constant is independent of $T_0,Z_0,c_*,K_*,N$ under the scale restrictions. Summation using \eqref{sumT} gives
\begin{equation}\label{travel}
 C_\gamma\left(T_0^{-1}+(c_* K_*)^{-1}+T_0\ee^{-Z_0}\right)
 + C_{\gamma,c_*}T_0 (N+1)(1+\log(N+1))^\gamma R^{-1/4}.
\end{equation}

\subsection*{The weak reflector and the outer cutoff}
Set $x=r-B$. Let $u_c$ be the solution for $qF$ at wave number $k$ with data $c$ at $x=0$. Choose a smooth $\lambda$ equal to one on $(-\infty,0]$ and zero on $[1,\infty)$. For $x\ge0$ use
\[
 v=\ee^{\I\Theta(B)}d_0\,a_+\,\phi(1,q,y)\,u_c(x,k)\lambda(x-L),
\]
where $\phi$ comes from the last ramp. At $B$ the values and radial derivatives match by \eqref{match}, $P=\phi$ and $\widehat K=K_1$ there. In particular the second derivative has no surface distribution.

Expand $u_c=c_0 u_{(1,0)}+c_1 u_{(0,1)}$. On $[0,L+1]$ the basis solutions and their first four $k$ derivatives are bounded on $I'$ uniformly in $q$ by the integral equation, with constants allowed to depend on $F,L$. The initial phase, $d_0$ and $c_i$ are bounded scalar factors in \eqref{series}. The radial equation cancels $qF$. Its replacement by $qJ_A F$ has representation bound $C_{F,L}M^{-1/2}$ by \eqref{mask} and \eqref{period}, independently of $M$ apart from this factor. All angular terms and the remaining lens potential cost at most
\[
 C_{F,L,M}w^{-2}\left(A+\frac{\sqrt A}{m\ell}
             +\frac{1}{(m\ell)^2}\right)\le C'_{F,L,M}/(c_* K_*) .
\]
Constants here also allow the previously fixed interior data and cutoffs.

For the commutator with $\lambda$ use instead the exit data $(\beta_0,\beta_1)^t=S_{qF}(k)c$. For $0\le t\le1$,
\[
 u_c(L+t,k)=\beta_0\cos(kt)+\beta_1\sin(kt)/k .
\]
On $G_{q,U_0}$ each $|\beta_i|\le2/\Lambda$ by \eqref{exit}. The two free functions and their first $t$ derivatives have bounded parameter derivatives on $I'$. Estimate \eqref{period} and normalization of $\phi$ give a representation bound $C/\Lambda$ independent of $F,L,M$. This step avoids an estimate involving the maximum amplitude inside the reflector.

\paragraph{Conclusion.}
Choose $\xi$ small for \eqref{join}, then $\Lambda$ large for the exit commutator. With $F,L$ fixed, take $M$ large for \eqref{well}, \eqref{agmon} and the mask error. Make the three corresponding contributions each below $\epsilon/10$. For fixed $\gamma$, take $T_0$ large and then $Z_0$ large in \eqref{travel}. Choose $c_*$ as above, then $K_*$ large for all terms involving $(c_* K_*)^{-1}$ or its square root, for \eqref{reflower} and the speed restrictions. The remaining errors tend to zero with $N$. Thus the total representation bound can be made smaller than $\epsilon$.

Equations \eqref{innerforcing} and \eqref{good} give the exact source $f$. The assembled function lies in $H^2$ since it is locally $H^2$ on the pieces, has matching values and normal derivatives, and vanishes beyond $R_*$. Equivalently, its distributional Laplacian is in $L^2$. For the fixed annulus its $L^2$ norm is bounded uniformly on $G_{q,U_0}$ by the interior bounds and the basis expansion. No estimate uniform in $R$ is needed for that norm. Lemma~\ref{diag} now gives \eqref{project} for every indicated continuation.
\end{proof}

\subsection{A first-order proof for the power bounds}\label{fixedorder}
The strict power bounds, and the weights with $G$ at $p\ne\pc$,
can be obtained without increasing the order of transport. For this
version take smooth cutoffs, $h_j=1$, $T_j=T_0\nu_j^2$ and
$Z_j=Z_0+4\log\nu_j$. On each ramp use
\[
  P=\phi+\I T_j^{-1}b(H|_{\phi^\perp})^{-1}\phi_s,
  \qquad \widehat K=K.
\]
Here $\phi_s\perp\phi$ by real normalization. Thus
$HP=\I T_j^{-1} b\phi_s$. Directly,
\[
  D_j\mathcal E=-2\I K(P_s-\phi_s)-\I K_sP-D_j^{-1}P_{ss}.
\]
The fixed derivative estimates of Lemma~\ref{trans} and its gap
bound give $P_s-\phi_s=O(T_j^{-1})$ and $P_{ss}=O(1)$ in weighted
norm, including four $k$ derivatives. For the inverse, differentiate
its defining equation and its orthogonality condition as in
Lemma~\ref{transport}. Hence $D_j\mathcal E=O(T_j^{-1}+\chi_j)$.
Now $\sum_j\nu_j^{-2}\le4$, so
\[
 \sum_j(T_j^{-1}+T_j\ee^{-Z_j})\le 4(T_0^{-1}+T_0\ee^{-Z_0}),
 \qquad \sum_j T_j2^{-j}\le T_0\sum_{j\ge0}(1+j)^2 2^{-j}=12T_0.
\]
For the last sum, $f(j)=(2j^2+8j+12)2^{-j}$ satisfies
$f(j)-f(j+1)=(1+j)^2 2^{-j}$. Interpolating $Z$ between adjacent values costs at most a factor of $16$ in the clipping estimate, since adjacent $\nu_j$ differ by a factor at most two.
Choose $12c_*T_0\le1/2$. The remaining metric error is
$O_{c_*}(T_0(N+1)^3 R^{-1/4})$, tending to zero.
Both geometric comparisons in \eqref{lenscost} are unchanged away
from $p=\pc$. At $p=\pc$ the factor after $R^{\sigma-\la(p)}$ is
now at most $C(N+1)^3(1+\log(N+1))^n$, absorbed by every strict
power saving since $R=K_*2^N$. All other steps of the proof apply
without change. The increasing orders are used for the refined
logarithmic weights at $p=\pc$.
In dimension two the single correction at launch and the $3/2$ radius ratio of Section~\ref{planar} suffice for every strict power. Thus neither the increasing-order estimates nor the longer bends of Section~\ref{longbends} are needed for the power threshold.

%% file: planar.tex
\section{The planar construction}\label{planar}
In dimension two a separate reflector for each channel would only give $\sigma<1/2$ at $p=2$. If $m$ channels arrive at radius $R$ and each needs a reflector of fixed physical size, the cost of the reflectors alone is of order $mR^{\sigma-1}$ at $p=2$. We start with $m$ of order $\sqrt R$ and join adjacent channels in pairs. At each stage we increase the radius by a fixed proportion so that we can bend the strips more gradually. The members of a pair travel equal distances. The transverse wave is even at the join and the small gap to the odd state causes no loss. The number of final reflectors is independent of $R$.

We prove the following version of Proposition~\ref{block}. It uses Lemmas~\ref{diag}, \ref{inner} and \ref{stack}. The initial localization uses the earlier transverse estimates on a circle.

\begin{proposition}\label{plane}
In dimension two the conclusions of Proposition~\ref{block} hold for the planar admissible pairs in \eqref{range} and \eqref{boundary}, with $\la(p)=\min(p-1,1)$.
\end{proposition}

In this section all estimates for the residual refer to \eqref{series}. On disjoint congruent strips, take the sum of squared $L^2$ norms \emph{before} applying the Fourier estimate. More explicitly, suppose a unit interval in a common longitudinal coordinate on a family of strips has a residual $\ee^{\I\Theta}E$ with the same phase on every strip. Suppose the derivatives through order four in $(k,\arg z)$ of $E$ in transverse norm on strip $i$ are bounded by $c_i B$, with $\sum_i c_i^2\le C$. Assume the speed and its first four $k$ derivatives are bounded and the coordinate Jacobians are bounded above. Removing the phase at the left endpoint gives a bound $C'B$ in the physical $L^2$ space for all these derivatives. Section~\ref{sect:diag} therefore gives a representation bound $C''B$. All fields to which this is applied have the parameter cutoff of the interior amplitudes, and any extra bounded Borel scalar factors are taken outside the Fourier expansion. Reflection of a strip is allowed. No derivative with respect to the coupling is needed.

\input{merge}
\input{bend}

\subsection{Launching the strips}\label{launch}
We record the change from angular to Cartesian coordinates. Fix a large parameter $A_0$, put $H=100A_0$, and take integers $m\to\infty$ with
\[
 R=c_*m^2,\qquad w=R/m,\qquad
 D_{\rm in}=w^2T_{\rm in},\qquad R_1=R+D_{\rm in},
 \qquad W_0=R_1/(mH).
\]
Here $T_{\rm in}\ge1$ is fixed as $m\to\infty$ and $0<c_*T_{\rm in}\ll1$. Use $m$ equally spaced directions $\alpha_i$, $1\le i\le m$, and a periodic variable $y=m(\theta-\alpha_i)$. Partition these directions into consecutive groups of equal size. Let $a(\theta)$ be smooth with bounded derivatives including the usual parameter derivatives. In each group put $a_g=a(\theta_g)$ at its central direction. Suppose $|\theta-\theta_g|\le\Delta$ on the union of the angular cells in each group.

There is a smooth nonnegative potential on this starting region, independent of $k,q$, taking zero values at the entrance. The outgoing field, in physical coordinates, starts as $r^{-1/2}\ee^{\I kr}a(\theta)$ and ends in disjoint straight strips with common phase increment. In the coordinates
\[
 x=r\cos(\theta-\alpha_i)-R_1,\qquad
 t=r\sin(\theta-\alpha_i)
\]
the field and potential on a collar of $x=0$ are
\begin{equation}\label{launchend}
 \ee^{\I\Theta_{\rm in}+\I K_{W_0}x}
           (2\pi/m)^{1/2}a_g\psi_{W_0,0}(t),
 \qquad V_{W_0,0}(t),
\end{equation}
using cutoff parameter $A_0$. With constants depending only on the fixed data, the representation bound for the error is at most
\begin{equation}\label{launcherr}
 C(1+H)^C/T_{\rm in}+C\big(\Delta+\ee^{-c A_0}+c_*\big)+o_{m\to\infty}(1).
\end{equation}
The phase starts at $kR$ and its speed differs from $k$ by $O_H(w^{-2})$ with four $k$ derivatives. For the incoming field use the conjugate oscillation and profile, leaving its own amplitude unconjugated.

\begin{proof}
For $s=(r-R)/D_{\rm in}$ take the full one-dimensional periodic well of Section~\ref{sect:lens}, turning it on by $\eta(2s)$ of ramp zero in the first half, then smoothly changing its parameter from $1$ to $H^2$ in the second half, with flat end collars. Use $a_{\rm well}(s)=1+(H^2-1)\zeta(2s-1)$ in the second half. Write the resulting reference profile as $U$, and take the physical potential $C(r)U(s,y)$, $C(r)=m^2/r^2$. The simple ground state $\phi$ on the normalized circle, eigenvalue $e(s)$ and reduced inverse of $L-e$, $L=-\partial_y^2+qU$, have bounds polynomial in $1+H$ for all derivatives of any fixed finite order needed here. Indeed the gap is bounded below by a positive constant throughout by \eqref{well} and compactness on the initial ramp. The derivatives of $U$ are polynomially bounded by the chain rule, and the same differentiated equations as in Lemma~\ref{trans} give these claims, including two spatial derivatives of the profiles.

Put $K^2=k^2-C(r)e(s)$, $\Theta'=K$, $\Theta(R)=kR$ and set
\[
 P=\phi+\frac{2\I K}{D_{\rm in} C(r)}
                    (L-e)_{\perp}^{-1}\phi_s,\qquad
 u=r^{-1/2}\ee^{\I\Theta} a(\theta)P(s,y).
\]
The inverse acts on the orthogonal complement of $\phi$. As $D_{\rm in} C(r)\asymp T_{\rm in}$ with rescaled derivatives of its reciprocal $O(T_{\rm in}^{-1})$, $P-\phi$ and its first two $s$ derivatives are $O((1+H)^C/T_{\rm in})$ in $H^2_y$. The speed is bounded away from zero for large $m$. After the radial conjugation, the terms with all angular derivatives on the profile reduce, upon multiplication by $D_{\rm in}$ and removal of the phase and amplitude, to
\[
 -2\I K(P_s-\phi_s)-\I K_sP-D_{\rm in}^{-1}P_{ss}.
\]
The other terms, including the scalar $-1/(4r^2)$, cost at most $C_H(1+m)r^{-2}$ in angular norm, uniformly for $T_{\rm in}\ge1$ subject to the stated restrictions. Since $K_s=O_H(w^{-2})$ and $D_{\rm in}\le R$, the summed bound is $C(1+H)^C/T_{\rm in}+o(1)$ for fixed $H,T_{\rm in},c_*$. These estimates include the four parameter derivatives on the demodulated terms.

At the end, in $z=Hy$ on $[-\pi H,\pi H]$, the normalized ground profile is
\[
 \phi(1,y)=(2\pi H)^{1/2}\left(\varphi(z)+O_{H^2_z}(\ee^{-cH})\right).
\]
To see this, cut the real-line state off smoothly near the ends of the long period. Its residual in the rescaled problem is exponentially small. The normalized periodic ground states converge to the positive real-line state by the exponential bound and local compactness as in Lemma~\ref{lem:merger}. The uniform gap in the rescaled problem gives the exponential $L^2$ error by the spectral theorem, and the equation gives $H^2$. The argument is uniform in $q$, with the constant scalar shift for $q<0$.

On $R_1-2\le r\le R_1-1$ interpolate smoothly to the sum of the straight expressions in \eqref{launchend} in their respective cells, taking $\Theta_{\rm in}=\Theta(R_1)$. Interpolate the potentials by the same convex cutoff. To check the commutator, the difference between $x$ and $r-R_1$ is bounded by $C R/m^2=C c_*$ on every cell. Also $\partial_r x=\cos(\theta-\alpha_i)=1+O(m^{-2})$. On this collar $t/W_0-z=o(1)$ uniformly for fixed $H$, by the sine expansion, and $\partial_r(t/W_0)=O_H(1/R)$. The normalization is consistent since
\[
 (2\pi/m)^{1/2}W_0^{-1/2}=(2\pi H/R_1)^{1/2}.
\]
After extracting $\ee^{\I\Theta_{\rm in}}$ these observations, the profile estimate, the real-line tail cutoff at $A_0/8$, and $|a-a_g|\le C\Delta$ give $C(\Delta+\ee^{-cA_0}+c_*)+o(1)$ for the field difference and its radial derivative in $L^2(r\,\dd\theta)$. The estimate holds through four parameter derivatives. The constants on these three displayed errors do not grow with $H$ because the scaled profile norms are bounded and $x-(r-R_1)$ was bounded on the entire cell. The straight expressions are supported well inside their cells by the choice of $H$. Both potentials are $O_H(w^{-2})$ here. The rest of the extension to $x=0$ has bounded length, since $x<0$ on $r\le R_1-1$ and the normal sections differ from $r=R_1$ by $O(c_*)$. The exact straight equation there has only the exponentially small cutoff error times $W_0^{-2}$. These bounds prove \eqref{launcherr}.
\end{proof}
\subsection{Binary grouping on a circle}
\begin{proof}[Proof of Proposition~\ref{plane}]
Use the tolerance and interior choices of Proposition~\ref{block}, and choose $\Lambda,\nu,F,L$ and then $M$ by the same procedure. Take the real-line version of \eqref{tail}, which follows from the same Dirichlet trial function, to control the reflector mask. Constants below can depend on these choices.

Take $m=2^N m_0$ with $m_0$ a large fixed integer. The launch of Section~\ref{launch} uses consecutive groups of $2^N$ directions each, so $\Delta=\pi/m_0$. At stage $j=0,\ldots,N-1$ there are $m/2^j$ radial strips in equally spaced directions, each of width $W_j$ in the sense of the transverse scale in Lemma~\ref{lem:merger}. We include $j=N$ in the following definitions.
\begin{equation}\label{pscale}
\begin{gathered}
 \beta_\circ=3/2,\qquad
 \mathcal R_j=\beta_\circ^j R_1,\qquad
 L_j=(\beta_\circ-1)\mathcal R_j,\qquad S_j=\mathcal R_j 2^j/m,\\
 g_j=\frac{(1+j/10)^{-2}+N^{-1}}{1+N^{-1}},\qquad
 W_j=W_0\big((\beta_\circ/2)^j g_j\big)^{1/3},\\
 A_j=A_0+C_b j,\qquad T_j=A_0^4(1+j)^5 .
\end{gathered}
\end{equation}
The radius $\mathcal R_j$ is a reference value. At comparable radii the spacing is comparable to $S_j$. The factor $g_j$ satisfies
\[
  \sum_{j=0}^N g_j\le C,\qquad
  \max_{0\le j\le N}(1+j)g_j\le C,\qquad
  g_j\ge (2N)^{-1},\qquad
  (10/11)^2\le g_{j+1}/g_j\le1
\]
with the last inequality for $j<N$. The summable part controls the initial stages, and the term $N^{-1}$ limits the cost in the late stages.

Take a sufficiently large fixed $C_b$ as specified below and $A_0\ge10 C_b$. The scales satisfy
\begin{equation}\label{pscalefacts}
 \frac{S_j}{L_j}=\frac{2^{1+j-N}}{m_0},
 \quad \frac{A_jW_j}{S_j}\le
 \frac{1+j/10}{100}\,2^{-4j/3}\beta_\circ^{-2j/3},
 \quad W_N\asymp\big(\mathcal R_N/N\big)^{1/3}.
\end{equation}
For the last comparison use $g_N\asymp N^{-1}$ and $W_N^3/\mathcal R_N=R_1^2 g_N/(m^3H^3 2^N)$, with $R_1=c_*m^2(1+c_*T_{\rm in})$. Constants there may depend on the fixed parameters including $m_0$. The first ratio is uniformly small for large $m_0$, the second is at most $1/100$, and $\mathcal R_N=o(W_N^4)$. Consecutive width ratios lie in $[1/3,1]$ and are bounded above by $(3/4)^{1/3}<1$.

\paragraph{Geometry of one pair.}
Call the common starting radius $r_j^*$, with $r_0^*=R_1$. Work in the Cartesian frame of the central ray between adjacent directions, with longitudinal coordinate $x$ measured from the origin. Write $\alpha=\pi 2^j/m$, so the incoming rays are at angles $\pm\alpha$. From $x_0=r_j^*\cos\alpha$ to $x_1=x_0+L_j$ use the two center curves
\begin{equation}\label{pgeometry}
 t=\pm f(x),\qquad f(x)=
 (1-\zeta(s))x\tan\alpha+\zeta(s) A_jW_j,
 \qquad s=(x-x_0)/L_j ,
\end{equation}
with the fixed flat monotone cutoff $\zeta$ of Section~\ref{sect:lens}. At the start the tangents agree with the radial strips and at the end they are parallel to the central ray, centered at $\pm A_jW_j$. We follow the two curves by a straight merging segment of length $W_j^2 T_j$ in this frame, using Lemma~\ref{lem:merger} with $A=A_j$, $b=W_{j+1}/W_j$ and output cutoff $A_{j+1}$. Its output is centered on the central ray and
\[
 r_{j+1}^*=r_j^*\cos\alpha+L_j+W_j^2T_j.
\]
Thus all pairs at a given stage have the same geometry up to orthogonal transformations.

We verify that the changing radii stay on the prescribed scales. The sum of the merging lengths satisfies
\[
 \sum_{j<N} W_j^2 T_j\le C W_0^2 A_0^4
 \le C R_1 c_* A_0^4 H^{-2}
\]
by geometric decay. The displayed recurrence and $r_0^*=R_1$ first give $r_j^*\le\mathcal R_j+C W_0^2 A_0^4\le 2\mathcal R_j$ for small $c_*$ as chosen below. Each axial loss $r_j^*(1-\cos\alpha)$ is at most $C S_j^2/\mathcal R_j$. Dividing the sum of these losses up to stage $j$ by $\mathcal R_{j+1}$ bounds it by $C/m_0^2$ using $S_i/\mathcal R_i\le1/m_0$ and geometric growth. Hence uniformly in $j$
\[
 r_j^*/\mathcal R_j=1+O(c_* A_0^4 H^{-2}+m_0^{-2}).
\]
In particular $x_1-r_j^*\ge L_j/2$ for large $m_0$. Each stage lies at radii comparable to $\mathcal R_j$, and the whole annulus can be taken between $R$ and $3\mathcal R_N$, including the final segments of length $o(\mathcal R_N)$ below.
Moreover $|f^{(i)}|\le C_i S_j/L_j^i$ for all $i\ge0$. Both arclengths are equal to a number in $[L_j,2L_j]$, and the curvature derivatives meet Lemma~\ref{bending} with $S=S_j$ and this arclength in place of $L$, by $ds_{\rm arc}/dx=(1+f'^2)^{1/2}$.

We give details ensuring that the physical fields define a single smooth configuration. In normal coordinates with signed offset $t'$ one has
\[
 X=x-t'f'/\sqrt{1+f'^2},\qquad
 Y=f(x)+t'/\sqrt{1+f'^2}
\]
on the upper branch. On $|t'|<A_jW_j/2$ the coordinates are one-to-one. Indeed for fixed $Y$ the equation $X=x-(Y-f(x))f'(x)$ has derivative $1+f'^2-(Y-f)f''>1/2$ on the whole interval whenever $Y$ is in the image, since $|Y|\le C S_j$ and $S_j/L_j$ is small. The two branches are disjoint since $f\ge A_jW_j$. They lie strictly inside the sector of half-angle $2\alpha$ about their common central ray by $f(x)\le x\tan\alpha$ and \eqref{pscalefacts}. The same sector contains the merging strip since its half-width is at most $5 A_{j+1}W_j/4$. Different pairs have disjoint sector interiors.

The ends of each curved strip are normal sections in the straight collars. The starting section is the perpendicular to the incoming ray at radius $r_j^*$ and the last section is $x=x_1$. At fixed normal offset the radius increases strictly, since the radial projection of the tangent is bounded below and $1-\kappa t'>1/2$. In the straight merging strip the radius increases at fixed transverse coordinate. At the sections the squared offsets transverse to the respective axes, divided by $\mathcal R_j$, are bounded by $C A_{j+1}^2 W_j^2/\mathcal R_j\le C c_*$. This follows from \eqref{pscale}, since $(1+j)^2(\beta_\circ/2)^{2j/3}\beta_\circ^{-j}$ is bounded. The straight collars of all these curves and segments have lengths tending uniformly to infinity. Thus adjacent pieces can have overlapping radial ranges only within their common straight collars, where the normal section separates the two prescribed domains. In the case of the merger the two initial straight components have exactly the prescribed disjoint supports. At its end the potential and field are those of a single straight strip. One can extend by zero off the supports. These facts also apply at the first launch section. The physical fields have matching normal derivatives, using the initial unit interpolation in Lemma~\ref{lem:merger} for a pair. That interpolation accounts for the exponentially small difference between the two-well speed and $K_{W_j}$.

\paragraph{Cost of transporting a wave.}
The two curved parts carry the potential and field of Lemma~\ref{bending}, with the same phase on the two branches. By \eqref{pscale},
\begin{align}
 \delta_j&:=W_j^3 S_j/L_j^2
  =\frac{4R_1^2}{m^4H^3}\,g_j
  =4 c_*^2(1+c_*T_{\rm in})^2 H^{-3}g_j,\label{curvbudget}\\
 \sum_{j<N}\delta_j&\le C c_*^2 H^{-3},\qquad
 \max_{j<N} A_j\delta_j\le C c_*^2 H^{-3}(1+A_0).
\end{align}
The arclength is at least $L_j$ and at most $2L_j\le\mathcal R_N=o(W_N^4)$, so these bounds suffice for Lemma~\ref{bending}. Its cutoff error sums to at most
\[
 \sum_{j<N}C L_j W_j^{-2}\ee^{-cA_j}
 \le C H^2 c_*^{-1}\ee^{-cA_0}
 \sum_{j\ge0} (4\beta_\circ)^{j/3}
                (1+j)^{4/3}\ee^{-c C_b j}.
\]
Here we used $g_j\ge\tfrac12(1+j/10)^{-2}$. Choose $C_b$ so large that $cC_b>2$ for the smallest exponential rate in use.

Within each final group the coefficients of the incoming waves agree. The two strips have the same amplitude and phases at the entrance of the straight merging segment. Multiplying its normalized two-input field by $\sqrt2$ times the common coefficient makes the output coefficient $\sqrt2$ times the input, without any error from odd components. In particular at the start of stage $j$ the coefficient of an outgoing strip is $(2\pi 2^j/m)^{1/2}a_g$ times a phase common to the entire stage. The squared-modulus sum without the phase is bounded, also for the smooth parameter derivatives. The incoming coefficients have the additional factor $z$ and the conjugate phases. The Fourier estimate at the start of Section~\ref{planar} applies to each of the two signs. Lemma~\ref{lem:merger} gives total error bounded by
\[
 C\sum_{j<N}\left(\frac{A_j^2}{T_j}+W_j^{-2}+T_j\ee^{-cA_j}\right)
 \le C\big(A_0^{-2}+W_N^{-2}+A_0^4\ee^{-cA_0}\big).
\]

\paragraph{Final narrowing and reflection.}
The number of strips is now $m_0$. Reduce $W_N$ to a large fixed width $W_*$ using the single-input version of Lemma~\ref{lem:merger}. Put $l_*=\lceil\log_2(W_N/W_*)\rceil$. Use widths $w_l=2^l W_*$ in reverse order starting with $l=l_*-1$ after a first step from $W_N$. On the step ending at $w_l$, the input width is in $[w_l,2w_l]$. Use time factor $A_0^4(1+l)^2$ and output cutoff $A_0+C_b l$. The input cutoff is that of the preceding step, or $A_N$ on the first step. Use the output cutoff interpolation of Lemma~\ref{lem:merger} on every step, including the first one. Here $l_*\asymp N$ because $\log\mathcal R_N\asymp N$. The first input cutoff contributes at most $C A_0^4(1+l_*)^2\ee^{-c A_N}=o(1)$. The total length is $O_{A_0}(W_N^2(1+N)^2)=o(\mathcal R_N)$ and the total error is bounded by
\[
 C(A_0^{-4}+W_*^{-2}+A_0^4\ee^{-c A_0})+o(1).
\]
The support stays inside its own sector since $A_N W_N=o(\mathcal R_N/m_0)$.

Write $H_f(k)$ for the accumulated phase to this last section and $K_1=K_{W_*}$. Use $d_0,\rho$ and $z_R$ from Section~\ref{ann}, with $\Theta(B)$ replaced by $H_f$. In the Cartesian frame of each final strip let $x$ start at this section. On $x\ge0$ use the potential
\[
 b_0(x)V_{W_*,0}(t)+j_0(t/W_*)F(x)
\]
where $0\le b_0\le1$ equals one near the join and smoothly vanishes by $x=1$, and $j_0$ is the original compactly supported mask on the line from Section~\ref{sect:lens}. The physical field is
\[
 \ee^{\I H_f(k)} d_0(2\pi/m_0)^{1/2} a_g
        \psi_{W_*,0}(t)\,u_c(x,k)\lambda(x-L).
\]
Here $-u_c\!{}^{\prime\prime}+qF u_c=k^2u_c$ with Cauchy data $c$ at $x=0$, and $\lambda$ is the final cutoff of Section~\ref{ann}. Identity \eqref{match} gives exact matching of value and normal derivative. The exit commutator is bounded by $C/\Lambda$ and the mask omission by $C_{F,L}/\sqrt M$. The transverse Laplacian and the remaining guide cost $C_{F,L,M}/W_*^2$, by the same basis expansion and the $H^2$ bound on the real-line state. Derivatives of $\psi_{W_*,0}$ cost the corresponding inverse powers of $W_*$, uniformly in $A_0$.

The speed derivatives satisfy $\partial_k \Theta'\ge1/2$, $|\partial_k^2\Theta'|\le C$ on every piece after $W_*$ and $m$ are sufficiently large. The path beyond the launch has length comparable to $\mathcal R_N$ by the geometric sum of the $L_j$. Thus $H_f'(k)\ge c\mathcal R_N$ and $|H_f''(k)|\le C\mathcal R_N$, with the derivatives taken for the accumulated phase of the segments. The argument leading to \eqref{good} applies with $\mathcal R_N$ as the large parameter in the integration by parts. The scalar shift $e/W_*^2$ lies in a fixed small compact interval. Join at $R$ to Lemma~\ref{inner} as in Section~\ref{ann}, now with $h_0=1$, $a=a_0$ and no deleted angular fraction. In \eqref{launchend} use as $a_g$ its value at the group center. Choosing $m_0$ large controls the grouping error. Once the bounds below and the order of choices are established, the resulting compactly supported $H^2$ field and Lemma~\ref{diag} give \eqref{project}.

\paragraph{Weighted integrals and order of choices.}
Fix a derivative of order at most $P_*$. At the launch it is $O_H(w^{-2})$ by the explicit formulas, including the interpolation. This costs $O(R^{\sigma-(p-1)})$ in $\cost_{p,\sigma}$ for fixed auxiliary parameters. On stage $j$ the derivative is $O(W_j^{-2})$ since $A_j\le W_j^2 T_j$ for large $N$. The area per pair is $O(L_j A_j W_j)$ since $W_j^2T_j/L_j$ is bounded by geometric decay. There are at most $\mathcal R_j/S_j$ pairs. Because the area weight is comparable to $\mathcal R_j^{\sigma-1}$, the stage contributes at most
\begin{equation}\label{pstagecost}
 C \mathcal R_j^\sigma A_j L_j W_j^{1-2p}/S_j
   = C\frac{\mathcal R_j}{L_j}
      \frac{A_j}{\delta_j}\,\mathcal R_j^{\sigma-1}W_j^{4-2p}
   \le C'\frac{1+j}{g_j}\,\mathcal R_j^{\sigma-1}W_j^{4-2p}.
\end{equation}
Constants here may depend on all auxiliary choices preceding $N$. For $1\le p<2$ and $\sigma=p-1$, the last two factors combine to $(W_j^2/\mathcal R_j)^{2-p}$. They decrease geometrically, whereas $(1+j)/g_j\le C(1+j)^3$. Hence the stage sum is bounded independently of $N$. At $\sigma=1$ and $p\ge2$ the sum is at most
\[
 C W_N^{4-2p}\sum_{j<N}(1+j)/g_j
     \le C' W_N^{4-2p} N^3
\]
since $g_j\ge(2N)^{-1}$. This is $O(N^3)$ for $p=2$ and tends to zero for $p>2$.

Final narrowing costs at most
\[
  C \mathcal R_N^{\sigma-1}\sum_{l=0}^{l_*-1}(1+l)^3 w_l^{3-2p}.
\]
This follows from the area bound for a single segment and $l_*\asymp N$. For $p>3/2$ the sum is uniformly bounded. For $1\le p\le3/2$ it is $O((1+N)^4\mathcal R_N^{(3-2p)/3})$, which after multiplication by $\mathcal R_N^{p-2}$ tends to zero. The terminal pieces cost $O(\mathcal R_N^{\sigma-1})$. All constants here may depend on $m_0,W_*$ and the fixed data.

Combining these estimates gives $O(1)$ for the cost at $\sigma=\la(p)$ away from $p=2$, and $O(N^3)$ at $p=2$, $\sigma=1$. For a strict power the extra factor is bounded by $R^{\sigma-\la(p)}$. Throughout the block $r\ge R$ and $\log R\asymp N$. Thus dividing the weight by $G(r)$ in the first case, or by $\log^3(\ee+r)G(r)$ in the second, gives a bound tending to zero since $\inf_{r\ge R}G(r)\to\infty$. The same holds for the divisor $\log^{3+\epsilon'}(\ee+r)$ with any fixed $\epsilon'>0$. This gives the integral bounds in \eqref{costblock}.

For $1\le p\le2$, take $3/8\le s\le1/2$ at the launch. The potential is at least $c M w^{-2}$ on a fixed positive fraction of the angles for either sign. This gives
$\cost_{p,p-1}(V_*)\ge c_p c_*^{1-p}T_{\rm in}$
and $rV_*>1$ there for small $c_*$. For $2\le p\le P_*$ use the final strips on $|t|\le W_*$ in the reflector. There $V_*\ge F(x)$ and the weight in physical area is one. Require $m_0W_*\int F^{P_*}\dd x\ge1$. This proves \eqref{lowerblock}.

To summarize the choices, take the interior tolerance small, $\Lambda$ large and $\nu$ small, then fix $F,L$ and take $M$ large. This controls the exit and the omission by the reflector mask. Fix $C_b$ as above. Put $T_{\rm in}=(1+H)^P$ with a fixed exponent larger than the one in \eqref{launcherr} by at least two, and $c_*=(1+H)^{-P-10}$. Now take $A_0$ large. The resulting inverse powers of $c_*$ in the cutoff bound are dominated by $\ee^{-cA_0}$. Take $W_*$ large to control transverse reflector errors, the $W_*^{-2}$ terms and all derivative bounds on the last segments. In particular differentiating $j_0(t/W_*)F(x)$ gives at most $\nu$ for purely longitudinal derivatives and $O_{F,P_*}(W_*^{-1})$ for the others. Choose $m_0$ large as required above, and then $N$ arbitrarily large. This gives the desired supremum bounds and makes the combined representation bound arbitrarily small. All choices preceding $N$ are independent of $N$. The proof is complete.
\end{proof}

%% file: merge.tex
\subsection{Merging a symmetric pair and reducing the width}\label{sec:merge}

Here $(x,t)$ are Cartesian coordinates along and across a straight
segment. All transverse norms use Lebesgue measure. Let $p_0$ be the
even profile from Section~\ref{sect:lens}, $V^+=Mp_0$ and
$V^-=M(1-p_0)$. Use the sign of $J$ throughout. Write $e,\varphi$
for the ground energy and positive normalized ground state on $\R$
of $-\partial_y^2+qV^{\pm}$. Take $q_-M>\pi^2/4+2$.
Let $A,T$ be independent large parameters.
Use a fixed smooth even cutoff $0\le\upsilon\le1$, equal to one on
$[-1/8,1/8]$ and zero outside $(-1/4,1/4)$. For width $W$ and
center $t_0$ write, with $y=(t-t_0)/W$,
\[
  V_{W,t_0}(t)=W^{-2}\upsilon(y/A)V^{\pm}(y),\qquad
  \psi_{W,t_0}(t)=W^{-1/2}\upsilon(y/A)\varphi(y).
\]
Set $K_W=(k^2-e/W^2)^{1/2}$. All speeds use the positive square root. We take $W$ large
enough in terms of $M,I',J$.

\begin{lemma}\label{lem:merger}
Take $1/3\le b\le1$, $bW\ge W_*$ for a sufficiently large
fixed $W_*$. A segment of length $D=W^2T$ admits a nonnegative
smooth potential
$V$ independent of $q,k$ and a field $u$. On a collar at $x=0$ they satisfy
\[
 V=V_{W,-AW}+V_{W,AW},\qquad
 u=\ee^{\I K_W x}
       \frac{\psi_{W,-AW}+\psi_{W,AW}}{\sqrt2}.
\]
On a collar at $x=D$ they satisfy
\[
 V=V_{bW,0},\qquad
 u=\ee^{\I\Theta(D)+\I K_{bW}(x-D)}\psi_{bW,0}.
\] The same assertion
holds for a single input, replacing the left profiles by $V_{W,0}$
and $\psi_{W,0}$.

Put $B=A$ for a pair and $B=1$ for a single input. In both
versions $V,u$ vanish for $|t|\ge 5AW/4$ and
$\|\partial_{x,t}^\beta V\|_\infty\le C_\beta W^{-2}(1+B/D)^{|\beta|}$
for each fixed $\beta$. The real phase $\Theta$ starts at zero and satisfies
$\partial_k^v(\Theta'-k)=O_v(W^{-2})$ for each fixed $v$.
For $\mathcal E=\ee^{-\I\Theta}(-\partial_x^2-\partial_t^2+qV-k^2)u$
one has
\begin{equation}\label{eq:mergererr}
  \sum_{m=0}^{\lceil D\rceil-1}
  \sup_{\substack{x\in[m,m+1]\cap[0,D]\\ k\in I'}}
    \|\partial_k^v\mathcal E(x,\cdot)\|_{L^2_t}
       \le C(1+B/T)(B^2/T+W^{-2})+CT\ee^{-cA}
\end{equation}
for $0\le v\le4$. The conjugate formulas and estimates apply to the opposite propagation
direction.
\end{lemma}

\begin{proof}
\emph{The even spectral gap.}
Choose a smooth $0\le\alpha\le1$ vanishing on $[0,1/2]$ and
equal to one from $1$ onwards. For $a\ge0$ use
\[
 U_a^+(y)=M\big[(1-\alpha(a))p_0(y)+
              \alpha(a)p_0(y-a)p_0(y+a)\big],\qquad
 U_a^-=M-U_a^+ .
\]
The negative sign changes $|q| U_a^+$ to $|q| U_a^+-|q|M$
in the operator. It therefore suffices to discuss $|q| U_a^+$.
The essential spectrum starts at $|q|M$ by compactness of the
boundedly supported perturbation relative to the free resolvent.
The ground energy is at most $\pi^2/4$ by the first Dirichlet mode
on $[-1,1]$ for $a\le1$, or on $[a-1,a+1]$ otherwise.
The ground state is simple, positive and even by the absolute value
of a minimizer, ODE uniqueness and the Wronskian at infinity.
In particular its gap on the even subspace is positive. For bounded
$a$ the gap is uniform by compactness and norm continuity of the
potentials in $(a,|q|)$.

For $a\to\infty$ the even subspace is unitarily identified with
the half-line $z=y-a\ge-a$ with Neumann condition at $-a$. There
the potential is exactly $|q|Mp_0(z)$ once $a\ge2$. If the even
gap tended to zero, take a subsequence with convergent coupling and
the first two eigenvalues converging to the same limit at most
$\pi^2/4$. The two normalized eigenfunctions are uniformly bounded
in $H^1$, with uniformly exponentially small tails in $|z|$.
Indeed, for either eigenvalue $\lambda$ and eigenfunction $v$, use
$h=c\min(|z|,N)$ in
\[
 \|(\ee^h v)'\|_2^2+
 \int (|q|Mp_0-\lambda-|h'|^2)\ee^{2h}|v|^2\dd z=0 .
\]
The Neumann condition removes the boundary term. For fixed small
$c>0$ the integrand coefficient is at least one for $|z|\ge5/4$,
uniformly for sufficiently large $a$. Let $N\to\infty$.
Local compactness and the tail bound now give two orthonormal
whole-line eigenfunctions at one eigenvalue for the limiting
single well. This contradicts the Wronskian identity. No gap on
the odd subspace is used.

For $a=A$ the positive unit ground state of
$-\partial_y^2+qU_A^{\pm}$, with eigenvalue $e_A$, satisfies
\begin{equation}\label{eq:mergerstart}
 |e_A-e|+
 \left\|\varphi_A-
   2^{-1/2}[\varphi(\cdot-A)+\varphi(\cdot+A)]\right\|_{H^2}
       \le C\ee^{-cA}.
\end{equation}
In fact the bracketed combination with its prefactor has norm
$1+O(\ee^{-cA})$ and residual at $e$ of order $O(\ee^{-cA})$
by the exponential tails of the single well. The translated
Neumann argument with the ground state alone gives $e_A-e=o(1)$
uniformly. Each subsequential limit after translation is a
nonnegative normalized eigenfunction of the limiting whole-line
well, hence its ground state by orthogonality. The uniform even
gap and the spectral theorem now give the eigenvalue and $L^2$
estimates, with the sign fixed by positivity. The equation gives
the $H^2$ bound. We decrease $c$ as necessary below.
In particular
\begin{equation}\label{eq:mergerenergy}
    |\partial_a e_a|\le C\ee^{-ca}\quad(a\ge2).
\end{equation}
Indeed, by differentiating the eigenvalue equation,
$\partial_a e_a=\langle \varphi_a,q(\partial_a U_a^{\pm})
\varphi_a\rangle$. For disjoint wells the differentiated multiplier
is the sum of two translates of odd, compactly supported functions.
Each has zero integral against the square of the corresponding
translated single-well ground state. The remaining terms are
exponentially small by \eqref{eq:mergerstart} with $A=a$ and
the single-well tails.

\emph{The varying profile.}
Use $s=x/D$, $y=t/W$. Move $a$ smoothly and monotonically from $A$ to zero during
the first half of $[0,1]$, then move $l$ smoothly from $1$ to $b$
in the second half, with fixed rescaled cutoffs flat on neighborhoods
of all ends. For one input set $a=0$ throughout. Define
\[
 U(s,y)=l^{-2}U_a^{\pm}(y/l),\qquad
 L=-\partial_y^2+qU,\qquad H=L-E,
\]
where $E$ is the ground energy of $L$, and let $\phi$ be its
positive unit ground state. By dilation the even gap remains
uniform. All positive $s$ derivatives of $U$ are bounded by
$C_jB^j$, since $l$ varies only when $a=0$ and derivatives
of $p_0$ have compact support. With $d(y)=\big||y|/l-a\big|$,
the preceding weighted identity applied to $Hu=f$ gives
\[
 \sum_{i=0}^2\|\ee^{cd}\partial_y^i u\|_2
    \le C\big(\|u\|_2+\|\ee^{cd} f\|_2\big).
\]
Indeed the potential minus $E$ exceeds a positive constant
outside $d\le3$, and $|d'|\le3$. Absorb the weighted pairing with
$f$ there and use the equation for the second derivative.

The isolated eigenpair is smooth by the resolvent projection on
the even subspace. Its $j$th $s$ derivatives are bounded by
$C_jB^j$, in the indicated weighted norms for the state.
To see this, differentiate $H\phi=0$, pair with $\phi$ to find
the energy derivative, use the even gap for the perpendicular
component and the differentiated normalization for the parallel
component. Apply the weighted estimate last. The same argument for
$Hu=f$, $u\perp\phi$, with even $f\perp\phi$, bounds derivatives
of the reduced inverse applied to such data, with a bound of
$C_jB^{j+1}$ when $f=\partial_s\phi$. No derivative of the weight
is needed. Moreover $E=l^{-2}e_a$ and \eqref{eq:mergerenergy} imply
$\int_0^1 |E_s|\dd s\le C$ by monotonicity of $a$.

Set $K=(k^2-W^{-2}E)^{1/2}$, $\Theta'=K$, $\Theta(0)=0$ and
\[
 P=\phi+\frac{2\I K}{T}(H|_{\phi^\perp,\,\mathrm{even}})^{-1}
      \partial_s\phi .
\]
The derivative is perpendicular to $\phi$ by real normalization.
Before clipping use $V=W^{-2}U$ and
$u=W^{-1/2}\ee^{\I\Theta}P$. Direct substitution gives
\[
   D W^{1/2}\mathcal E
     =-2\I K(P_s-\phi_s)-\I K_sP-D^{-1}P_{ss}.
\]
In $L^2_y$ the first term is $O(B^2/T)$, the last is
$O(D^{-1}B^2(1+B/T))$ and the middle one is
$O(W^{-2}(1+B/T)|E_s|)$, including up to four $k$ derivatives.
To pass from the $s$ integral to unit intervals in $x$, use
\[
  D^{-1}\sum_{m=0}^{\lceil D\rceil-1}
    \sup_{x\in[m,m+1]\cap[0,D]} |E_s(x/D)|
 \le \int_0^1 |E_s|\dd s + C B^2/D.
\]
This follows from $\|E_{ss}\|_\infty\le C B^2$, with $E_s$
zero on the last piece if it is short. Scaling back to $t$ gives
the claimed summed bound before clipping.

\emph{Clipping and matching.}
Put $z=y/l$ and $\upsilon_\pm=\upsilon((z\pm a)/A)$.
For $a\ge A/16$ use $\chi=1-(1-\upsilon_+)(1-\upsilon_-)$.
For $a\le A/32$ use $\chi=\upsilon(z/A)$, smoothly interpolating
between the formulas by a fixed function of $a/A$. Then
$\chi=1$ wherever $d\le A/16$, and $\chi=0$ for
$|t|\ge5AW/4$. Replace $U,P$ by $\chi U,\chi P$. This gives
the desired exact end potentials and potential derivative bounds.
In the formula for $D W^{1/2}\mathcal E$ the terms in addition
to the old right side times $\chi$ are
\[
 T[-2\chi_yP_y-\chi_{yy}P+q(\chi-1)\chi U P]
      -2\I K\chi_sP-D^{-1}(2\chi_sP_s+\chi_{ss}P).
\]
All are supported where $d\ge A/16$. Their $L^2_y$ norms,
including up to four $k$ derivatives, are bounded by
$CT\ee^{-cA}$ by the weighted estimates, decreasing $c$ to absorb
fixed powers of $A$. At the right collar the correction vanishes and dilation gives
the exact stated field.

For the pair, on the first unit interval interpolate smoothly
from the desired left field to the clipped field, agreeing on
neighborhoods of either end with the respective expressions.
There $a=A$, $l=1$, and the two input supports are disjoint.
By \eqref{eq:mergerstart} and the tail estimates the profiles
differ in $H^2_y$ by $O(\ee^{-cA})$ after factoring out $W^{-1/2}$.
Also $K(0)-K_W=O(W^{-2}\ee^{-cA})$ through four $k$ derivatives.
Thus on that unit interval the field difference after removing
$\ee^{\I\Theta}$ is $O(\ee^{-cA})$ in $L^2_t$, including two
spatial and four parameter derivatives. The interpolation changes
the bound by $O(\ee^{-cA})$. For one input no interpolation is
necessary.
\end{proof}

One may replace $A$ in the output cutoff by any other large
$A'$, increasing the support bound to $5\max(A,A')W/4$ and adding
$CT\ee^{-cA'}$ to \eqref{eq:mergererr}. Indeed, after $a=0$
and $l=b$ have been reached, interpolate from $\upsilon(z/A)$ to
$\upsilon(z/A')$ by a fixed smooth function of $s$ constant near the
ends. The same clipping computation applies since all $s$
derivatives of $P$ vanish there.

Multiplication by $\sqrt2$ takes two identical input coefficients
of size one to a single coefficient of size $\sqrt2$. Hence the sum
of their squared moduli is preserved. If the remaining width $W$
must be reduced to a fixed $W_*$, take consecutive one-input segments,
halving until the last ratio can be chosen in $[1/2,1]$. For fixed $A,T$ the total
length is $O(TW^2)$ and the accumulated bound in
\eqref{eq:mergererr} is
\[
   O\big((T^{-1}+T\ee^{-cA})\log(2W/W_*)+W_*^{-2}\big)
\]
by the geometric sum of inverse squared widths. For any fixed
$p\ge1$ a segment at width $w$ with $B\le D$ contributes at most
$C_{p,\beta}ATw^{3-2p}$ to the unweighted Cartesian integral
$\int |\partial^\beta V|^p\dd x\dd t$, directly from the support,
length and supremum bounds.

%% file: bend.tex
\subsection{Transport through a curved strip}\label{bend}
In a straight guide of width $W$, truncation of the transverse state contributes at most $CLW^{-2}\exp(-cA)$ over length $L$. Bending it costs little if its curvature is much smaller than $W^{-3}$. The speed of transverse displacement in a fixed Cartesian frame need not be smaller than $W^{-1}$. The use of exact normal coordinates is important here.

\begin{lemma}\label{bending}
Let $\Gamma(s)$ be a smooth plane curve parametrized by arclength, $0\le s\le L$, with unit normal $N(s)$ and signed curvature $\kappa(s)$, straight on end collars. Suppose $L\ge1$ and
\[
  |\partial_s^i\kappa|\le C_i S L^{-2-i}\quad(i\ge0),\qquad S\le L.
\]
Assume $L\le W^4$ and that $(s,t)\mapsto \Gamma(s)+tN(s)$ is injective on $|t|<AW/2$. Let $A,W$ be large, and put $\delta_b=W^3S/L^2$. If $A\delta_b$ is sufficiently small, the physical potential $V_{W,0}(t)$ of Lemma~\ref{lem:merger} admits a field equal on the end collars to
\[
   \ee^{\I\Theta(s)}\psi_{W,0}(t),\qquad
   \Theta(0)=0,\quad\Theta'=K_W\ \text{on those collars}.
\]
It vanishes outside $|t|<AW/4$. The phase is real with $\partial_k^v(\Theta'-k)=O_v(W^{-2})$. The residual $\ee^{-\I\Theta}(-\Delta+qV-k^2)u$ has the summed bound of \eqref{eq:mergererr}, using $s,L$ in place of $x,D$, with right side
\begin{equation}\label{benderr}
 C\big(\delta_b+ L W^{-2}\ee^{-cA}\big) .
\end{equation}
All fixed Cartesian derivatives of the potential are $O_\beta(W^{-2})$. Reflected curves with the same width and arclength give identical phases.
\end{lemma}

\begin{proof}
Put $h=1-\kappa t$. The metric in these coordinates is $h^2\dd s^2+\dd t^2$, with $1/2<h<2$. The Laplacian is
\begin{equation}\label{lapstrip}
 \Delta=\partial_t^2-\kappa h^{-1}\partial_t+
      h^{-2}\partial_s^2+\kappa' t h^{-3}\partial_s.
\end{equation}
The derivative claim follows from $\nabla=N\partial_t+\Gamma'h^{-1}\partial_s$, the curvature bounds and $|\kappa^{(i)} t|\le C_i A\delta_b W^{-2}L^{-i}$. Write $y=t/W$. For a trial speed $K$ close to $k$, consider on the full line
\[
 H(s,K)=-\partial_y^2+qV^\pm(y)
   + W^2 K^2 \big((1-\kappa W y)^{-2}-1\big)\xi(y/A),
\]
where $\xi$ is even, smooth, equal to one on $[-1/4,1/4]$ and zero outside $(-1/2,1/2)$. Interpret the added term as zero off this support. Its supremum is at most $C A\delta_b$. For any fixed $a,v$ its derivatives $\partial_{s/L}^a\partial_K^v$ are bounded pointwise by $C_{a,v}\delta_b |y|$ on the support. Indeed every differentiated denominator gives a factor $O(SW|y|/L^2)$ and this is uniformly small. The notation $\partial_{s/L}$ means $L\partial_s$.

The unperturbed single well has a uniform gap on the full line by simplicity, compactness of $J$ and separation from the essential spectrum. Thus the perturbed operator has a uniformly isolated ground energy $E(s,K)$ and real normalized positive ground state $\Phi$. They vary smoothly. The eigenfunction and its first two $y$ derivatives have a uniform exponential $L^2$ bound as in Lemma~\ref{lem:merger}. Furthermore
\begin{equation}\label{bendder}
 |\partial(E-e)|+\sum_{i=0}^2\|\ee^{c|y|}\partial_y^i\partial(\Phi-\varphi)\|_2
 \le C_{a,v}\delta_b,\qquad
 \partial=\partial_{s/L}^a\partial_K^v,\quad a+v\le 7 .
\end{equation}
To verify the order-zero estimate, interpolate the added term by a scalar in $[0,1]$ and integrate its eigenpair derivative. For every derivative, the differentiated potential on an exponentially localized input costs $C\delta_b$ in a slightly weaker exponential weight by the pointwise estimate above. Differentiate the eigenvalue equation, project on the state, invert on its orthogonal complement and use the differentiated normalization and the weighted inequality as in Lemma~\ref{lem:merger}. Start with an exponent below the common exterior decay rate and decrease it a finite number of times to absorb factors $|y|$. This yields \eqref{bendder}, including the interpolation derivative for the order-zero assertion. In particular there is no factor $A$ in this bound.

Choose the speed from
\[
 K^2+W^{-2}E(s,K)=k^2,\qquad \Theta'(s)=K .
\]
For $W$ large the left side is strictly increasing on a fixed neighborhood of $I'$ bounded away from zero, and its difference from $K^2$ is $O(W^{-2})$. This gives a unique root there. Implicit differentiation gives $K-k=O(W^{-2})$ and $|\partial_{s/L}^i K|\le C W^{-2}\delta_b$ for $i=1,2$, through four further derivatives in $k$. The ground energy is unchanged when $\kappa$ changes sign, by reflection $y\mapsto-y$.

Use
\[
 u=W^{-1/2}\ee^{\I\Theta(s)} P(s,t/W),
 \qquad P(s,y)=\upsilon(y/A)\Phi(s,K(s),y).
\]
On the support of $P$ the transverse eigenvalue equation and the choice of $K$ cancel the term $h^{-2}K^2-k^2$ together with the principal transverse operator. The mask and cutoff errors are $O(W^{-2}\ee^{-cA})$ in transverse norm. The remaining terms after dividing by $W^{-1/2}\ee^{\I\Theta}$ are
\[
 \frac{\kappa}{Wh}P_y
 -h^{-2}\big(2\I K P_s+\I K_sP+P_{ss}\big)
 -\kappa' W y h^{-3}\big(\I K P+P_s\big).
\]
By \eqref{bendder} their $L^2_y$ norms are bounded by
$C\big(S/(W L^2)+\delta_b/L+SW/L^3\big)$, also after up to four $k$ derivatives. On summation the first term costs $C S/(WL)$. In the uses below $L\le W^4$. Under that condition $S/(WL)\le\delta_b$ and \eqref{benderr} follows. Without it one retains $C S/(WL)$ as an extra summand.
\end{proof}

%% file: iteration.tex
\section{Free gaps and the infinite sum}\label{iterate}

\begin{lemma}\label{gap}
Let $U_0$ range over the bounded class of compactly supported real potentials in Section~\ref{innersection}. Fix a ball $\mathcal B$ and $\delta>0$. There is $R_0$ such that for every bounded real $Y$ agreeing with $U_0$ on $|x|\le R_0$, every normalized eigenfunction of $-\Delta+Y$ at $k^2$ with $k\in I$ has $L^2(\mathcal B)$ norm below $\delta$. The same conclusion holds on the connected exterior $\Omega=\{|x|>j\}$ of any fixed closed ball centered at zero if $\mathcal B$ is replaced by any compact set in $\Omega$. In this case allow any distributional solution of $(-\Delta+Y-k^2)u=0$ on $\Omega$ with $\|u\|_{L^2(\Omega)}\le1$.
\end{lemma}
\begin{proof}
First, for every bounded compactly supported real $W$, $-\Delta+W$ has no positive eigenvalue. In the free exterior expand $r^{n/2}u$ in spherical harmonics. At wave number $k>0$ the coefficient of degree $l$ solves $-v''+[l(l+d-2)+n(n-2)/4]r^{-2}v=k^2 v$. The only square-integrable solution there is zero. Indeed, divide the derivative component by $k$ and remove the free rotation at speed $k$. The resulting vector solves a first-order system with integrable coefficient matrix. Its fundamental matrix and inverse are bounded by Gronwall's inequality and converge by integration, so a nonzero solution has a nonzero limiting vector in the rotating coordinates. Its first component in the original coordinates is a nontrivial sinusoid up to $o(1)$, incompatible with square integrability. This argument also applies to complex solutions.

Thus $u$ is compactly supported. Take a cube in $\R^d$ of side $b$ with its support in the interior, and put $v=\ee^{t x_1}u$, $t>0$. Use the orthonormal Fourier basis with first frequencies $p_1=(2j+1)\pi/b$ and ordinary periodic frequencies in the other variables. The function vanishes near the boundary, so integration by parts gives
\[
  \|Wv\|_2
   = \|(-\Delta+2t\partial_1-t^2-k^2)v\|_2
   \ \ge\ (2\pi t/b)\|v\|_2
\]
from the imaginary part of each multiplier. Large $t$ forces $u=0$.

For the exterior assertion the spherical expansion gives zero on a nonempty open set. We recall why this propagates for a locally bounded coefficient on a connected open set. With $r$ measured from any interior point and $t=\log r$, for a positive half-integer $\tau\in\N+1/2$ we have
\[
 \tfrac{\tau}{2}\|r^{-\tau}v\|_{L^2(r^{-d}\dd x)}
 \le \|r^{2-\tau}\Delta v\|_{L^2(r^{-d}\dd x)}
\]
for $H^2$ functions compactly supported away from the point. In $\dd t\dd\omega$ the conjugated multiplier on a harmonic of degree $l$ is $(\I\xi+\tau-l)(\I\xi+\tau+l+d-2)$, proving the bound by Plancherel. If $u$ vanishes near the point, apply the estimate to a cutoff of $u$ in any ball compactly contained in the domain about that point. Take the cutoff equal to one up to radius $a$ inside the ball. Absorb the bounded multiple of $r^2u$ for large $\tau$. The commutator is supported in $r\ge a$ and has weighted norm at most $C a^{-\tau}$. Restricting the left side to $r\le a'<a$ and letting $\tau\to\infty$ gives vanishing up to $a'$. Overlapping balls propagate the vanishing. Local $H^2$ regularity follows from the equation.

If either conclusion failed, take the indicated solutions for radii tending to infinity with wave numbers converging in $I$ and interior potentials converging weak-star to $U_0$. On each fixed compact subset of the domain the potentials are eventually uniformly bounded. Interior elliptic estimates give locally uniform $H^2$ bounds on the eigenfunctions. A diagonal subsequence converges strongly in $L^2$ on compact sets. Its limit has $L^2$ norm at most one on the domain, norm at least $\delta$ on the target compact set and solves the limiting equation in distributions. Indeed for any compactly supported test function the product with the eigenfunctions converges in $L^1$, allowing passage to the weak-star limit of the potentials. In the whole-space case the limiting Laplacian lies in $L^2$, hence the limit is in $H^2$. This contradicts the preceding argument with $W=U_0$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{main} and \ref{near}]
Choose $f_j\in C_c^\infty(\R^d)$ forming a dense sequence in $L^2$. Enumerate the admissible pairs with rational $p,\sigma$ for the strict powers, rational $p$ for the weights with $G$ (including $p=1$), and rational $\epsilon'>0$ for the logarithmic weights. In dimension two also include the one combined weight with $G$ and the third power of the logarithm. Include any prescribed finite list separately. Start with $W=0$. Choose $0<\epsilon_i<2^{-i}$, $i\ge2$, with $\sum_i\epsilon_i<\delta/3$. At step $i$ let
\[
 I_i=[1/i,i],\qquad J_i=(-1)^i[1/i,i].
\]
Use as $W$ the sum constructed so far. Take a centered ball containing the support of $W$ and the ball of radius $i$, and on it the class of interior potentials of norm at most $i(1+\|W\|_\infty)$. This contains every $qW+B_0$ with $|q|\le i$, $\|B_0\|_\infty\le i$ and $B_0$ supported in the ball of radius $i$.

Apply Lemma~\ref{gap} to this class, $I_i$, the ball of radius $i$ and tolerance $1/i$. Apply also its exterior version for every integer $1\le j<i$ with target $j+1/i\le |x|\le i$ and the same tolerance. Take the maximum of these finitely many radii. Place the next annulus beyond the resulting radius and all previous supports with a free gap of width at least $i$. Use Proposition~\ref{block} for $d\ge3$ or Proposition~\ref{plane} for $d=2$ with this class, $I_i,J_i$, $f_1,\ldots,f_i$, $P_*\ge i$, tolerance $\epsilon_i$ and the first $i$ pairs of the enumeration. Include the pair $(p,v)=(2,\mathbf{1})$ with constant weight $v\equiv1$, and the prescribed finite list, at every step. Choose $P_*$ large enough to cover the prescribed derivative orders. Use also \eqref{lowerblock} and the extra choices of $M$ and distance in Sections~\ref{primitive} and \ref{negative} below.

The disjoint sum $V$ is nonnegative, smooth and locally finite. The bounds on each fixed derivative tend uniformly to zero. Disjoint supports give the asserted smallness by summation, and \eqref{lowerblock} gives the claimed divergences at each unrelaxed boundary power. For a fixed derivative, summability for the enumerated pairs follows after discarding finitely many compactly supported pieces. For a strict pair choose a rational $p'<p$ and a rational $\sigma'>\sigma$ with $\sigma'<\la(p')$. Compare the integrands on the tail where the derivative has modulus at most one. For a boundary pair with $G$ and irrational $p$, interpolate between rational exponents on the same side of $\pc$. Indeed $\la$ is affine there, and H\"older's inequality applies to the geometric mean of the two integrands with their common denominator $G$. At $\pc$ compare with a smaller positive rational logarithmic increment. This proves all integral assertions.

Fix any real $q\ne0$, any bounded compactly supported real $B_0$, and put $H=-\Delta+qV+B_0$. Retain the infinite subsequence with the sign of $J_i$ equal to the sign of $q$. At each sufficiently late retained step take $U_0=qW+B_0$ and write $S_i=\{k^2:k\in G_{q,U_0}\}$, using the empty set at earlier steps. For a fixed $K_l=[1/l,l]$, $l\ge2$, and the scalar spectral measure $\mu_j$ of $f_j$ we have eventually
\[
 |K_l\setminus S_i|\le2i\epsilon_i,\qquad
 \mu_j(S_i)\le\epsilon_i^2 .
\]
The first bound uses the derivative of $k^2$ on $I_i$. The second uses that later annuli do not change the estimate for an arbitrary bounded exterior continuation. Both sequences are summable. Along the retained subsequence $N_l=\limsup_i(K_l\setminus S_i)$ is Lebesgue null. Every point of $K_l\setminus N_l$ lies in every sufficiently late $S_i$, while $\mu_j(\limsup_i S_i)=0$. The projection onto $K_l\setminus N_l$ therefore kills every $f_j$ and vanishes by density. The countable union $\bigcup_l N_l$ carries the positive spectral measure of every vector for this fixed $(q,B_0)$. This argument permits different null sets for different parameters.

At any positive eigenvalue a normalized eigenfunction would have norm below $1/i$ on the ball of radius $i$ for all large retained $i$ by Lemma~\ref{gap}. This contradicts normalization. Arbitrarily large free balls give Weyl sequences at every $|\zeta|^2\ge0$ by multiplying $\ee^{\I\zeta\cdot x}$ by translated, dilated, $L^2$-normalized smooth cutoffs. The residual is $O_\zeta(b^{-1}+b^{-2})$ at ball radius $b$. For $q>0$ and $B_0=0$ nonnegativity excludes negative spectrum, and the quadratic form excludes a zero eigenfunction since an $L^2$ function of zero gradient is zero. This proves both theorems.
\end{proof}

\input{exterior}

\input{nonlocal}

\input{packing}
\input{packing-supported}

\subsection{The gradient of the radial primitive}\label{primitive}
The example can be chosen to satisfy
\[
 P(r,\omega)=\int_0^r V(t\omega)\dd t,\qquad
 \cost_{2,0}(|\nabla P|)=\infty .
\]
This explains directly why Safronov's condition \cite[Theorem 1.1]{Saf} does not apply. Use the part $3/8\le s\le1/2$ of ramp zero in each annulus and the central halves of the angular patches. Here $a=1$, $M_Z=1$ throughout the preceding part of this ramp, and $g=1$. The new contribution to $P$ on these patches is
\[
 \left(\int_R^{R+sD_0}C(t)\eta((t-R)/D_0)\dd t\right)
 \sum_{j=1}^n V_1^{\sg}(y_j),
 \qquad V_1^+=V_1,\quad V_1^-=M-V_1 .
\]
The integral in parentheses is at least $cT_0$, since $\eta=1$ from $s=1/4$ on. The spherical gradient has $L^2$ norm at least $c_d mT_0$ on this union by uniform metric comparability, $M\ge1$, nonconstancy of $p_0$ and the lower period bound following \eqref{period} applied to the squared gradient. The lower bound is uniform as the Gevrey order changes, since $p_0$ rises by one on a fixed interval and Cauchy--Schwarz bounds the integral of $|p_0'|^2$ from below. The spherical gradient from all earlier annuli is fixed in $L^2$ before this choice of $N$. Increase $N$ at each step so its norm is below half this lower bound. Using $|\nabla P|^2\ge r^{-2}|\nabla_{\sph}P|^2$, the contribution is at least $c D_0 R^{-2}m^2T_0^2=cT_0^3$. The intervals are disjoint and $T_0\ge1$. For $d=2$ use the launch on the entire circle, with $D_{\rm in},T_{\rm in},\eta(2s)$ in place of $D_0,T_0,\eta(s)$. The same subinterval has the required properties and the period average on the circle is exact.

Safronov's alternative condition \cite[Theorem 1.2]{SafDiv} would give $|x|^{-n/2}V=\operatorname{div} Q$ with $Q\in L^2(\R^d)$. Pair with a smooth nonnegative radial cutoff equal to one on $[R,2R]$, supported in $[R/2,3R]$ and of gradient $O(1/R)$. The first ramp alone has $\int V\dd r\dd\omega\ge c$ there. Thus the pairing on the left is at least $c R^{n/2}$ while the right is bounded by $C\|Q\|_2 R^{d/2-1}$. These bounds are incompatible as $R\to\infty$.

\subsection{The opposite sign below zero}\label{negative}
One can arrange at the same time that for every $q<0$ and every bounded real compactly supported $B_0$, the negative eigenvalues $E_j$ of $-\Delta+qV+B_0$, counted with multiplicity, satisfy
\begin{equation}\label{negmom}
                  \sum_{E_j<0}|E_j|^s=\infty\qquad(s>0).
\end{equation}
The negative spectrum is discrete by relative compactness of the perturbation of the free Laplacian, using Rellich's theorem and vanishing tails. This calculation in particular checks consistency with the sufficient condition in \cite[Theorem 2]{Saf2} involving $s=1/2$ for the two signs.

Use the stages $i$ with negative sign and choose $M\ge i$ there. First let $d\ge3$. Consider an interval of fixed positive length in the last ramp's $s$ variable on which $a=A$. In the central halves of the angular patches take the period centers $y\in(2\pi\Z)^n$. On the angular boxes given by distance at most $1/\sqrt A$ in each coordinate from these centers, $M_Z=1$ and the negative-sign profile has $U=nMA$. Hence $V\ge c_d M\chi_N$. There are at least $c_d m^n$ centers in total by Section~\ref{patches}, taking smaller central cubes if needed. At the middle radius of this interval one can place a disjoint Euclidean ball of radius $\alpha_d/\sqrt{\chi_N}$ around each center, with $\alpha_d>0$ small and fixed. Indeed the physical transverse length is comparable to $R/(m\sqrt A)=1/\sqrt{\chi_N}$ by uniform coordinate bounds, and the radial length is comparable to $D_N=T_0/\chi_N$. Shrink $\alpha_d$ to account for the fixed ramp interval. Here $\chi_N=1/(c_*K_*)\le1$.

Before increasing $N$ we have already fixed $\chi_N$. Require
$m^n\chi_N^{\,i}\ge i$ by taking $N$ sufficiently large. Use a normalized rescaling of a fixed smooth bump on each ball. Its kinetic energy is at most $C_d\chi_N$. For any fixed $q<0$ the balls eventually avoid the support of $B_0$ and the Rayleigh quotients are at most $(C_d-c_d|q|M)\chi_N\le-\chi_N$. The same bound holds on their span by disjointness. The min--max principle thus gives at least $c_dm^n$ eigenvalues below or equal to $-\chi_N$. For any fixed $s>0$ and $i\ge s$, the sum in \eqref{negmom} is at least $c_dm^n\chi_N^s\ge c_di$. This proves divergence without adding counts from different stages. 

For $d=2$, the last straight narrowing segment ends at width $W_*$. In the constant end collar the potential is $M/W_*^2$ for $|t|\le W_*$ on negative stages, since $p_0=0$ there and the mask equals one. This collar has length at least $c A_0^4W_*^2$ by the choice of the fixed cutoffs. Place one ball of radius $c' W_*$ there per final group. After fixing $W_*$ choose $m_0$ so large that $m_0 W_*^{-2i}\ge i$. The same rescaling and min--max argument with $\chi_N$ replaced by $W_*^{-2}$ proves \eqref{negmom}.

For $q>0$ a bounded compact perturbation can create only finitely many negative eigenvalues by Neumann bracketing at a sphere enclosing its support. We make no assertion about zero eigenvalues with arbitrary $B_0$.

\section{Genericity with weighted integral norms}\label{generic}
Fix $G$ as in \eqref{boundary}. Let $\mathcal X$ be the cone of nonnegative smooth functions whose derivatives of all orders, including order zero, lie in $C_0$ and have finite integrals for every admissible pair. Give it the topology of the following norms of differences, for every $\beta$ and every pair in the countable enumeration in the proof of Theorem~\ref{near}.
\[
  \|\partial^\beta V\|_\infty,\qquad
  \wc_{p,v}(\partial^\beta V)^{1/p}.
\]
The interpolation argument above shows that these conditions describe the same class. The topology is completely metrizable. Indeed uniform limits of all derivatives identify a smooth limit in the cone, and the weighted norm limits agree with it on compact sets by local integrability of the weights.

\begin{corollary}\label{genericresult}
In $\mathcal X$ the potentials satisfying both spectral conclusions \textup{(i)} and \textup{(ii)} of Theorem~\ref{main} form a dense $G_\delta$. This also holds with the additional weights \eqref{boundary} omitted from both the space and its topology.
\end{corollary}
\begin{proof}
Take $0\le\chi\le1$ smooth, compactly supported and equal to one near zero. The functions $\chi(x/R)V(x)$ approximate $V$ in these norms by the product rule and vanishing tails. Given a nonnegative compactly supported smooth $W$, add a potential from Theorem~\ref{near} with any finitely many of the indicated integrals and supremum norms as small as desired. The latter smallness follows by taking $P_*$ large enough at every step. Conclusion \textup{(ii)} absorbs $qW$ into the perturbation. For every $V\in\mathcal X$ the spectrum contains $[0,\infty)$ for the indicated operators by cutoff plane waves translated far enough out. When $q>0$ and $B_0=0$, nonnegativity again excludes negative spectrum and a zero eigenvalue. Thus \textup{(ii)} implies \textup{(i)} and density follows in either space.

Restrict to $1/i\le |q|\le i$ and perturbations $B_0$ in the weak-star compact real ball of radius $i$ on the ball of radius $i$ in space, extended by zero. The operators vary continuously in norm resolvent sense in $(V,q,B_0)$. Indeed weak-star convergence in this ball gives norm convergence of the multiplication operators from $H^1$ to $H^{-1}$. The products of two $H^1$ unit vectors restricted to the ball are relatively compact in $L^1$ by Rellich's theorem and Cauchy--Schwarz. Uniformly bounded linear functionals converging pointwise converge uniformly on this compact closure. The other potentials converge in supremum norm. The resolvent identity at a sufficiently negative common shift and the uniform form bound for the inverses $H^{-1}\to H^1$ give the assertion.

For each fixed vector, the finite spectral measure depends weakly continuously on these parameters by continuous functional calculus for $C_0(\R)$ and constancy of the total mass. Multiply it by the bounded continuous function $\max(E,0)/(1+|E|)$ to detect just the positive spectrum. The resulting finite measures still vary weakly continuously.

For completeness, atomless finite measures form a $G_\delta$. Measures having an atom of mass at least $1/m$ form a closed set, since a weakly convergent sequence is tight, the corresponding locations have a convergent subsequence and closed neighborhoods of the limit retain that mass. Singular measures also form a $G_\delta$. For every $m\ge1$ require some open $O$ of length $<2^{-m}$ with mass outside $O$ below $2^{-m}$. Each requirement is open by upper semicontinuity on closed sets. A singular measure satisfies them by outer regularity of Lebesgue measure. Conversely the limsup of the chosen open sets is null and carries the measure by summability.

Impose both properties for a countable dense list of vectors. The union of their Lebesgue-null carriers is null. The positive spectral projection of its complement and all positive point projections vanish by density. In the product of the potential space and the compact parameter set the bad triples thus form a countable union of closed sets. Each projects to a closed set of potentials by compactness of the parameter set. Taking the complement of the union over these sets and $i$ gives the asserted $G_\delta$.
\end{proof}

\paragraph{Simultaneous divergences.}
A dense $G_\delta$ may also be chosen with the unrelaxed boundary divergences of Theorem~\ref{main} and the divergent primitive gradient integral. Require divergence of $\int_{\{rV>1\}}V\dd r\dd\omega$, of $\cost_{m,b_*}(V)$ for all integers $m\ge\pc$, and of $\cost_{2,0}(|\nabla P|)$. These are $G_\delta$ conditions by Fatou's lemma and local $C^1$ convergence. The set $rV>1$ uses a strict inequality. The origin may be omitted. On $rV>1$ one has $r^{p-1}V^p\ge V$, giving the first branch of the boundary. For the other branch compare with an integer $m\ge p$ where $V\le1$ on the tail. Density with these conditions follows from the same construction. On the first-ramp regions used for \eqref{lowerblock} one has $rV\ge4M/(9c_*)>1$ since $c_*\le1/(8T_0)$, with $T_{\rm in}$ in the planar case. Adding a smooth compactly supported nonnegative function preserves the lower bounds and changes the gradient of the primitive by a term of finite $\cost_{2,0}$, of size $O(1/r)$ at infinity.

%% file: exterior.tex
\subsection{An inverse moment for every local source}\label{exterior}

For the potential constructed above, put $H=-\Delta+qV+B_0$ as in Theorem~\ref{main}(ii). For $f\in L^2$ let $\mu_f$ be its spectral measure. The inverse moment in this statement is the one that enters rank-one spectral averaging, as in the Simon--Wolff criterion \cite{SW} and \cite[Lemma 11.2]{OA}. We give the argument for the continuum directly.

\begin{proposition}\label{inversemoment}
For every nonzero compactly supported $f$,
\begin{equation}\label{moment}
      \int_\R\frac{\dd\mu_f(\lambda)}{(\lambda-E)^2}=\infty
\end{equation}
at all $E>0$ except possibly a locally finite set depending on $H,f$. For a fixed $f$, the perturbations $H+t\langle f,\cdot\rangle f$ have purely singular continuous spectrum on $(0,\infty)$ for all real $t$ except a countable set. Here the inner product in the perturbation is linear in its second entry.
\end{proposition}
\begin{proof}
The gap choices imply that any $L^2$ solution of $(H-E)u=0$ on $|x|>j$ for an integer $j\ge1$ vanishes there. Indeed, after normalization the norm on $j+1/i\le |x|\le i$ is less than $1/i$ at every sufficiently large retained step. This property applies to all exterior solutions, with no restriction on the boundary data.

Take $D$ a ball of integer radius centered at zero containing $\operatorname{supp} f$ in its interior, and let $H_D$ be the Dirichlet operator on $D$. If the integral is finite, spectral calculus gives $u\in H^2(\R^d)$ with $(H-E)u=f$ since $E$ is not an eigenvalue. The exterior assertion forces $u=0$ outside $D$. Thus both its boundary traces vanish. Off the discrete Dirichlet spectrum we must have
\[
             F(E)=0,\qquad F(z)=\partial_\nu (H_D-z)^{-1}f\big|_{\partial D}.
\]
This boundary-valued function is meromorphic by compact resolvent, the elliptic $H^2$ estimate and the trace theorem. It is not identically zero. Otherwise the projection of $f$ to every Dirichlet eigenspace would have zero normal derivative by taking residues. It also has zero trace, so extension by zero would give a compactly supported solution on the whole space at that eigenvalue. The cube argument of Lemma~\ref{gap} excludes this for every real energy and bounded real potential. Completeness of the Dirichlet eigenfunctions would imply $f=0$. A scalar pairing of $F$ that is not identically zero has isolated zeros, also after clearing its local poles. Adjoining the Dirichlet spectrum proves the first assertion.

At a positive eigenvalue of the rank-one perturbation an eigenvector would have nonzero pairing with $f$, since $H$ has no such eigenvalue. Hence the moment is finite and the vector is a multiple of the unique $u$ above. The scalar condition $1+t\langle f,u\rangle=0$ permits at most one $t$ for this energy. Trace class invariance of the absolutely continuous part \cite{RSIII} and compact perturbation invariance of the essential spectrum finish the proof.
\end{proof}

The possible exceptions in \eqref{moment} are necessary. Given $E>0$ choose $f=(H-E)u$ for nonzero $u\in C_c^\infty$. Its inverse moment equals $\|u\|_2^2$. In contrast, the local right inverses obtained in the proof of \cite[Proposition 2.1]{BY} give a finite inverse moment for \emph{every} compactly supported source on a common full-measure set of energies for the operator before averaging. This contrast already appears before deciding the spectral type by averaging.

%% file: nonlocal.tex
\subsection{Bounded operators supported on a ball}\label{nonlocal}

For a bounded operator $K$, support on a ball $D$ means $K=\one_D K\one_D$. It may have infinite rank. Write $\langle x\rangle=(1+|x|^2)^{1/2}$. The distinction between multiplication and such an operator affects which eigenvalues can occur.

\begin{lemma}\label{localk}
For any bounded real multiplication potential $Y$, $A=-\Delta+Y$ and any bounded self-adjoint operator $K$ supported on a ball $D$, the absolutely continuous parts of $A$ and $A+K$ are unitarily equivalent.
\end{lemma}
\begin{proof}
We show that $\ee^{-(A+K)}-\ee^{-A}$ is trace class. For $0<s\le1$ the Gaussian kernel bound from the product formula for bounded $Y$ gives
\[
  \|\ee^{-sA}\one_D\|_{\mathfrak S_1}\le C_D s^{-d/2}.
\]
Indeed factor it as
$(\ee^{-sA/2}\langle x\rangle^{-h})(\langle x\rangle^h\ee^{-sA/2}\one_D)$
where $h>d/2$. Both Hilbert--Schmidt norms are $O_D(s^{-d/4})$ by integration of the squared Gaussian kernel, using boundedness of $D$ for the second factor.

Iterate Duhamel's formula. The degree $l\ge1$ term is $(-1)^l$ times the integral of
$\ee^{-s_0A}K\ee^{-s_1A}\cdots K\ee^{-s_lA}$
over $s_i\ge0$, $\sum s_i=1$, in the first $l$ coordinates. One $s_i\ge1/(l+1)$, and that heat factor is adjacent to a $K$. Use the preceding trace norm bound or its adjoint, inserting $\one_D$ there. Bound the other heat factors together by $\ee^{\|Y\|_\infty}$. The trace norm of the term is thus at most
$C_D\ee^{\|Y\|_\infty}(l+1)^{d/2}\|K\|^l/l!$.
On the interior of the simplex the product is continuous in trace norm by the same factorization and the operator-norm continuity of the semigroup at positive times. The expansion converges to the stated difference by the usual bounded perturbation series, or by the factorial bound on the remainder from iterating Duhamel's formula. Summability proves the claim. By Kato--Rosenblum \cite{RSIII} the exponentials have equivalent absolutely continuous parts. The smooth bijection $E\mapsto\ee^{-E}$ with smooth inverse on $(0,\infty)$ transfers this equivalence to the generators.
\end{proof}

\begin{proposition}\label{nonlocalresult}
For the examples constructed in Theorems~\ref{main} and \ref{near} we have the following additional properties. Fix any $H=-\Delta+qV+B_0$ as in Theorem~\ref{main}(ii). For every bounded self-adjoint $K$ supported on a ball, the spectrum of $H+K$ contains $[0,\infty)$ and its positive spectral measures are singular. Its positive eigenvalues are locally finite with finite multiplicities, and every corresponding eigenfunction vanishes outside any sufficiently large ball containing the support of $K$. For each fixed $(H,K)$ the spectrum of $H+tK$ on $(0,\infty)$ is purely singular continuous for all real $t$ except a countable set. For fixed $T,M>0$ only finitely many pairs $(t,E)$ with $|t|\le T$ and $0<E\le M$ give an eigenvalue $E$ of $H+tK$.
\end{proposition}

\begin{proof}
Lemma~\ref{localk} proves singularity and the same free balls give the essential spectrum inclusion. Every positive eigenfunction solves the unperturbed exterior equation outside an integer-radius ball containing the support of $K$. Section~\ref{exterior} forces it to vanish there. If the original ball is not centered, unique continuation on its connected exterior extends this vanishing to that exterior. The restriction to the enclosing centered ball is therefore a Dirichlet eigenfunction in the ball with zero normal trace. The Dirichlet operator plus the bounded perturbation has compact resolvent, proving local finiteness and finite multiplicities.

Fix one such ball $D$ and vary $t$. Write $A(t)=H_D+tK$ on the Dirichlet domain $H^2(D)\cap H^1_0(D)$. This is a self-adjoint analytic family with compact resolvent and constant domain. By Rellich's analytic perturbation theorem \cite[Ch.~VII, \S3]{Kato}, one can enumerate its eigenvalues and an orthonormal eigenbasis by countably many real analytic branches on each interval $(-m,m)$. Work there and exhaust by positive integers $m$. The vectors are analytic also in the domain norm since $H_D u(t)=(E(t)-tK)u(t)$. Thus their normal traces are analytic into $L^2(\partial D)$.

Discard the countably many coincidences of pairs of eigenvalue functions which are not identically equal. Each class of identically equal branches is finite by compact resolvent. For the corresponding normal traces consider the determinant of their Gram matrix. At $t=0$ it is positive, since a linear combination with zero normal trace would extend by zero to a compactly supported eigenfunction of the local operator $H$, excluded at \emph{every} real energy by Lemma~\ref{gap}'s cube argument. The real analytic determinant has at most countably many zeros. Off the union of all these countable sets there is no nonzero vector with zero normal trace in any Dirichlet eigenspace. This excludes every positive whole-space eigenvalue at such parameters.

Finally take $m>T+1$. Differentiation for a normalized branch gives $|E'(t)|=|\langle u(t),K u(t)\rangle|\le\|K\|$. Only branches with $E(0)\le M+T\|K\|$ can contribute to the indicated rectangle. There are finitely many by semiboundedness and compact resolvent. Among these branches the nonidentical coincidences and Gram determinant zeros in $[-T,T]$ are finite by analyticity on the larger interval. This proves the last assertion as well.
\end{proof}

The exception for supported operators is real. For $E>0$ and a unit vector $u\in C_c^\infty(D)$ write $g=(E-H)u$. The bounded self-adjoint operator
\[
 K=g\langle u,\cdot\rangle+u\langle g,\cdot\rangle
             -\langle u,g\rangle\,u\langle u,\cdot\rangle
\]
is supported in $D$ and gives $(H+K)u=Eu$. Such an obstruction is absent for real multiplication operators.

%% file: packing.tex
\subsection{Packing dimension and propagation in the free gaps}\label{packing}

The free gaps can enforce local spectral bounds and propagation
estimates on selected scales. These scales will be common to all
the multiplication perturbations in Theorem~\ref{main}(ii).
The proposition concerns these local operators. Corollary~\ref{pack:supported} treats the continuous subspace for more general supported perturbations.
For a finite measure $\mu$ on the line put
\[
  \overline d_\mu(E)=\limsup_{h\downarrow0}
        \frac{\log\mu([E-h,E+h])}{\log h},
\]
using $+\infty$ for the quotient when the numerator is $\log0$.
Let $L(u)\to\infty$ be any prescribed positive function such that
$\log L(u)=o(\log u)$.

\begin{proposition}\label{packingresult}
The potential of Theorems~\ref{main} and \ref{near} can be chosen
so that the following hold simultaneously for every
$H=-\Delta+qV+B_0$ in Theorem~\ref{main}(ii).
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every compactly supported $f\in L^2$ and every $E>0$,
$\overline d_{\mu_f}(E)\ge1$. For arbitrary $g\in L^2$,
$\overline d_{\mu_g}(E)=1$ at $\mu_g$-almost every $E>0$.
In fact there is one sequence $h_i\downarrow0$ for all the
operators and vectors such that, writing $L_i=L(1/h_i)$,
\begin{equation}\label{eq:packcommon}
 h_i/L_i\le\mu_g([E-h_i,E+h_i])\le h_i L_i
 \qquad\text{eventually for $\mu_g$-almost every $E>0$.}
\end{equation}
Every Borel subset of $(0,\infty)$ of positive $\mu_g$-measure
has packing dimension one.
\item There are times $T_i\to\infty$ common to all these operators
such that for every $g\in\one_{(0,\infty)}(H)L^2$ and every bounded
Lipschitz $F$ on $[0,\infty)$,
\begin{equation}\label{eq:packvelocity}
 \sup_{T_i\le t\le i T_i}
 \left\|F(|x|/t)\ee^{-\I tH}g
            -\ee^{-\I tH} F(2\sqrt H)g\right\|_2\longrightarrow0 .
\end{equation}
The functional calculus on the right is on the positive subspace.
For $g=\psi(H)f$, $\psi\in C_c^\infty((0,\infty))$ and $f$
compactly supported in $L^2$, put
$M_p(t)=\int |x|^p|\ee^{-\I tH}g(x)|^2\dd x$ for $p>0$.
Then $M_p(t)=O((1+t)^p)$ for $t\ge0$ and
\begin{equation}\label{eq:packmoment}
 \sup_{T_i\le t\le i T_i}
 \left|t^{-p}M_p(t)-\int_{(0,\infty)}(2\sqrt E)^p\dd\mu_g(E)\right|
 \longrightarrow0 .
\end{equation}
In particular for $g\ne0$ the upper transport exponents for both
instantaneous and time-averaged moments equal one.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Uniform estimates for a compactly supported potential.}
Fix a ball $D$ and a norm bound, and let $U$ vary over the bounded
real multiplication potentials supported in $D$ with this bound.
Write $H_U=-\Delta+U$. In formulas involving functions on $D$ we
use restriction and extension by zero. On every compact interval of
positive energies,
\begin{equation}\label{eq:packlap}
 \sup_{U,E,\,0<h\le1}
 \|\one_D(H_U-E-\I h)^{-1}\one_D\|<\infty .
\end{equation}
In fact the boundary values on $D$ exist in operator norm for each
$U$, with locally uniform bounds also on their first energy
derivatives for the whole class.

To prove this, use the outgoing kernel $R_k$ of
Section~\ref{innersection}, with $k=\sqrt{E+\I h}$, and its compact
holomorphic restriction to $D$. For $h\ge0$ the operator
$1+R_k U$ on $L^2(D)$ is invertible. By the Fredholm alternative
it suffices to rule out a kernel. A kernel vector extends by
$u=-R_k Uu$ to a solution of $(H_U-k^2)u=0$ on space. For $h>0$
it is square integrable and hence zero. For $h=0$ the outgoing
expansion has $r^{n/2}u=\ee^{\I kr}(a+O(r^{-1}))$, with the
corresponding radial derivative estimate from the free kernel.
The imaginary part of Green's identity on a large ball gives
\[
  0=\operatorname{Im}\int_{|x|=r}\bar u\,\partial_r u\dd S
           \ \longrightarrow\ k\|a\|_2^2 .
\]
Thus $a=0$ and the remaining tail is square integrable. The
free exterior argument and uniqueness in Lemma~\ref{gap} imply
$u=0$. The inverse norms are uniform. Otherwise take a converging
sequence of parameters, weak-star convergence of the potentials
and unit approximate kernel vectors. Compactness of $R_k$ after
multiplication makes the vectors precompact, and the limit gives
a unit kernel vector, as in Lemma~\ref{inner}. The formula
$(1+R_k U)^{-1}R_k$ on $D$ proves \eqref{eq:packlap} and gives
the derivative bounds by differentiation. Conjugation supplies
the incoming kernel. The same proof applies to any fixed larger
ball of observation.

Next fix $0<a<b$, $\psi\in C_c^\infty((a,b))$, and numbers
$0<v_-<2\sqrt a<2\sqrt b<v_+$. Uniformly for $f$ supported in
$D$ and for the same $U$,
\begin{equation}\label{eq:packescape}
 \left\|\one_{\{|x|/t\notin[v_-,v_+]\}}\ee^{-\I tH_U}
               \psi(H_U)f\right\|_2
     \le C t^{-1/2}\|f\|_2,\qquad t\ge1 .
\end{equation}
Indeed, write $R_U^\pm(E)f$ for the two boundary values, interpreted
locally in space. By the spectral theorem,
\[
 \ee^{-\I tH_U}\psi(H_U)f
  =\frac{1}{2\pi\I}\int_a^b \ee^{-\I t E}\psi(E)
          (R_U^+(E)-R_U^-(E))f\dd E .
\]
The formula holds on each bounded ball by replacing the boundary
values by resolvents at $E\pm\I h$ and passing to the limit.
The scalar difference divided by $2\pi\I$ is the Poisson kernel.
On any fixed ball, one integration by parts in $E$ gives an
$O(t^{-1})$ bound in norm times $\|f\|_2$.

For $r$ beyond a fixed large ball the two fields have the form
\[
 r^{n/2}R_U^\pm(k^2)f(r\omega)
  =\ee^{\pm\I kr}A_\pm(k,r,\omega),\qquad
 \|A_\pm\|_{L^2_\omega}+\|\partial_k A_\pm\|_{L^2_\omega}
       \le C\|f\|_2 .
\]
This follows from the free kernel applied to
$f-U R_U^\pm(k^2)f$, whose support and first derivative bounds
are uniform by \eqref{eq:packlap} and its proof. For
$r/t\notin[v_-,v_+]$ the phases $-tk^2\pm rk$ have derivative of
absolute value at least $c(t+r)$ for $\sqrt a\le k\le\sqrt b$.
One integration by parts in $k$ therefore gives an angular norm
at most $C(t+r)^{-1}\|f\|_2$ for the transformed field.
Integrating the square in $\dd r$ proves \eqref{eq:packescape}.

\emph{Uniformity over distant continuations.}
For each compact family $\mathcal F$ in $C_0(\R)$ we have
\begin{equation}\label{eq:packtransfer}
 \sup_{F\in\mathcal F,U,Y}
 \|(F(H_Y)-F(H_U))\one_D\|\ \longrightarrow\ 0
 \qquad(L\to\infty),
\end{equation}
where $Y$ ranges over bounded real multiplication potentials
agreeing with $U$ on $B_L$. No common bound outside $B_L$ is
required. First take $F(\lambda)=(\lambda-z)^{-1}$ for fixed
nonreal $z$. Along any sequence $L\to\infty$ choose subsequences
with $U_l\to U$ weak-star and unit sources $f_l$ on $D$
converging weakly to $f$. The outputs for $Y_l$ are bounded in
$L^2$ and locally bounded in $H^2$ on each fixed ball for all
large $l$. A subsequence converges weakly globally and strongly
locally in $L^2$. The limit solves $(H_U-z)u=f$ by testing on
compact sets, so $u=(H_U-z)^{-1}f$. The norms converge as well
because for the outputs $u_l$,
\[
  (\operatorname{Im} z)\|u_l\|_2^2
       =\operatorname{Im}\langle f_l,u_l\rangle
       \longrightarrow \operatorname{Im}\langle f,u\rangle .
\]
Here only local strong convergence is needed on the right.
Thus convergence is strong globally. The outputs for $U_l$
have the same limit. This proves the norm assertion for a single
resolvent by contradiction. Finite linear combinations of these
resolvent functions are dense in $C_0(\R)$ by Stone--Weierstrass,
since products at distinct poles reduce by partial fractions
and repeated poles follow by uniform limits. Finite nets in
$\mathcal F$ finish \eqref{eq:packtransfer}.

\emph{Choosing the gaps.}
At step $i$ of Section~\ref{iterate} use its ball and bounded
class of interior multiplication potentials. That ball contains
the ball of radius $i$. Take $C_i\ge1$ in \eqref{eq:packlap} for energies
$E\in[1/i,i]$. Choose $0<h_i<2^{-i}$ decreasing so fast that
$2(C_i+1)\le 2^{-i} L_i$.
For propagation fix a countable list of the tests in
\eqref{eq:packescape} using rational $a,b,v_-,v_+$ satisfying
the strict inequalities there. Include for each such choice a
smooth cutoff equal to one on each prescribed smaller closed
interval with rational endpoints in $(a,b)$, one test for each
such interval. For the first $i$ tests choose $T_i>i$, tending
to infinity, so that \eqref{eq:packescape} is bounded by
$i^{-1}\|f\|_2$ for all $t\ge T_i$ on this interior class.

Before placing the next annulus also impose \eqref{eq:packtransfer}
to accuracy $1/i$ on the compact family consisting of
\[
 (\lambda-E-\I h_i)^{-1}\quad(E\in[1/i,i]),\qquad
 \ee^{-\I t\lambda}\psi(\lambda)\quad(T_i\le t\le iT_i)
\]
for the selected tests. This requires only a finite enlargement
of the next gap. For each fixed $q,B_0$ the actual potential agrees
inside the resulting ball with a member of the class at every
sufficiently late step, regardless of the sign targeted by the
new annulus. These choices do not change any previous estimates.

\emph{Local dimensions.}
For every compactly supported $f$ the spectral theorem now gives
uniformly on $[1/i,i]$ for all sufficiently large $i$
\begin{align}
 \mu_f([E-h_i,E+h_i])
  &\le 2h_i\operatorname{Im}
                 \langle f,(H-E-\I h_i)^{-1}f\rangle \nonumber\\
  &\le 2(C_i+1)h_i\|f\|_2^2
   \le 2^{-i} h_i L_i\|f\|_2^2 .\label{eq:packmass}
\end{align}
This proves the assertion at every $E>0$ for such sources.

For arbitrary $g$, set $\mu=\mu_g$. In any compact interval
$K\subset(0,\infty)$, split the line into half-open cells of
length $h_i$. A cell meeting the set where the lower bound in
\eqref{eq:packcommon} fails has mass below $h_i/L_i$.
The total mass of such cells meeting $K$ is $O_K(1/L_i)$,
summable in $i$. For a cell meeting the set where the upper
bound fails, its union with its two neighbors has mass at least
$h_i L_i$. There are at most $3\|g\|_2^2/(h_i L_i)$ such cells.
By \eqref{eq:packmass} their union near $K$ has $\mu_f$-mass
at most $3\|g\|_2^2 \|f\|_2^2\,2^{-i}$ for every compactly
supported $f$ and all sufficiently large $i$. Hence the spectral
projection on the upper failure limsup kills every such $f$,
so is zero by density. This proves \eqref{eq:packcommon} by
summability and exhaustion. In particular
$\overline d_\mu\ge1$ almost everywhere on the positive axis.

For the packing dimension assertion, use the countable-cover
characterization of Tricot \cite{Tricot}. The dimension is the infimum over countable covers by bounded
sets of the supremum of their upper box dimensions. A subset of
$K$ of upper box dimension below $s<1$ is covered by
$O(h_i^{-s})$ intervals of radius $h_i$ centered in $K$,
by taking a cover at half the radius first. By
\eqref{eq:packmass} and $\log L_i=o(\log(1/h_i))$, its
$\mu_f$ outer measure is zero for every compactly supported
$f$. Consequently every Borel set in $(0,\infty)$ of
packing dimension less than one is null for all these vectors
by countable covers and exhaustion. Its spectral projection
vanishes by density, so the same null sets work for all $g$.

Finally $\overline d_\mu\le1$ almost everywhere for any finite
measure on the line. On a bounded interval the points where
$\mu([E-2^{-j},E+2^{-j}])<2^{-j(1+\delta)}$ lie in dyadic cells
of length $2^{-j}$ each of mass at most this threshold. Their
total mass is $O(2^{-j\delta})$. Apply Borel--Cantelli, compare
adjacent dyadic radii and then let $\delta\downarrow0$.

\emph{Propagation.}
For $g\in\one_{[a,b]}(H)L^2$, $0<a<b$, the norm outside
$v_-t\le|x|\le v_+t$ tends to zero uniformly on $[T_i,iT_i]$
for any $0<v_-<2\sqrt a<2\sqrt b<v_+$. Indeed take a listed
test whose cutoff equals one on $[a,b]$ and whose velocity
interval lies inside $[v_-,v_+]$. Approximate $g$ in norm by
$\psi(H)f$ with compactly supported $f$, using $\psi(H)g=g$.
For each such $f$ the exterior norm is at most $2\|f\|_2/i$
eventually, by the gap choices.

To prove \eqref{eq:packvelocity}, first take $g$ in such a spectral
interval and partition its velocity range $[2\sqrt a,2\sqrt b]$
into $m$ equal subintervals. Decompose $g$ by the corresponding
mutually orthogonal spectral projections, using disjoint endpoint
conventions. On each component approximate both functions of
velocity by the value of $F$ at the midpoint. For the spatial
function enlarge that subinterval by one subinterval length at
each end, for $m$ sufficiently large. The norm outside the enlarged
interval tends to zero by the preceding estimate for each fixed
$m$. Inside, the Lipschitz error is $O_F(1/m)$ times the component
norm, as it is for the spectral function. Summing by
Cauchy--Schwarz gives a limiting upper bound $C_{F,a,b}\|g\|_2/\sqrt m$.
Let $m\to\infty$ and then use spectral exhaustion and boundedness
of $F$.

\emph{Moment bounds.}
Put $A=H+C$ with $C$ so large that $A=-\Delta+Y$ with $Y\ge1$.
The wave operator $\cos(s\sqrt A)$ sends data supported in $B_b$
to functions supported in $B_{b+|s|}$. For a general version of this
finite propagation result see \cite[Theorems~3.3--3.4]{CS}.
Here we can argue directly. First use smooth
compactly supported data and $s\ge0$. For the wave solution $u$,
differentiate the integral of
$|u_s|^2+|\nabla u|^2+Y|u|^2$ against a smooth nondecreasing
cutoff of $|x|-b-s$ that vanishes for nonpositive argument.
The wave equation cancels the undifferentiated cutoff terms.
The remaining flux is bounded by the negative cutoff derivative
term since $2|u_s||\nabla u|\le |u_s|^2+|\nabla u|^2$.
Thus the exterior energy stays zero. Integration by parts is
justified by $u\in H^2$, $u_s\in H^1$, $u_{ss}\in L^2$.
Density and evenness give the full assertion.

For $g=\psi(H)f$ as in the statement, with $f$ supported in $B_b$,
apply Fourier inversion to the even function
\[
  F_t(\lambda)=\ee^{-\I t(\lambda^2-C)}\psi(\lambda^2-C).
\]
Its support stays in a fixed bounded interval. For
$|s|\ge C_\psi(1+t)$ with $C_\psi$ sufficiently large depending
also on $C$, integration by parts in the Fourier integral gives
$|\widehat F_t(s)|\le C_N(1+|s|)^{-N}$ for every $N$.
Indeed the phase derivative has magnitude at least $|s|/2$
on the support and the second derivative is $O(|s|)$.
Using the cosine representation of $F_t(\sqrt A)$ and finite
propagation gives, for every $N$,
\[
 \|\one_{\{|x|>b+r\}}\ee^{-\I tH}g\|_2
      \le C_N r^{-N}\|f\|_2,\qquad r\ge C_\psi(1+t).
\]
Dyadic annuli beyond that radius give $M_p(t)=O((1+t)^p)$
and a vanishing contribution to $t^{-p}M_p(t)$ outside a fixed
sufficiently large velocity interval as $t\to\infty$.
Apply \eqref{eq:packvelocity} to bounded Lipschitz approximants
to $v^p$ on that interval, extended constantly beyond it.
Uniform approximation on compact intervals and the tail bound
prove \eqref{eq:packmoment}.

If $g\ne0$ its limiting coefficient in \eqref{eq:packmoment} is
positive. In particular
\[
 \limsup_{t\to\infty}\frac{\log M_p(t)}{p\log t}
  =\limsup_{T\to\infty}
       \frac{\log(T^{-1}\int_0^T M_p(t)\dd t)}{p\log T}=1 .
\]
For the lower bound on the second expression integrate on
$[T/2,T]$ with $T=iT_i$.
\end{proof}

%% file: packing-supported.tex
\begin{corollary}\label{pack:supported}
The choices in Proposition~\ref{packingresult} can also enforce the following conclusions for every $H$ there and every bounded self-adjoint operator $K$ supported on a ball. Enclose its support in a centered ball $D$ of positive integer radius and write
\[
 A=H+K,\qquad \Sigma=\sigma(H_D+K),
\]
where $H_D$ is the Dirichlet operator of $H$ on $D$. Part \textup{(i)} holds for the measures of $A$ on $(0,\infty)\setminus\Sigma$, with the same $h_i$. In particular the atomless parts on the positive axis satisfy \eqref{eq:packcommon} almost everywhere for their own measures, and any Borel set of positive measure for such an atomless part has packing dimension one. Formula \eqref{eq:packvelocity} holds for every $g$ in the positive continuous spectral subspace of $A$ with the same $T_i$. The moment conclusions hold for the indicated filtered data $g=\psi(A)f$ lying in that subspace.
\end{corollary}

\begin{proof}
At step $i$ enlarge the finite number of gap requirements as follows. In addition to the local choices, consider each centered ball $D$ of integer radius $j\le i$. Let $U$ run over the same interior multiplication class and $K$ over the self-adjoint operators supported on $D$ of norm at most $i$. Use $H_U+K$ in the local resolvent bound only for
\[
 \operatorname{dist}\big(E,\sigma((H_U)_D+K)\big)\ge 1/i .
\]
For each of the first $i$ propagation tests impose the same distance restriction on its whole closed energy interval. The source and observation ball in \eqref{eq:packlap} is the larger interior ball of the step. The symbol $D$ here refers to the possibly smaller ball supporting $K$. There are finitely many uniform estimates to impose.

These restrictions are closed for weak-star convergence of $U$, weak operator convergence of $K$ and ordinary convergence of $E$. Indeed, the Dirichlet operators converge in norm resolvent sense. The operator norm ball on $L^2(D)$ is weak operator compact and metrizable, by separability and sequential compactness of bounded matrix entries on a countable dense set. On $D$ both perturbations converge weakly as bounded operators on $L^2$. The convergence of their sesquilinear forms is uniform on the product of two $H_0^1(D)$ unit balls by compactness in $L^2$ and the uniform operator bound. Thus convergence holds in norm from $H_0^1$ to $H^{-1}$. The resolvent identity at a sufficiently negative common shift proves the claim. Equivalently, a continuous spectral test supported in any smaller excluded interval vanishes also in the limit.

The Fredholm argument for \eqref{eq:packlap} now works on these compact parameter sets. At a real positive energy the outgoing kernel vector would vanish in the free exterior as before. On the connected exterior of $D$ the equation has only the multiplication coefficient $U$, so unique continuation in Lemma~\ref{gap} gives vanishing all the way to $D$. A nonzero restriction would be a Dirichlet eigenfunction at an energy separated from that spectrum. For non-real $K$ take the adjoint resolvent to pass from the outgoing to the incoming boundary value, or repeat the zero-flux argument with the opposite sign. The flux calculation uses only that $\langle u,Ku\rangle$ on the ball is real. For uniformity, products of the varying bounded operators with strongly convergent inputs converge weakly, by testing against fixed vectors and using the uniform norm bounds. The remainder of \eqref{eq:packescape} uses the free kernel on the boundedly supported source $f-(U+K)R^\pm f$, and is unchanged. For \eqref{eq:packtransfer} put the same $K$ in both operators. Local strong convergence suffices to pass this term to the limit because $K$ has fixed bounded support and is bounded in norm in this step. The imaginary-part identity still gives strong convergence globally.

Choose $C_i,h_i,T_i$ and then the gap using all these estimates. For fixed $H,K,D$ the Dirichlet operator on $D$ stabilizes at all sufficiently late steps. Every compact interval in $(0,\infty)\setminus\Sigma$ is then allowed eventually. The cell estimates and the velocity proof apply on such intervals and their countable exhaustion. Since $\Sigma$ is discrete and contains the positive point spectrum by Proposition~\ref{nonlocalresult}, its complement exhausts the positive continuous subspace. Removing the atoms from the spectral measures leaves their local masses unchanged on sufficiently small intervals about each point off $\Sigma$.

Finally take $B_b$ large enough to contain $D$ as well as the source in the wave argument. Shift $A$ so that the local potential is at least one and the full operator is positive. The extra term $Ku$ disappears in the exterior energy calculation since its support is in $D$. Bounded perturbation preserves the operator and form domains. Thus the same moment estimates apply.
\end{proof}

%% file: endpoint.tex
\section{Absolute continuity and infinite multiplicity}\label{endpoint}

\begin{theorem}\label{positive}
Let $d\ge2$ and let $V$ be bounded, measurable and real on $\R^d$. Suppose that
\begin{equation}\label{ep:min}
 \int_1^\infty\!\int_{\sph}
      \min\{|V(r\omega)|,r|V(r\omega)|^2\}\dd\omega\dd r<\infty .
\end{equation}
For almost every $q\in\R$ the absolutely continuous part of $-\Delta+qV$ has infinite multiplicity at almost every positive energy. In particular this holds if $\cost_{p,p-1}(V)<\infty$ for some $1\le p\le2$.
\end{theorem}

The last implication follows from $\min\{u,u^2\}\le u^p$ for $u\ge0$, with $u=r|V|$. We use Denisov's hyperbolic pencil and the radial multiplier in the proof of \cite[Theorem 3.2]{Pencils}. There the hypothesis involves a supremum over each sphere in dimension three. Testing at the imaginary wave number $\I$ gives a pointwise bound on the solution. This permits an angular integral in \eqref{ep:min}. We track several sources to estimate multiplicity.

\begin{proof}
Fix $0<a<b$, $Q>0$ and $N\in\N$, $N\ge1$. We prove multiplicity at least $N$ for almost every $q\in(-Q,Q)$ and almost every $E\in(a^2,b^2)$. Put $T=Q/a$.

\paragraph{The amplitude.}
Take a nonzero nonnegative radial bump $f_0\in C_c^\infty(\R^d)$ supported in $|x|<1/4$. Set $f_j(x)=f_0(x-je_1)$ for $1\le j\le N$, where $e_1$ is the first coordinate vector. Put $f_z=\sum_j z_j f_j$ for $z\in\C^N$. All sources are supported in $|x|<R_f=N+1$.

For a real $W\in L_c^\infty(\R^d)$ vanishing on the source ball $|x|<R_f$ and real $|t|\le T$ consider
\begin{equation}\label{ep:pencil}
 P(k)=-\Delta+ktW-k^2,\qquad u=P(k)^{-1}f_z,\qquad \Im k>0.
\end{equation}
The imaginary part of the quadratic form of $k^{-1}P(k)$ on $u$ equals
$-(\Im k)(|k|^{-2}\|\nabla u\|_2^2+\|u\|_2^2)$. Thus the kernel vanishes and $\|u\|_2\le\|f_z\|_2/(|k|\Im k)$. Invertibility follows by compactness of $W(-\Delta-k^2)^{-1}$ and the Fredholm alternative. Write the outgoing asymptotic as
\begin{equation}\label{ep:amplitude}
 r^{n/2}\ee^{-\I kr}u(r\omega)=A_W(k,t)z+O(r^{-1}),\qquad
 A_W(k,t)\colon\C^N\longrightarrow L^2(\sph).
\end{equation}
The remainder has radial derivative $O(r^{-2})$ and angular derivatives $O(r^{-1})$. These assertions follow from the free kernel applied to $f_z-ktWu$, as in Lemma~\ref{inner}. The same Hankel formula holds throughout the upper half-plane by continuation, using the branch $0<\arg k<\pi$. The amplitude is analytic in the upper half-plane and extends analytically across each positive real $k$ by the same local Fredholm argument. Indeed, a homogeneous outgoing solution at real $k>0$ has zero amplitude by the imaginary part of Green's identity on expanding balls. It is then square integrable and vanishes by the compactly supported case in the proof of Lemma~\ref{gap}. This also proves local invertibility if $kt$ is replaced by an independent real coupling $q$ at that boundary point.

For the matrix of spectral measures $\Sigma_W(\cdot,q)$ defined by
\[
 z^*\Sigma_W(B,q)z=\|\one_B(-\Delta+qW)f_z\|_2^2 ,
\]
the density $D_W(E,q)$ on $E>0$ therefore satisfies
\begin{equation}\label{ep:density}
 D_W(k^2,kt)=\frac{k}{\pi} A_W(k,t)^* A_W(k,t),\qquad k>0 .
\end{equation}
Indeed, with the coupling held fixed at $q=kt$, the boundary value of the imaginary part of the resolvent form is $k\|A_W(k,t)z\|_2^2$ by the outgoing flux. Continuity and Stone's formula \cite{RS} give the identity.

We also need a bound independent of the support of $W$. Write $h=\ee^{-\I kr}u$. Then
\[
  \bigl(-k^{-1}\Delta-2\I\partial_r-\I n/r+tW\bigr)h
     =k^{-1}\ee^{-\I kr}f_z .
\]
Multiply by $\overline h$ and integrate over expanding balls. In the imaginary part the first order terms give minus the surface integral of $|h|^2$. The Laplacian boundary term tends to zero by \eqref{ep:amplitude}. At zero the inner surface terms vanish since $u$ solves a free equation with smooth forcing there and $h,\nabla h$ stay bounded. On compact annuli $H^2$ regularity suffices for integration by parts. Consequently
\begin{equation}\label{ep:upper}
 \|A_W(k,t)z\|_2^2+\frac{\Im k}{|k|^2}\|\nabla h\|_2^2
  =-\Im\int_{\R^d} k^{-1}\ee^{-\I kr}f_z\overline h\,\dd x
  \le \frac{\ee^{2R_f\Im k}\|f_z\|_2^2}{|k|^2\Im k} .
\end{equation}
The inequality uses the bound following \eqref{ep:pencil}.

\paragraph{A lower bound at $k=\I$.}
For $W=0$ the free kernel gives
\[
 A_0(\I,t)z=c_f\sum_{j=1}^N z_j\ee^{j\omega_1},\qquad c_f>0.
\]
Indeed the kernel of $(-\Delta+1)^{-1}$ at distance $r$ is asymptotic to a positive constant times $r^{-n/2}\ee^{-r}$. Translating the source inserts $\ee^{j\omega_1}$, and the factor from $f_0$ is positive and constant by rotation invariance. Since $d\ge2$, a polynomial in $\ee^{\omega_1}$ vanishing on the sphere vanishes identically. Thus $\|A_0(\I,t)z\|_2\ge c_N>0$ for $|z|=1$.

At this wave number write $R_W=(-\Delta+1+\I tW)^{-1}$. We have the pointwise domination
\begin{equation}\label{ep:kato}
             |R_W f|\le R_0 |f| .
\end{equation}
For smooth compactly supported $f$ apply $-\Delta+1$ to $(|R_W f|^2+\epsilon^2)^{1/2}-\epsilon$. The result is at most $|f|$ in distributions by convexity and the fact that $\I t W$ is imaginary. Indeed, putting $u=R_Wf$, the Laplacian term is bounded above by $\Re(-\overline u\Delta u)/\sqrt{|u|^2+\epsilon^2}$, by smooth approximation in $H^2_{\rm loc}$. The leftover scalar term $\epsilon^2/\sqrt{|u|^2+\epsilon^2}-\epsilon$ is nonpositive. The regularized modulus minus $\epsilon$ lies in $H^1$. Testing the difference from $R_0|f|$ against its positive part and sending $\epsilon\downarrow0$ give \eqref{ep:kato}, which extends by $L^2$ approximation. In particular
\[
 v(r,\omega)=r^{n/2}\ee^r(R_W f_z)(r\omega)
 \quad\text{satisfies}\quad
 |v|\le C_N\quad (r\ge 2R_f,\ |z|=1)
\]
uniformly in $W,t$ by applying the free kernel to $\sum_j f_j$.

For $R>4m$ and $m>2R_f$ put
\[
 W=\one_{\{m<r<R\}}V,\qquad
 W_s=\one_{\{r|V|\le1\}}W,\qquad W_\ell=W-W_s .
\]
Define
\[
 \eta_m=\int_m^\infty\!\int_{\sph}\min\{|V|,r|V|^2\}\dd\omega\dd r .
\]
Then $\cost_{2,1}(W_s)+\cost_{1,0}(W_\ell)\le\eta_m\to0$.

First use $W_s$ in place of $W$ in the definition of $v$. With $c=n(n-2)/4$,
\[
 -v''+2v'+r^{-2}(-\Delta_{\sph}+c)v+\I t W_s v=0
 \qquad(r>R_f) .
\]
Put $D(r)=\|\nabla_{\sph}v(r)\|_2^2+c\|v(r)\|_2^2$, using sphere norms. For $2R_f<\rho<m$, multiply by $2r\overline{v'}$, integrate from $\rho$ to infinity and take the real part. Integration by parts and \eqref{ep:amplitude} give
\begin{align*}
 \rho\|v'(\rho)\|_2^2+\int_\rho^\infty
  \left((1+4r)\|v'\|_2^2+\frac{D(r)}{r^2}\right)\dd r
 &=\frac{D(\rho)}{\rho}
   -2\Re\int_\rho^\infty\!\int_{\sph}\I t r W_s v\overline{v'}\,\dd\omega\dd r .
\end{align*}
The last term in absolute value is at most $2\int_\rho^\infty r\|v'\|_2^2\dd r+C_{N,T}\eta_m$ by \eqref{ep:kato}. Testing instead against $\overline v$ yields
\[
 \|A_{W_s}(\I,t)z\|_2^2
 =\|v(\rho)\|_2^2-\Re\int_{\sph}v'(\rho)\overline{v(\rho)}\,\dd\omega
 -\int_\rho^\infty\left(\|v'\|_2^2+\frac{D(r)}{r^2}\right)\dd r .
\]
The radial integral being subtracted is at most $D(\rho)/\rho+C_{N,T}\eta_m$ by the preceding estimate, also for $d=2$ where $c<0$.

For fixed $\rho$, the data $v(\rho),v'(\rho),\nabla_{\sph}v(\rho)$ converge uniformly to the free data as $m\to\infty$ over all $R>4m$, $|t|\le T$ and $|z|=1$. Indeed the resolvent identity bounds the $L^2$ difference of the solutions by $T\|V\|_\infty\|\one_{r>m} R_0 f_z\|_2$ and their difference solves the free homogeneous equation near this sphere. Interior elliptic estimates give the claim. For the free data, $\|v(\rho)\|_2$ tends to $\|A_0(\I,t)z\|_2$, $v'(\rho)$ tends to zero and $D(\rho)$ stays bounded. Thus taking $\rho$ large and then $m$ large gives $\|A_{W_s}(\I,t)z\|_2\ge c_N/2$.

To restore $W_\ell$, use the resolvent identity and \eqref{ep:kato} twice to obtain
\[
 |(R_W-R_{W_s})f_z|\le T R_0\bigl(|W_\ell| R_0\textstyle\sum_j f_j\bigr).
\]
Taking amplitudes and integrating on the sphere gives
\[
  \|(A_W(\I,t)-A_{W_s}(\I,t))z\|_{L^1(\sph)}
       \le C_{N,T}\cost_{1,0}(W_\ell).
\]
In fact the free amplitude kernel is a constant times $\ee^{\omega\cdot x}$, whose spherical integral is at most $C_d \ee^r r^{-n/2}$ for $r\ge1$ by integration in polar angle. The other free factor is bounded by $C_N\ee^{-r}r^{-n/2}$. Both amplitudes are uniformly bounded pointwise by \eqref{ep:kato}, so their difference tends to zero in $L^2(\sph)$ as $m\to\infty$. Fix $m$ large enough that
\begin{equation}\label{ep:lower}
 \|A_W(\I,t)z\|_2\ge c_N/4
 \qquad (|z|=1,\ |t|\le T,\ R>4m).
\end{equation}

\paragraph{From the pencil to a matrix density.}
Write $A=A_W(k,t)$ and
\[
 L(k,t)=\tfrac12\log\det(A^*A)
       =\log\|A e_1\wedge\cdots\wedge A e_N\| ,
\]
where the $e_j$ here are the standard basis vectors in $\C^N$. This is subharmonic in $k$ as the logarithm of the norm of an analytic vector. By \eqref{ep:lower}, $L(\I,t)\ge N\log(c_N/4)$. Let $\Omega$ be the triangle with base $[a/2,2b]$ and apex $-(a/2+2b)/2+2\I$, so that $\I$ is interior. Harmonic measure $\nu$ at $\I$ has bounded density with respect to arclength and this density has a positive lower bound on $[a,b]$. Indeed, a conformal map to the disc taking $\I$ to zero extends by reflection on each open side with nonzero derivative. At a corner of angle $\beta<\pi$ the derivative is $O(\operatorname{dist}(k,\text{corner})^{\pi/\beta-1})$ by straightening the angle with a power map. The density is the modulus of this derivative divided by $2\pi$.

Put $L^\pm=\max\{\pm L,0\}$. On the two sloping sides \eqref{ep:upper} gives $L^+\le C(1+|\log\Im k|)$, with finite integral uniformly in $R,t$. On the base $L^+\le\frac12\operatorname{tr}(A^*A)$. This bound is integrable uniformly in $R$ after integration in $t$. Indeed $(k,t)\mapsto(E,q)=(k^2,kt)$ has Jacobian $2k^2$, so \eqref{ep:density} gives
\[
 \int_{-T}^T\!\int_{a/2}^{2b}\operatorname{tr}(A^*A)\dd k\dd t
 \le C_a\int_{-2bT}^{2bT}\!\int_0^\infty
        \operatorname{tr}D_W(E,q)\dd E\dd q
 \le C_{a,b,T}\sum_j\|f_j\|_2^2 .
\]
Apply the subharmonic inequality at $\I$ to $\max(L,-M)$, then integrate in $t$ and let $M\to\infty$. The bounds on $L^+$ and the lower bounds at $\I$ and on $\dd\nu/\dd k$ give
\[
      \int_{-T}^T\!\int_a^b L^-(k,t)\dd k\dd t\le C .
\]
The image of this rectangle contains $\mathcal B=(a^2,b^2)\times(-Q,Q)$. Changing variables in \eqref{ep:density} therefore bounds the integral of $\max\{-\log\det D_W,0\}$ on $\mathcal B$ uniformly in $R$. Define
\[
       s_R(E,q)=\min\{1,\lambda_{\min}(D_W(E,q))\}.
\]
Since $-\log s_R\le \max\{-\log\det D_W,0\}+\operatorname{tr} D_W$, we have
$\int_{\mathcal B}-\log s_R\,\dd E\dd q\le C$.

\paragraph{Passing to the limit.}
Along a sequence $R\to\infty$, take a weak star limit $s$ in $L^\infty(\mathcal B)$, $0\le s\le1$. For every measurable $B\subset\mathcal B$ of positive measure, Jensen's inequality gives
\[
          \int_B s=\lim_{R\to\infty}\int_B s_R
                  \ge |B|\exp(-C/|B|).
\]
Thus $s>0$ almost everywhere. Put $V_m=\one_{\{r>m\}}V$. For every fixed $q$ we have strong resolvent convergence to $-\Delta+qV_m$ by bounded pointwise convergence of the potentials and the resolvent identity. For nonnegative $\phi\in C_c((a^2,b^2))$ and $\chi\in C_c((-Q,Q))$ with $\chi\ge0$, integrate the inequality $D_W\ge s_R I_N$ against $\phi(E)\chi(q)$, where $I_N$ is the identity matrix. By continuous functional calculus and dominated convergence on the left and weak star convergence on the right, we get
\[
 \int \chi(q)\left(\int\phi(E)\,\dd\Sigma_{V_m}(E,q)\right)\dd q
 \ \ge\ I_N\int_{\mathcal B}\phi(E)\chi(q)s(E,q)\dd E\dd q .
\]
Here the definition of $\Sigma$ uses spectral projections also for noncompact potentials. First using a countable dense set of nonnegative $\phi$ and testing the matrix inequality on a countable dense set of vectors shows that for almost every $q$,
$\dd\Sigma_{V_m}(\cdot,q)\ge s(\cdot,q) I_N\dd E$ on $(a^2,b^2)$. In the spectral representation of the absolutely continuous part its matrix density is the Gram matrix of the $N$ projected sources in the energy fiber. Full rank forces multiplicity at least $N$ almost everywhere on this interval.

\paragraph{Restoring the interior.}
Lemma~\ref{localk} gives unitary equivalence of the absolutely continuous parts under every bounded self-adjoint perturbation supported on a ball, including a bounded compactly supported multiplication operator.

This applies to $qV_m$ and $qV$ for every fixed $q$. Taking a countable exhaustion in the energy and coupling intervals and then all positive integers $N$ proves the theorem.
\end{proof}

\input{fixed}
\input{directional}
\input{directional-pencil}
\input{high-energy}

\paragraph{Scope.}
The argument for perturbations supported on a ball applies throughout. In Theorem~\ref{positive} the full-measure set of couplings works for all those perturbations. The integration over the pencil parameter alone gives no assertion at a prescribed coupling. The extra tail condition \eqref{fx:neg} is used in the separate fixed-coupling argument. Corollary~\ref{fx:high} treats a bounded attractive Coulomb coefficient at high energies.

%% file: fixed.tex
\subsection{A prescribed coupling}\label{fixed}

\begin{theorem}\label{positive_fixed}
Suppose $V$ is bounded, measurable and real and satisfies \eqref{ep:min}. Fix $q\in\R$ and assume
\begin{equation}\label{fx:neg}
 \lim_{m\to\infty}\operatorname*{ess\,sup}_{|x|>m}|x|\,(qV(x))_-=0,
 \qquad u_-=\max\{0,-u\}.
\end{equation}
Then $-\Delta+qV$ has infinite absolutely continuous multiplicity at almost every positive energy. In particular for $V\ge0$ this holds for \emph{every} $q>0$.
\end{theorem}

The radial potential $V=1/(r\log r)$ for $r>m>1$, zero elsewhere, satisfies $\cost_{2,1}(V)<\infty$ although its integral along each ray diverges. To see the difficulty this causes, take $q=1$ and truncate the potential to $m<r<R$. For the radial source $f_0$ below write $w=(-\Delta+1+V)^{-1}f_0/g_0$. Positivity and comparison give $0<w\le1$. Outside $R$ this is a constant $c_R$ by uniqueness of the decaying radial solution. On $(m,R)$, $w''-d_0 w'=Vw$ with $d_0=-2g_0'/g_0-n/r\in[1,3]$ for large $m$. Thus $-w'(r)=\int_r^R\exp(-\int_r^s d_0)V(s)w(s)\dd s\ge0$. Integration in $r$ gives $1\ge c\,c_R\int_{m+1}^R V(s)\dd s$, so $c_R\to0$. This illustrates the loss of the unmodified amplitude at $k=\I$. We construct a real function $B$ with directional limit $B_\infty$ and multiply the amplitude by $\exp(\I B_\infty/k)$. This preserves the matrix of densities on the positive real axis. A quadratic term in the equation for $B$ controls the resulting gradient terms throughout a complex triangle.

\paragraph{A normalized free resolvent.}
Use the functions $f_0,f_j$ of Theorem~\ref{positive}. Write
\[
 R_0=(-\Delta+1)^{-1},\quad g_j=R_0 f_j,\quad g=g_0,
 \qquad T_j F=\frac{R_0(g_j F)}{g_j},\qquad T=T_0.
\]
Here $g_j$ are strictly positive. Denote the free resolvent kernel by $G(|x-y|)$ and use $\langle x\rangle=(1+|x|^2)^{1/2}$. The free asymptotics, with one derivative, give
\begin{equation}\label{fx:free}
 g_j(r\omega)=r^{-n/2}\ee^{-r}\big(a_j(\omega)+O_N(r^{-1})\big),
 \quad a_j=c_f\ee^{j\omega_1},\quad
 \nabla\log g_j(r\omega)=-\omega+O_N(r^{-1}).
\end{equation}
We include the index $j=0$ in this notation and write $c_d>0$ for the leading coefficient of $G(r)$ in the same expansion.

\begin{lemma}\label{fx:kernel}
For $0\le\alpha<1/2$ one has
\begin{equation}\label{fx:grad}
 \sup_x\langle x\rangle^{1/2+\alpha}|\nabla T F(x)|
 \le C_\alpha\|\langle x\rangle^{1+\alpha}F\|_\infty .
\end{equation}
On each fixed ball $|TF|$ is bounded by a constant times $\|F\|_\infty$.
If $\alpha>0$ and the right side of \eqref{fx:grad} is finite, then $T_j F$ has a uniform directional limit
\[
 T_{j,\infty}F(\omega)=\frac{c_d}{a_j(\omega)}
       \int_{\R^d}\ee^{\omega\cdot y}g_j(y)F(y)\dd y.
\]
For $T_\infty=T_{0,\infty}$,
\begin{align}
 \|T_{j,\infty}F\|_{L^1(\sph)}
 &\le C_N\int_0^\infty\!\int_{\sph}|F(s\theta)|\dd\theta\dd s,
 \label{fx:one}\\
 \|(T_{j,\infty}-T_\infty)F\|_{L^1(\sph)}
 &\le C_N\int_0^\infty\!\int_{\sph}(1+s)^{-1/2}|F(s\theta)|\dd\theta\dd s.
 \label{fx:diff}
\end{align}
\end{lemma}

\begin{proof}
The local bounds follow from the integrability of $G$ and $|G'|$ and positivity of $g$. For $r=|x|\ge4$ put $x=r\omega$, $y=s\theta$, $t=|x-y|$, $h=|r-s|$. Where $t\ge1$, the normalized kernel and its gradient satisfy
\begin{align*}
 K(x,y)=G(t)g(y)/g(x)&\le C\left(\frac r{t(1+s)}\right)^{n/2}\ee^{r-s-t},\\
 |\nabla_x K|&\le CK\left(r^{-1}+t^{-1}+\left|\omega-\frac{x-y}t\right|\right).
\end{align*}
This uses $G'/G=-1+O(t^{-1})$. On $t<1$ the integral in $y$ of $K+|\nabla_x K|$ is bounded independently of $x$ by local integrability and \eqref{fx:free}.

Here are details of the angular integration for $t\ge1$. On $s\le r/2$, $t\asymp r$ and
\[
 t-h=\frac{rs|\omega-\theta|^2}{t+h}\ge c s|\omega-\theta|^2,
 \qquad \left|\omega-\frac{x-y}t\right|\le C(s/r)|\omega-\theta|.
\]
For $l=0,1$, integration of $|\omega-\theta|^l\ee^{-c s|\omega-\theta|^2}$ gives at most $C_l(1+s)^{-(n+l)/2}$. Thus $s^n\int K\dd\theta\le C$ and $s^n\int|\nabla_x K|\dd\theta\le C(1+s)^{1/2}/r$ in this region.

For $r/2<s<2r$ split $t-h$ into unit intervals $[l,l+1)$, $l\ge0$ an integer. In such a piece with $t\ge1$, $t\asymp 1+h+l$ and
\[
 s^n\int_{\{l\le t-h<l+1\}}\dd\theta
 \le C\big((1+l)(1+h+l)\big)^{n/2}
\]
by the preceding formula for $t-h$ and the volume of a spherical cap.
For $s\le r$ the cosine rule gives
\[
  \left|\omega-\frac{x-y}{t}\right|^2
  =\frac{s^2-(r-t)^2}{rt}
  =\frac{(t-h)(2s-t+h)}{rt}
  \le C\frac{1+l}{1+h+l}.
\]
For $s>r$ use the bound $2$ and the extra exponential $\ee^{-2h}$. Summing with $\ee^{-l}$ gives
\[
 s^n\int_{t\ge1}K\dd\theta\le C\ee^{-(s-r)_+},\qquad
 s^n\int_{t\ge1}|\nabla_x K|\dd\theta\le C(1+h)^{-1/2}\ee^{-(s-r)_+},
\]
where $u_+=\max(u,0)$. For $s\ge2r$ both integrals are exponentially small in $s$. Integrating the gradient bounds against $(1+s)^{-1-\alpha}\dd s$ proves \eqref{fx:grad}. The bounds for $K$ hold up to constants for $G(t)g_j(y)/g_j(x)$ too, since $g_j/g$ and its reciprocal are bounded. For $\alpha>0$ they give a uniformly small contribution from $s>M$ as $M\to\infty$, including the locally integrable part $t<1$. The limit formula now follows by the free asymptotic on bounded $y$.

For \eqref{fx:one} use \eqref{fx:free} and the angular integral with $l=0$ above, now integrating in $\omega$. For \eqref{fx:diff}, at large $s$ the additional factor in the difference of the two kernels relative to that for $T_\infty$ is
\[
 \frac{a_0(\omega)g_j(s\theta)}{a_j(\omega)g(s\theta)}-1
 =O_N\big(|\omega-\theta|+1/s\big).
\]
Use also $l=1$. Bounded $s$ cause no difficulty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{positive_fixed}]
Absorb $q$ into $V$, which preserves \eqref{ep:min}. Fix $N$, $0<a<b$ and use the closed triangle $\overline\Omega$ of Theorem~\ref{positive}. Put
\[
 \kappa=\min_{k\in\overline\Omega}|k|>0,\qquad
 L>4+2\kappa^{-2}.
\]
In this proof the letter $L$ denotes this constant. Choose $0<\epsilon<1$ small, and then choose $m$ large. All estimates below are uniform in the truncation radius $R>4m$ unless indicated otherwise. Split
\[
 W=\one_{\{m<r<R\}}V,\qquad U=\one_{\{r|V|\le\epsilon\}}W,\qquad P=W-U .
\]
By \eqref{fx:neg} we may take $P\ge0$, with $W_-\le\epsilon/m<\kappa^2/2$. By \eqref{ep:min}, for fixed $\epsilon$,
\begin{equation}\label{fx:tail}
 \tau=\int_0^\infty\!\int_{\sph}\big(r|U|^2+P\big)\dd\omega\dd r
 \le \epsilon^{-1}\eta_m\longrightarrow0
 \qquad(m\to\infty),
\end{equation}
where $\eta_m$ is computed with the rescaled $V$.

\paragraph{The phase.}
We first solve
\begin{equation}\label{fx:nonlin}
 b_0=T F,\qquad F=U-L|\nabla b_0|^2 .
\end{equation}
For a real vector field $X$ set $\|X\|_\alpha=\sup_x\langle x\rangle^{1/2+\alpha}|X(x)|$. By \eqref{fx:grad} the map $X\mapsto\nabla T(U-L|X|^2)$ carries a ball $\|X\|_0\le C\epsilon$ into itself and is a strict contraction there for small $\epsilon$. Its fixed point equals $\nabla b_0$ with $b_0$ defined by \eqref{fx:nonlin}. The same iterates starting at zero have bounded $\|\cdot\|_{1/4}$ for each fixed $R$. Indeed, \eqref{fx:grad} bounds this norm of the next iterate by
\[
 C\|\langle x\rangle^{5/4}U\|_\infty+
 C L\|X\|_0\|X\|_{1/4},
\]
with $CL\|X\|_0<1/2$. Thus $|\nabla b_0|=O_R(\langle x\rangle^{-3/4})$, and Lemma~\ref{fx:kernel} yields the uniform directional limit $b_{0,\infty}=T_\infty F$ for each truncation. We also have
\begin{equation}\label{fx:small}
 |\nabla b_0|\le C\epsilon\langle x\rangle^{-1/2},\qquad
 \sup_{|x|\le M}|b_0|\le C_M\epsilon
\end{equation}
for fixed $M$, uniformly in $R$. The resolvent equation gives $b_0\in W^{2,p}_{\rm loc}$ for every finite $1<p<\infty$ and
\begin{equation}\label{fx:drift}
 -\Delta b_0-2\nabla\log g\cdot\nabla b_0+(f_0/g)b_0=F .
\end{equation}

A multiplier avoids the logarithmic loss from squaring \eqref{fx:small} and gives
\begin{equation}\label{fx:energy}
 \int_0^\infty\!\int_{\sph}|\nabla b_0|^2\dd\omega\dd r
 \le C(\epsilon^2+\tau).
\end{equation}
Here $\nabla$ is the Euclidean gradient. Outside a fixed large sphere $r=\rho$, \eqref{fx:drift} reads
\[
 -b_0''+d_0(r)b_0'-r^{-2}\Delta_{\sph}b_0=F,
 \qquad d_0=-n/r-2g'/g\ge1.
\]
Test against $2r b_0'$ on $[\rho,M]\times\sph$ with measure $\dd r\dd\omega$ and integrate by parts. With sphere norms the result is
\begin{align*}
 &\left[-r\|b_0'\|_2^2+r^{-1}\|\nabla_{\sph}b_0\|_2^2\right]_\rho^M
 +\int_\rho^M\big((1+2rd_0)\|b_0'\|_2^2+r^{-2}\|\nabla_{\sph}b_0\|_2^2\big)\dd r\\
 &\hspace{35mm}=2\int_\rho^M\!\int_{\sph} rF b_0'\dd\omega\dd r.
\end{align*}
The upper boundary term tends to zero by the $O_R(r^{-3/4})$ gradient estimate. The lower one is $O_\rho(\epsilon^2)$. Bound $2r|F b_0'|$ by $r|b_0'|^2+r|F|^2$ and use
$r|F|^2\le 2r|U|^2+C L^2\epsilon^2|\nabla b_0|^2$.
Absorb the last term and apply \eqref{fx:small} on the inner ball. This proves \eqref{fx:energy}.

Choose a smooth radial $c$ equal to $D\epsilon(2-r^{-1/2})$ for $r\ge2$, with a fixed smooth extension times $D\epsilon$ inside. Put
\[
 B=b_0-c,\qquad B_\infty=T_\infty F-2D\epsilon .
\]
We choose $D$ sufficiently large, depending only on the fixed data, then decrease $\epsilon$ if necessary. On $r\ge\rho$ for a fixed sufficiently large $\rho$ we have
\begin{align}
 W-2\partial_r B+\Delta B &\ge (2+\kappa^{-2})|\nabla B|^2,
 \label{fx:resid}\\
 W+\Delta B+2\nabla\log g_j\cdot\nabla B &\ge |\nabla B|^2
 \qquad(1\le j\le N).
 \label{fx:super}
\end{align}
Indeed for $Z=-\omega$ or $Z=\nabla\log g_j$ the left sides equal
\[
 P+L|\nabla b_0|^2+2(Z-\nabla\log g)\cdot\nabla b_0
       -\Delta c-2 Z\cdot\nabla c.
\]
The mixed term is bounded in absolute value by $C_N\epsilon r^{-3/2}$ by \eqref{fx:free} and \eqref{fx:small}. The last two terms together are $D\epsilon r^{-3/2}(1+O_N(r^{-1}))$. Use $|\nabla B|^2\le 2|\nabla b_0|^2+2|\nabla c|^2$ and the choice of $L$. On $r\le\rho$ both $B$ and $\nabla B$ are $O_\rho(\epsilon)$ and $\Delta B$ is essentially bounded uniformly by \eqref{fx:drift}.

\paragraph{Upper bound in the triangle.}
Use $u=(-\Delta+W-k^2)^{-1}f_z$ and denote its amplitude by $A_W(k)z$. On $\overline\Omega\cap\{\Im k>0\}$ one has
\[
 \|u\|_2\le 2\|f_z\|_2/(|k|\Im k).
\]
Indeed $W_-\le\kappa^2/2$ allows absorption in the imaginary part of the equation divided by $k$, as in \eqref{ep:pencil}. Analyticity and the boundary density formula follow as in Theorem~\ref{positive}. Set
\[
 \widetilde A(k)=\ee^{\I B_\infty/k}A_W(k),\qquad
 k^{-1}=\xi-\I\gamma,\qquad h=\ee^{-\I kr}u,\qquad H=\ee^{\gamma B}h.
\]
The multiplier for $\widetilde A$ is analytic as a bounded operator on $L^2(\sph)$ for each fixed $R$. For $\Im k>0$ the equation for $h$ is
\[
 (-k^{-1}\Delta-2\I\partial_r-\I n/r+k^{-1}W)h
     =k^{-1}\ee^{-\I kr}f_z.
\]
Multiply by $\ee^{2\gamma B}\overline h$ and take the negative imaginary part on $|x|<M$. The transport terms give $\int_{|x|=M}|H|^2\dd S-2\gamma\int_{|x|<M}\partial_r B|H|^2\dd x$. After integrating the Laplacian by parts and completing a square the total bulk expression is
\begin{equation}\label{fx:bulk}
 \gamma\int_{|x|<M}\left(
 |\nabla H-\I\xi H\nabla B|^2+
 (W-2\partial_r B-|k|^{-2}|\nabla B|^2)|H|^2\right)\dd x .
\end{equation}
In fact the first square has cross term $-2\xi\nabla B\cdot\Im(\overline H\nabla H)$. By \eqref{fx:resid} the second coefficient in \eqref{fx:bulk} is bounded below by
$-\Delta B+2|\nabla B|^2-C\one_{\{|x|\le\rho\}}$.
Integrating $-\Delta B$ by parts gives a bulk term
$2\nabla B\cdot\Re(\overline H(\nabla H-\I\xi H\nabla B))$,
which can be combined with both positive terms. In fact, for
$Z=\nabla H-\I\xi H\nabla B$ and $Y=H\nabla B$ the sum is
$|Z|^2+2\Re(\overline{Y}\cdot Z)+2|Y|^2=|Z+Y|^2+|Y|^2$. For fixed $R$ the boundary terms from both Laplacians tend to zero as $M\to\infty$ by \eqref{ep:amplitude}, boundedness of $B$ and $\nabla B=o(1)$ there. The inner boundary at zero vanishes as in \eqref{ep:upper}. The transport surface term tends to $\|\widetilde A(k)z\|_2^2$. The remaining inner-ball term and the source are bounded using \eqref{fx:small} and the inverse bound. Hence
\begin{equation}\label{fx:upper}
 \|\widetilde A(k)z\|_2^2
 \le C\big(\gamma\|u\|_2^2+\|f_z\|_2\|u\|_2\big)
 \le C|z|^2/(\Im k).
\end{equation}

\paragraph{Lower bound at $k=\I$.}
For a single source put $u_j=(-\Delta+1+W)^{-1}f_j$ and $p_j=T_j W$. Direct differentiation gives
\[
 (-\Delta+1+W)(g_j\ee^{-p_j})
   =\ee^{-p_j}\big((1+p_j)f_j-g_j|\nabla p_j|^2\big)\le f_j.
\]
The last step uses $(1+s)\ee^{-s}\le1$ for every real $s$. Thus $u_j\ge g_j\ee^{-p_j}$ by positivity of $1+W$. On the exterior $r\ge\rho>2R_f$, \eqref{fx:super} likewise gives
$(-\Delta+1+W)(g_j\ee^{-B})\ge0$.
On $r=\rho$, $u_j/g_j=1+o_m(1)$ uniformly in $R$. Indeed the resolvent identity bounds $\|u_j-g_j\|_2$ by $2\|V\|_\infty\|\one_{\{r>m\}}g_j\|_2$, and the difference solves the free homogeneous equation near this sphere for $m$ large. Since $|B|=O_\rho(\epsilon)$ there, exterior comparison gives
\[
 g_j\ee^{-p_j}\le u_j\le (1+o_m(1))\ee^{C_\rho\epsilon}g_j\ee^{-B}
 \qquad(r\ge\rho).
\]
Both comparisons follow by testing with the appropriate positive part in $H^1$ with zero boundary trace where required. For each truncation $p_j$ is bounded with bounded gradient by compact support of $W$ and the free asymptotics. The bounds on $B$ suffice likewise for the $H^1$ tests.

Writing $e_j$ for the standard coordinate vectors and taking amplitudes gives
\[
 a_j\ee^{-d_j}\le \widetilde A(\I)e_j\le
     (1+o_m(1))\ee^{C_\rho\epsilon}a_j,
 \qquad d_j=T_{j,\infty}W-B_\infty .
\]
Here $d_j=(T_{j,\infty}-T_\infty)U+T_{j,\infty}P+
 L T_\infty|\nabla b_0|^2+2D\epsilon$. By \eqref{fx:one}, \eqref{fx:diff} and \eqref{fx:energy},
\[
 \|d_j\|_{L^1(\sph)}\le C_N(\epsilon+\tau)
\]
since $|U|\le\epsilon/r$ for $r>m$. The lower estimate with $\ee^{-s}\ge1-s$ bounds the $L^1$ deficit from $a_j$. The upper estimate controls the excess uniformly. Boundedness therefore gives $L^2$ closeness to $a_j$, as small as desired by first choosing $\epsilon$ small and then $m$ large. By the free rank bound of Theorem~\ref{positive}, fix these choices so that
\[
 \|\widetilde A(\I)z\|_2\ge (c_N/2)|z|\qquad(R>4m).
\]

\paragraph{The real axis.}
For positive real $k$ one has
\[
 D_W(k^2,1)=(k/\pi)\widetilde A(k)^*\widetilde A(k),
 \qquad
 \int_{a/2}^{2b}\operatorname{tr}(\widetilde A^*\widetilde A)\dd k
 \le C_a\sum_j\|f_j\|_2^2
\]
by unitarity of the multiplier and the spectral theorem. Apply the subharmonic inequality of Theorem~\ref{positive} to the logarithm of the norm of the exterior product of the columns of $\widetilde A$. The bound at $\I$, \eqref{fx:upper} on the sloping sides and this last integral on the base give
\[
 \int_{a^2}^{b^2}-\log\min\{1,\lambda_{\min}(D_W(E,1))\}\dd E\le C
\]
uniformly in $R$. The weak star and Jensen argument on this energy interval alone gives an almost everywhere positive scalar minorant times the identity for the matrix density of the limit. Restoring the interior and exhausting intervals and ranks as in Theorem~\ref{positive} proves the assertion.
\end{proof}

%% file: directional.tex
\subsection{A set of directions}\label{fx:directional}

The proof also permits large positive potentials in directions outside a measurable set. The angular scale in the sufficient condition is $r^{-1/2}$.

\begin{corollary}\label{fx:dir}
Assume the boundedness, reality and sign condition \eqref{fx:neg} of Theorem~\ref{positive_fixed}. For $s\ge1$ put
$M(s,\theta)=\min\{|V(s\theta)|,s|V(s\theta)|^2\}$.
In place of \eqref{ep:min} it suffices that, for some measurable $E\subset\sph$ of positive surface measure and some $c>0$,
\begin{equation}\label{fx:weight}
 \int_1^\infty\!\int_{\sph}\ee^{-c s\operatorname{dist}(\theta,E)^2}
 M(s,\theta)\dd\theta\dd s<\infty
\end{equation}
where distance is Euclidean. Equivalently, for some $c'>0$ one may assume
\begin{equation}\label{fx:parabolic}
 \int_1^\infty\!\int_{\sph}
 s^{n/2}\ee^{-c's|\omega-\theta|^2} M(s,\theta)\dd\theta\dd s<\infty
\end{equation}
for a set of $\omega$ of positive surface measure.
\end{corollary}

\begin{proof}
First, \eqref{fx:weight} implies \eqref{fx:parabolic} for almost every $\omega\in E$ with $c'=2c$, by integration in $\omega$ and the elementary Gaussian cap estimate of Lemma~\ref{fx:kernel}. Conversely, choose a positive-measure set $E'$ where the integral in \eqref{fx:parabolic} is uniformly bounded. By the density theorem there are a positive-measure subset $E\subset E'$, $t_0>0$ and $c_0>0$ such that
$|E'\cap B(\omega,t)|\ge c_0t^n$ for $\omega\in E$, $0<t<t_0$.
For $s>t_0^{-2}$ choose $\omega\in E$ within $\operatorname{dist}(\theta,E)+s^{-1/2}$ of $\theta$. Integration over $E'\cap B(\omega,s^{-1/2})$ gives
\[
 \int_{E'}s^{n/2}\ee^{-c's|\sigma-\theta|^2}\dd\sigma
 \ge c_0\ee^{-8c'}\ee^{-2c's\operatorname{dist}(\theta,E)^2}.
\]
This proves \eqref{fx:weight} by Tonelli's theorem.

It suffices to prove the assertion with $0<c\le1/64$. Indeed the change of scale $x=\lambda y$ replaces $V(x)$ by $\lambda^2 V(\lambda y)$ and $c$ by $\lambda c$, up to constant factors in the tail condition. The energy is rescaled by $\lambda^2$ and \eqref{fx:neg} is preserved. Put
\[
 h(\theta)=c\operatorname{dist}(\theta,E)^2,\qquad
 \psi(r,\theta)=\ee^{-rh(\theta)} .
\]
In Theorem~\ref{positive_fixed} insert $\psi$ in the integrals defining $\tau$ and $\eta_m$ in \eqref{fx:tail}. The construction and pointwise bounds for the phase are unchanged. We claim \eqref{fx:energy} with the same weight $\psi$ on the left. Test \eqref{fx:drift} outside $\rho$ against $2r\psi b_0'$. Both boundary terms now have the additional factor $\psi$ in their sphere integrals. The bulk integrand, divided by $\psi$, becomes
\[
 (1+2rd_0-rh)|b_0'|^2+
 \frac{1+rh}{r^2}|\nabla_{\sph}b_0|^2-
 2 b_0'\nabla_{\sph} h\cdot\nabla_{\sph}b_0 .
\]
The weight is locally Lipschitz and $|\nabla_{\sph}h|^2\le4ch$ almost everywhere. Write $X=b_0'$, $Y=r^{-1}\nabla_{\sph}b_0$ and $Z=\nabla_{\sph}h$.
Subtract $2rFX$ and add $rF^2$ to the displayed integrand. The result is
\begin{align*}
 &r(F-X)^2+\tfrac r2(X-2Z\cdot Y)^2
    +2r\big(|Z|^2|Y|^2-(Z\cdot Y)^2\big)\\
 &\quad+\big(1+r(2d_0-h-3/2)\big)X^2
    +\big(1+r(h-2|Z|^2)\big)|Y|^2 .
\end{align*}
The first line is nonnegative. Since $d_0\ge1$, $h\le1/16$ and $|Z|^2\le h/16$,
the second is at least $(1+7r/16)X^2+(1+7rh/8)|Y|^2$. The quadratic contribution to $rF^2$ is absorbed as in \eqref{fx:energy}. All upper bounds in the triangle remain unchanged.

At $k=\I$ compare the columns with their free values on $E$ alone. The bound \eqref{fx:one} with output restricted to $E$ holds with an extra factor $\psi(s,\theta)$ on its right, since
\[
 \int_E s^{n/2}\ee^{-s|\omega-\theta|^2/2}\dd\omega
 \le C\psi(s,\theta).
\]
Use this for $P$ and $|\nabla b_0|^2$. The term involving $(T_{j,\infty}-T_\infty)U$ is still bounded by \eqref{fx:diff} on the whole sphere. Thus $\|d_j\|_{L^1(E)}\le C_N(\epsilon+\tau)$, giving closeness in $L^2(E)$. The free columns $a_j$ are linearly independent on every such $E$, since a nonzero polynomial in $\ee^{\omega_1}$ has a surface-null zero set. This gives a lower bound for $\widetilde A(\I)$ in $L^2(E)$ and hence in $L^2(\sph)$. The rest of the proof applies verbatim.
\end{proof}

%% file: directional-pencil.tex
\begin{corollary}\label{fx:directionalpencil}
Let $V$ be bounded and real. If \eqref{fx:weight} holds, the absolutely continuous part of $-\Delta+qV$ has infinite multiplicity at almost every positive energy for almost every real $q$.
\end{corollary}
\begin{proof}
Use the rescaling, $h$ and $\psi$ of Corollary~\ref{fx:dir}. Replace $E$ by its closure, which preserves the hypothesis. In Theorem~\ref{positive} include the weight $\psi$ in $\eta_m$. Only the lower bound at $k=\I$ needs modification. Write $c_{\rm rad}=n(n-2)/4$ for the scalar term in the radial equation. For the small part $W_s$ test that equation against $2r\psi\overline{v'}$. The calculation of Corollary~\ref{fx:dir} applies with $d_0=2$, taking real parts, and gives
\[
 \int_\rho^\infty\!\int_{\sph}\psi
 \left(r|v'|^2+r^{-2}|\nabla_{\sph}v|^2\right)\dd\omega\dd r
 \le C_{N,T}\left(\frac{1+\|\nabla_{\sph}v(\rho)\|_2^2}{\rho}
                              +\eta_m\right).
\]
Indeed the potential term is absorbed by the weighted radial derivative term and $C_{N,T}\eta_m$ by \eqref{ep:kato}. The extra bulk term
$c_{\rm rad}(1+rh)\psi |v|^2/r^2$ has integral $O_N(1/\rho)$ by the same pointwise bound, since $(1+u)\ee^{-u}\le1$ for $u\ge0$. Boundary terms at infinity vanish by the free asymptotics. Also
\[
 \int_\rho^\infty\!\int_{\sph}h\psi|v|^2\dd\omega\dd r
 \le C_N\int_{\{h>0\}}\ee^{-\rho h}\dd\omega=o_{\rho\to\infty}(1).
\]
Taking the real part of the test against $\psi\overline v$, the transport term is
\[
 \|A_{W_s}(\I,t)z\|_{L^2(E)}^2-
 \int_{\sph}\psi(\rho)|v(\rho)|^2\dd\omega
 +\int_\rho^\infty\!\int_{\sph}h\psi |v|^2\dd\omega\dd r .
\]
The remaining bulk terms are small by the previous two bounds and Cauchy--Schwarz, using $|\nabla_{\sph}h|^2\le4ch$ for the angular cross term and $h^2\le4ch$ for the radial one. The boundary term involving $v'(\rho)$ is also small for $\rho$ large and then $m$ sufficiently large, by convergence to the free data as in Theorem~\ref{positive}. The free amplitude has a strictly positive lower norm on $E$ for unit $z$, uniformly by finite dimensionality, as in Corollary~\ref{fx:dir}. Since $\psi=1$ there, this yields the desired lower bound for $W_s$.

Finally restore $W_\ell$ as in Theorem~\ref{positive}, integrating the free amplitude kernel over $E$ alone. The bound
\[
 \int_E\ee^{\omega\cdot x}\dd\omega
 \le C\ee^r r^{-n/2}\psi(r,x/r),\qquad r=|x|\ge1,
\]
follows from the same Gaussian cap estimate as in Corollary~\ref{fx:dir}. Thus the $L^1(E)$ difference tends to zero, and so does the $L^2(E)$ difference by pointwise domination. This gives \eqref{ep:lower} on the full sphere. The rest of the pencil argument is unchanged.
\end{proof}

%% file: high-energy.tex
\subsection{A high-energy estimate for an attractive Coulomb tail}
\begin{corollary}\label{fx:high}
For a bounded measurable real $V$ satisfying \eqref{ep:min}, fix $q\in\R$ and put
\[
 A=\lim_{m\to\infty}\operatorname*{ess\,sup}_{|x|>m}|x|(qV(x))_-<\infty .
\]
There is a constant $C_d$ depending only on the dimension such that $-\Delta+qV$ has infinite absolutely continuous multiplicity at almost every energy $E>C_d^2 A^2$.
Under \eqref{fx:weight} with exponent $c$ in place of \eqref{ep:min}, the conclusion holds for almost every $E>\max(C_d A,64c)^2$.
\end{corollary}
\begin{proof}
Absorb $q$ into $V$. We first work on $1<k<2$, with the corresponding triangle in Theorem~\ref{positive_fixed}. Use a fixed radial $f_0$ in each dimension. In that proof choose $\epsilon=\epsilon_d>0$ sufficiently small for the contraction in both norms and the drift absorption, including its weighted version for $c\le1/64$. These choices involve no rank $N$. Assume $A<\epsilon_d$ so that $P\ge0$ for large $m$. We show how to avoid all later smallness requirements on $\epsilon$.

For each fixed $\rho$, uniformly in $R>4m$, we have
\[
 \sup_{|x|\le\rho}\big(|b_0(x)|+|\nabla b_0(x)|\big)=o_{m\to\infty}(1).
\]
Indeed, every fixed iterate from zero for $\nabla b_0$ tends to zero locally uniformly. In the induction step the inputs to $T$ are uniformly bounded and tend to zero in essential supremum on each fixed ball. For bounded $x$ the kernels of $T$ and $\nabla T$ have uniformly bounded integrals of their absolute values and uniformly small tails by exponential decay. This gives the induction and also handles $b_0$ itself once the uniform contraction estimate has passed the gradient claim to the limit. The lower boundary in the drift estimate is therefore $o(1)$ for fixed $\rho$. With $\tau\to0$ we obtain
\[
 \int_0^\infty\!\int_{\sph}\psi|\nabla b_0|^2\dd\omega\dd r=o_{m\to\infty}(1),
\]
where $\psi=1$ in the global case.

Fix $N$, take $D=D_N$ large as before, and use the radial correction
\[
 c_\rho(r)=D\epsilon_d(\rho^{-1/2}-r^{-1/2})\quad(r\ge\rho)
\]
with a smooth extension inside, setting $B=b_0-c_\rho$. The inequalities \eqref{fx:resid} and \eqref{fx:super} hold for $r\ge\rho$ once $\rho$ is sufficiently large, since $|\nabla c_\rho|^2/(D\epsilon_d r^{-3/2})=O(D\epsilon_d\rho^{-3/2})$ there. Constants in the flux estimate may depend on $N,\rho$. On the comparison sphere $c_\rho(\rho)=0$, so the upper comparison factor is now $1+o_m(1)$. In the global case take $E_0=\sph$ and in the directional case use the given set $E_0$ of directions. For each $j\le N$ the comparison exponent satisfies
\[
 \|d_j\|_{L^1(E_0)}
 \le o_m(1)+C_N\epsilon_d\big(m^{-1/2}+\rho^{-1/2}\big).
\]
In fact the first difference of kernels in $d_j$ costs at most $C_N\epsilon_d m^{-1/2}$ by \eqref{fx:diff} on $r>m$, and the radial correction at infinity is $D\epsilon_d\rho^{-1/2}$. The other two terms tend to zero by the tail and drift bounds. First choose $\rho$ large and then $m$ large. This gives the lower norm bound for the free rank $N$ comparison, and the argument on the real axis is unchanged.

Finally $x=y/k_0$ replaces $A$ by $A/k_0$, the exponent $c$ by $c/k_0$, and the energy by $E/k_0^2$. Apply the unit-band assertion to every rational $k_0>A/\epsilon_d$, also requiring $k_0>64c$ in the directional case. The claimed ranges follow with $C_d=1/\epsilon_d$.
\end{proof}

%% file: long-bends.tex
\section{A smaller planar logarithmic loss}\label{longbends}

\begin{corollary}\label{lb:result}
In dimension two the conclusions of Theorem~\ref{near} hold with the following additional weights at $p=2$, simultaneously for every $\epsilon>0$ and every derivative.
\begin{equation}\label{lb:weight}
 v_\epsilon(r)=
 \frac{r}{[\log(\ee+r)]^2[\log\log(\ee^{\ee}+r)]^{1+\epsilon}} .
\end{equation}
In particular the divisor $[\log(\ee+r)]^{2+\epsilon}$ also works for every $\epsilon>0$.
\end{corollary}

We modify the scales in Proposition~\ref{plane}. Longer bends allow wider strips. We now increase the widths between successive bends and narrow the strips only after the last merger. The logarithm of the radius grows geometrically in the later stages. This makes a summable factor in the stage index available from the iterated logarithm in \eqref{lb:weight}.

\begin{proof}
Keep the interior, launch, grouping and notation of Section~\ref{planar} through the choice $m=2^N m_0$. To distinguish the radius at the end of the launch, write $R_{\rm in}=R_1=R(1+c_*T_{\rm in})$, so $W_0=R_{\rm in}/(mH)$ and $H=100A_0$. Replace \eqref{pscale} by
\begin{equation}\label{lb:scales}
\begin{gathered}
 a=5/4,\qquad X_j=a^j,\qquad M_j=m2^{-j},\qquad
 \mathcal R_j=R_{\rm in} 2^j\ee^{X_j-1},\\
 W_j=W_0\big(\ee^{a(X_j-1)}/X_j\big)^{1/3},\qquad
 A_j=A_0+C_b(X_j-1),\qquad T_j=A_0^4 X_j^5,\\
 L_j=\mathcal R_{j+1}-\mathcal R_j,\qquad S_j=\mathcal R_{j+1}/M_j .
\end{gathered}
\end{equation}
Here $0\le j\le N$, with $L_j,S_j$ needed only for $j<N$. The number of strips entering stage $j$ is $M_j$. Use $C_b$ large and $A_0\ge 10 C_b$ as in Section~\ref{planar}. We retain the order of choices there. Constants in the cost estimates may depend on all auxiliary choices preceding $N$.

\paragraph{Width and length bounds.}
The ratio $W_{j+1}/W_j$ is strictly greater than one, since its cube is $\ee^{a(a-1)X_j}/a$. The logarithm of this ratio is $O(X_j)$. We have
\begin{align}
 \frac{W_j^2}{\mathcal R_j}
 &=\frac{c_*(1+c_*T_{\rm in})}{H^2}\,
           2^{-j} X_j^{-2/3}\ee^{-(X_j-1)/6}, \label{lb:square}\\
 \frac{A_jW_j M_j}{\mathcal R_j}
 &=\frac{A_j}{H}\,4^{-j}X_j^{-1/3}
                \ee^{-7(X_j-1)/12}\le 1/100 . \label{lb:fit}
\end{align}
For the inequality use $A_j/A_0\le X_j$ and $a^{2/3}<4$. In particular $A_j^2W_j^2/\mathcal R_j\le Cc_*$ uniformly. With $\theta_j=L_j/\mathcal R_{j+1}\in[1/2,1)$, the curvature budget is
\begin{equation}\label{lb:delta}
 \delta_j=\frac{W_j^3 S_j}{L_j^2}
 =\frac{\ee^{1-a}c_*^2(1+c_*T_{\rm in})^2}{2H^3\theta_j^2 X_j}.
\end{equation}
Thus $\sum_{j<N}\delta_j\le Cc_*^2 H^{-3}$ and $\max_j A_j\delta_j\le Cc_*^2 A_0 H^{-3}$. Even for these lengths the restriction of Lemma~\ref{bending} holds for large $N$. Indeed
\[
 \frac{2L_j}{W_j^4}
 \le C\frac{R_{\rm in}}{W_0^4}
        2^j X_j^{4/3}\ee^{-a(X_j-1)/3}=o(1)
\]
uniformly in $j$, since $2^j$ is a fixed power of $X_j$ and $R_{\rm in}/W_0^4=O(m^{-2})$.

\paragraph{Widening a straight strip.}
A single-input segment of Lemma~\ref{lem:merger} may increase a width $w$ to $w'\in[w,2w]$. Apply that lemma to the decrease from $w'$ to $w$, using length $D=(w')^2 T$. If $u,V,\Theta$ are the given field, potential and phase, take
\[
 \ee^{\I\Theta(D)}\overline{u(D-x,t)},\qquad
 V(D-x,t),\qquad \Theta(D)-\Theta(D-x)
\]
for the increasing segment. The input field has phase $K_w x$ and the output has speed $K_{w'}$. Reality of the potential gives the conjugated residual with its scalar phase, so the same summed bound holds, up to a factor two for shifted unit intervals. The bounds on all needed speed derivatives are unchanged.

At the end of the bends of stage $j$ merge each pair at unchanged width $W_j$, with time factor $T_j$ and output cutoff $A_{j+1}$. On that central ray use the increasing segments, doubling with a final ratio in $[1,2]$, up to width $W_{j+1}$. Use $T_j$ and cutoff $A_{j+1}$ throughout the widening. Including the merger there are at most $C X_j$ segments. Denote their combined length by $D_j$. We have
\[
 D_j\le C A_0^4 X_j^6 W_{j+1}^2,\qquad
 \sum_{j<N}\frac{D_j}{\mathcal R_{j+1}}
       \le C c_* A_0^4 H^{-2}
\]
by \eqref{lb:square}. The constants in these two estimates are independent of $N,A_0,c_*,m_0$ when $c_*T_{\rm in}\le1$.

\paragraph{Geometry when the radii have unbounded ratios.}
Use \eqref{pgeometry} with $\alpha=\pi/M_j$, $x_0=r_j^*\cos\alpha$ and $x_1=x_0+L_j$. The recurrence is
\[
 r_0^*=R_{\rm in},\qquad
 r_{j+1}^*=r_j^*\cos\alpha+L_j+D_j .
\]
First drop the axial losses to bound $r_j^*\le(1+C c_* A_0^4 H^{-2})\mathcal R_j$. Then each loss is at most $C\mathcal R_j/M_j^2$. Since successive reference radii grow by at least two,
\[
 r_j^*/\mathcal R_j=1+O(c_* A_0^4 H^{-2}+m_0^{-2}).
\]
We take the error below $1/20$, so $x_0\ge 9\mathcal R_j/10$ and $x_1\ge9\mathcal R_{j+1}/10$.

For every $x\in[x_0,x_1]$ we have
\[
 A_j W_j\le f(x)\le x\tan\alpha,\qquad
 |f^{(i)}(x)|\le C_i S_j/L_j^i\quad(i\ge0).
\]
The first assertion follows from \eqref{lb:fit} at the \emph{near} end and the convex interpolation in \eqref{pgeometry}. The derivatives use $x\le C\mathcal R_{j+1}$ and $L_j\asymp\mathcal R_{j+1}$. Hence $|f'|\le C/M_j$. In the normal coordinates $(X,Y)$ of Section~\ref{planar}, the offsets satisfy
\[
 |X-x|\le C A_jW_j/M_j,\qquad
 |Y|\le x\tan\alpha+A_j W_j/2 .
\]
Here $A_jW_j\le x/(90M_j)$ everywhere. Consequently the strips lie strictly inside the sector of half-angle $2\alpha$ when $m_0$ is large. The upper and lower strips are disjoint. They have injective normal coordinates by the same derivative test as before, since $|Y|\le C S_j$ and $S_j/L_j\le 2/M_j$. The arclength is between $L_j$ and $2L_j$, with curvature derivatives bounded as in Lemma~\ref{bending}. At fixed normal offset the radius lies between $x/2$ and $2x$ and its derivative in $x$ is bounded below by $1/2$, using $|f'|\le C/M_j$, $|Y|\le Cx/M_j$ and the normal metric factor $1-\kappa t'$ tending uniformly close to one for large $N$.

The straight segments have half-width at most $5 A_{j+1}W_{j+1}/4$. By \eqref{lb:fit} at $j+1$ they lie in the same sector since $M_{j+1}=M_j/2$ and $x\ge x_1$. At every joining section the squared offsets divided by the local radius are at most $C c_*$ by \eqref{lb:square}, including the intermediate widening sections. As in Section~\ref{planar}, radial overlap is confined to the straight collars, separated by the prescribed normal section. At the final width $W_N$, one has $A_N W_N=o(\mathcal R_N/m_0)$ by \eqref{lb:fit}. This gives room for the final narrowing and reflection. In particular no estimate on the support uses a bounded ratio $\mathcal R_{j+1}/\mathcal R_j$.

\paragraph{Transport and reflection.}
The curvature terms sum as in \eqref{lb:delta}. The bending cutoff error sums to at most
\[
 C H^2 c_*^{-1}\ee^{-c A_0}
       \sum_{j\ge0}2^j X_j^{2/3}
              \ee^{(a/3-cC_b)(X_j-1)} .
\]
This follows from $L_j\le\mathcal R_{j+1}$. Take $c C_b>2$ using the smallest exponential rate in the estimates. The sum is finite. The errors in all the straight segments up to width $W_N$ have total at most
\begin{align*}
 C\sum_{j<N}\left(\frac{A_j^2+X_j}{T_j}
         +X_j W_j^{-2}+X_j T_j\ee^{-c A_j}\right)
 \le C\left(A_0^{-2}+W_0^{-2}+A_0^4\ee^{-c A_0}\right).
\end{align*}
Indeed $A_j\le A_0 X_j$ and $W_j^{-2}=W_0^{-2}X_j^{2/3}\ee^{-2a(X_j-1)/3}$. The pair entrance amplitudes, normalization and common phases on congruent strips work as in Section~\ref{planar}. The extra straight segments preserve the single-strip coefficients.

Now narrow from $W_N$ to $W_*$ as in Section~\ref{planar}. This time $l_*=\lceil \log_2(W_N/W_*)\rceil\asymp X_N$ since $\log m=O(N)$ and $\log W_N\sim a X_N/3$. Thus $A_N\asymp 1+l_*$ for fixed parameters. Use the same time factors $A_0^4(1+l)^2$ and output cutoffs $A_0+C_b l$ on the steps ending at $w_l=2^l W_*$. By \eqref{lb:square} the length is at most
\[
 C A_0^4 W_N^2(1+l_*)^2=o(\mathcal R_N).
\]
The extra initial cutoff error is at most $C A_0^4(1+l_*)^2\ee^{-cA_N}=o(1)$. The other errors sum to at most $C(A_0^{-4}+W_*^{-2}+A_0^4\ee^{-c A_0})$ by the same convergent series as before. The reflected field and potential are unchanged. The total path length is comparable to $\mathcal R_N$ by summation of the $L_j$ and the bound on $D_j$. Thus the accumulated phase satisfies $H_f'\ge c\mathcal R_N$ and $|H_f''|\le C\mathcal R_N$. The proof of \eqref{project} carries over, taking $R_*=3\mathcal R_N$. All the supremum estimates and the lower bounds \eqref{lowerblock} hold as before, since the widths before final narrowing are at least $W_0$, the cutoff derivatives are bounded as in the two transport lemmas, and $A_j\le W_j^2 T_j$.

\paragraph{Integral estimates.}
We again estimate each fixed derivative through the prescribed order. On any straight segment between the bends, let $w$ denote the larger end width, so $W_j\le w\le W_{j+1}$. At $p=2$ the area weight is one. The cost at the power $\sigma=1$ over the whole family of such congruent segments is at most $C M_j A_{j+1}T_j/w$. For $p>2$ this bound still works by the extra factor $w^{4-2p}\le1$. For $1\le p<2$, $\sigma=p-1$, the factor relative to the displayed bound is at most $C(w^2/\mathcal R_{j+1})^{2-p}\le C$ by \eqref{lb:square} and the location of the straight segments. All their costs together are uniformly bounded, since
\[
 \sum_{j<N} X_j A_{j+1}T_j\frac{M_j}{W_j}
 \le C\sum_{j\ge0} X_j^{7+1/3}2^{-j}\ee^{-a(X_j-1)/3}<\infty .
\]
On final narrowing the same comparison applies with $m_0$ strips and radius comparable to $\mathcal R_N$. Here the larger width is in $[w_l,2w_l]$, and even the first cutoff is $O(1+l)$ on its step. Thus the sum for every $p\ge1$ at $\sigma=\la(p)$ is at most
\[
 C\sum_{l\ge0}(1+l)^3 w_l^{-1}<\infty .
\]
The launch and terminal estimates are unchanged.

For $1\le p<2$, $\sigma=p-1$, a bending stage costs at most
\begin{align*}
 C M_j A_j W_j^{1-2p}
       \int_{\mathcal R_j/3}^{3\mathcal R_{j+1}} r^{p-2}\dd r
 &\le C_p (1+X_j)\frac{A_j}{\delta_j}
                 \left(\frac{W_j^2}{\mathcal R_{j+1}}\right)^{2-p}.
\end{align*}
The integral uses the lower bound on the radial derivative at fixed normal offset. It is $O_p(\mathcal R_{j+1}^{p-1})$ for $p>1$ and $O(1+X_j)$ at $p=1$. The sum is bounded by \eqref{lb:square} and \eqref{lb:delta}. For $p\ge2$ at $\sigma=1$ the cost of the same stage is at most
\[
 C M_j A_j W_j^{1-2p} L_j
      \le C X_j^2 W_j^{4-2p} .
\]
This is summable for $p>2$ by \eqref{lb:scales}. For $p=2$ use $\log(\ee+r)\ge c(N+X_j)$ on that entire stage. The bound with weight \eqref{lb:weight} sums to at most
\[
 C\sum_{j<N}\frac{X_j^2}{(N+X_j)^2[\log(\ee+N+X_j)]^{1+\epsilon}}
      \longrightarrow0 .
\]
Indeed each summand tends to zero and is dominated by $C_\epsilon(1+j)^{-1-\epsilon}$. The uniformly bounded costs of the other pieces also tend to zero after division by this growing divisor. This proves \eqref{costblock} for the additional weights, as well as for the original ones by the comparisons in Section~\ref{planar}.

Finally keep the same order of choices and the iteration of Section~\ref{iterate}, including the weights \eqref{lb:weight} for rational positive $\epsilon$. A smaller positive rational increment gives each remaining weight by comparison on the tail. The first ramp and last constant collars used for the additional divergence assertions are unchanged.
\end{proof}

\paragraph{More general divisors.}
Let $L_1(r)=\log(\ee+r)$ and $L_2(r)=\log\log(\ee^\ee+r)$.
In dimension two one may also prescribe any countable family of
nondecreasing functions $D:[1,\infty)\to[1,\infty)$ satisfying
$\int_1^\infty D(t)^{-1}\dd t<\infty$.
For the same potential, chosen with this family in advance, every
derivative has a finite weighted square integral for all the weights
\[
 v_D(r)=\frac{r}{L_1(r)^2D(L_2(r))}.
\]
Indeed on bending stage $j$ the estimates above give
$L_1(r)\ge c(N+X_j)$ and $L_2(r)\ge\max\{1,c'(1+j)\}$ for
some fixed $c,c'>0$ independent of $N,j$.
The stage cost is at most
\[
 C \frac{X_j^2}{(N+X_j)^2}
     \frac{1}{D(\max\{1,c'(1+j)\})}.
\]
For each fixed $j$ this tends to zero as $N\to\infty$.
The last factor is summable in $j$ by monotonicity and the integral
test. Dominated convergence therefore applies after extending the
stage costs by zero for $j\ge N$. The remaining pieces have bounded
cost before division by $L_1^2 D(L_2)$, so their contributions also
tend to zero. Include the first $i$ functions in the finite list at
step $i$ of Section~\ref{iterate}. For example one can take
$D(t)=t[\log(\ee+t)]^{1+\epsilon}$ simultaneously for all
$\epsilon>0$ by first using rational positive $\epsilon$.

%% file: localization.tex
\appendix
\section{Decaying pure point potentials}\label{localavg}
Use $B_b=\{x\in\R^d:|x|<b\}$ and extension by zero for sources supported there.
We use Hausdorff dimension of a \emph{carrier}, a Borel set whose complement has zero spectral projection. The closed support of the same projection can be the entire half-line. Theorem~\ref{by:result} gives the application to a single decaying potential. Its proof uses the estimates in \cite[\S\S3--4]{BY}. Neither this appendix nor Appendix~\ref{angular} enters the proof of Theorem~\ref{threshold}.

We first separate two issues in \cite[Proposition 2.1]{BY}. The first concerns local sources at energies where two finite-volume inverses are controlled. The second concerns varying the operator on just one open ball. The rank-one arguments of \cite[Lemmas 11.1--11.2]{OA} and \cite[Lemma 9.1]{ac} suggest tracking the inverse spectral moment on a set independent of the averaging parameter. The separation of a local parameter from the remaining coefficients also appears in \cite[pp.~15--16]{AH}. Our proof uses a multiplication operator of infinite rank and applies to unbounded Schr\"odinger operators. Inner products are linear in the second variable.

\paragraph{Localization and spectral averaging.}
The Simon--Wolff criterion uses the inverse second moment \cite{SW}. We use the formulation in Simon \cite[Theorem II.5]{SimonRank}. For localization by local perturbations see Combes and Hislop \cite{CH}. Stolz \cite[Theorems 1--2]{Stolz} obtains local resolvent decay and localization by varying a fixed-sign compact bump, and transfers the decay to eigenfunctions. See also \cite[Theorem 2.2]{BSS} for a bump bounded below in modulus on a ball. Del Rio, Jitomirskaya, Last and Simon \cite[Theorems 5.2, 6.2 and 7.4]{DJLS} obtain zero-dimensional carriers and exceptional sets in rank-one and single-site settings. Here the parameter of interest multiplies the \emph{entire} continuum potential. The auxiliary bump is fixed once, after averaging in its coefficient. The intervals covering the bad energies move with the global coupling. Their motion must be estimated to control the exceptional set in that parameter.

\begin{theorem}\label{avg}
Let $U=\sum_j U_j$ with real uniformly bounded blocks supported in
$\{b_j<|x|<9R_j/4\}$, where $b_{j+1}=3R_j$, $b_j<R_j/4$ and $10R_j\le R_{j+1}\le R_j^{p_j}$, $R_1>1$. Let $\alpha_j\to\infty$ be positive and suppose
\begin{equation}\label{margin}
   \beta_j\ge2\alpha_j+2p_j\alpha_{j+1},\qquad
   T_j\ge2\beta_j+4\alpha_j+4 .
\end{equation}
On every pair of compact intervals $Q,I\Subset(0,\infty)$ with nonempty interior suppose the following holds for all large $j$. For each $q\in Q$ and energy $E\in I$ outside an exceptional set of length at most $R_j^{-T_j}$, every source $f\in L^2(B_{b_j})$ admits $u\in H^2(\R^d)$ supported inside $B_{9R_j/4}$ with
\[
         \|(-\Delta+qU_j-E)u-f\|_2\le R_j^{-\beta_j}\|f\|_2 .
\]
The exceptional energy set can depend on $j,q$ but is common to all sources.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $q>0$ and every bounded real compactly supported multiplier $D$, the positive spectral projection of $-\Delta+D+qU$ has a carrier of Hausdorff dimension zero.
\item Fix any nonzero real $c\in C_c^\infty$, any countable list of such $D$ and any countable $\mathcal Q\subset(0,\infty)$. For almost every $t\in\R$ there is $N_t\subset(0,\infty)$ of Hausdorff dimension zero disjoint from $\mathcal Q$ such that for every $q>0$ outside $N_t$ and every listed $D$, the operator
\[
                        H_{q,t}=-\Delta+D+q(U+t c^2)
\]
has pure point spectral type on $(0,\infty)$ with finite multiplicities there. Every positive-energy eigenfunction belongs to $\langle x\rangle^{-h}L^2$ for every $h>0$. If the total potential has bounded derivatives of every order, these eigenfunctions are Schwartz functions.
\end{enumerate}
\end{theorem}

\subsection{Local right inverses}\label{right}
Fix $I,Q,D$ as above. Write $H=H_{q,0}$ and take the Dirichlet operators $H_j^0,H_j$ on $\Omega_j=B_{3R_j}$ with potentials $qU_j$ and $D+q\sum_{i\le j} U_i$, respectively. For large $j$, the earlier potentials and $D$ are supported in $B_{b_j}$. On an enlargement of $I$ remove closed intervals of half-width $\varepsilon_j=R_j^{-\alpha_j}$ about the ordered eigenvalues of these two operators. More precisely, include the first $\lceil C R_j^d\rceil$ eigenvalues of each, taking $C$ large enough to include all eigenvalues below $\sup I+1$ for every $q\in Q$. The min--max principle with the common bound on the potentials and comparison with a containing cube give this count. Each eigenvalue with a fixed index is Lipschitz in $q$, with constant bounded uniformly by $\sup_j\|U_j\|_\infty$ by disjoint supports. Write $B_j(q)$ for the full union of these intervals, and $B_\infty(q)=\limsup_j B_j(q)$. The latter has Hausdorff dimension zero by summing $C R_j^{d-s\alpha_j}$ for each $s>0$.

For $E\in I\setminus B_j(q)$ both inverses $\mathcal R_j^0(E),\mathcal R_j(E)$ have norm at most $R_j^{\alpha_j}$. We claim that on the outer collar $O_j=\{9R_j/4<|x|<3R_j\}$,
\begin{equation}\label{collar}
 \|\one_{O_j}\mathcal R_j^0(E) f\|_2
       \le C R_j^{\alpha_j-\beta_j}\|f\|_2 \qquad(\supp f\subset B_{b_j}).
\end{equation}
This holds even if $E$ belongs to the auxiliary exceptional set of the block. Indeed choose $E'$ within $2R_j^{-T_j}$ of $E$ in $I$ outside that set. Such a point exists by the length bound, including at the ends. For large $j$ the inverse at $E'$ has norm at most $2R_j^{\alpha_j}$. Subtract the approximate solution there, which is zero on $O_j$. The resulting estimate at $E'$ gives \eqref{collar} at $E$ by the resolvent identity, with additional cost at most $4R_j^{2\alpha_j-T_j}\|f\|_2$. This step ensures that the only remaining exceptional intervals have Lipschitz centers.

For $u=\mathcal R_j(E)f$ the effective source for $\mathcal R_j^0$ is $f-(D+q\sum_{i<j}U_i)u$. It is still supported in $B_{b_j}$ and has norm at most $C R_j^{\alpha_j}\|f\|_2$. Thus $\|u\|_{L^2(O_j)}\le C R_j^{2\alpha_j-\beta_j}\|f\|_2$. Choose a smooth radial $\Theta_j$ equal to one up to $5R_j/2$ and zero beyond $11R_j/4$, with derivatives of order $l$ bounded by $C_lR_j^{-l}$. On the transition region the gradient of $u$ has norm bounded by $C_I\|u\|_{L^2(O_j)}$ by testing the free equation against a squared cutoff times $\bar u$. The commutator therefore gives, after extension by zero,
\[
 v_j f=\Theta_j u,\qquad
 r_j f=f-(H-E)v_j f,\qquad
 \|r_j f\|_2\le C R_j^{2\alpha_j-\beta_j-1}\|f\|_2 .
\]
For $E\in I\setminus B_\infty(q)$ all these estimates hold for every sufficiently large $j$. The support of $v_j f$ is inside $B_{b_{j+1}}$ where $\Theta_{j+1}=1$. Applying the next inverse and cutoff gives
\[
 v_{j+1}f-v_j f=\Theta_{j+1}\mathcal R_{j+1}(E)r_j f .
\]
For any fixed $h\ge0$ the difference in $\|\langle x\rangle^h\cdot\|_2$ is bounded by
\[
 C_h R_{j+1}^{\alpha_{j+1}+h}R_j^{2\alpha_j-\beta_j-1}\|f\|_2
 \le C_h R_j^{-1-p_j(\alpha_{j+1}-h)}\|f\|_2 .
\]
This is summable. Hence on each fixed ball of sources there is a bounded limiting map $G_E$ with $(H-E)G_E f=f$, by closedness. The maps agree under restriction. They are compact into $L^2$ by norm convergence of the compact Dirichlet resolvents with cutoffs. Their images lie in every polynomially weighted $L^2$ space. Further, $H-E$ has trivial kernel since its range contains all compactly supported sources.

\paragraph{Carrier argument.}
If $(H-E)u=f$ then $\mu_f([E-a,E+a])\le a^2\|u\|_2^2$ for $a>0$ by the spectral theorem. In a bounded interval the set of energies having some such $u$ with norm at most $l$ has zero $\mu_f$ outer measure. Partition into $O(1/a)$ intervals of length $a$ and in each occupied interval choose one such energy as center. The covering cost in $\mu_f$ is $O(l^2 a)$. Taking the union over integers $l$ and using a dense sequence of compactly supported sources proves that the projection of $I\setminus B_\infty(q)$ vanishes. A countable exhaustion proves part (i).

\input{zero}

\subsection{From the local measures to the operator}
\begin{proof}[Completion of the proof of Theorem~\ref{avg}]
Apply Lemma~\ref{lem:zero-couplings} to the two lists of finite-volume eigenvalues. The choices in part (ii) and a countable exhaustion of the energy, coupling and $t$ intervals are allowed there. Fix an allowed $(q,t,D)$ and a window $I$. Put $A=I\cap B_\infty(q)$. The range of $\one_A(H_{q,t})$ is killed by $J=M_c$ by taking the adjoint of \eqref{eq:zero-proj}. Every vector $f$ in the range therefore vanishes on an open ball. This forces the whole projection to vanish. Indeed for $C$ large,
\[
       u(x,y)=\big(\cosh(y\sqrt{H_{q,t}+C})f\big)(x)
\]
is defined for every real $y$ by the bounded spectral window. It stays in the same range and vanishes on an open cylinder. It solves
$(-\Delta_{x,y}+D+q(U+t c^2)+C)u=0$
and belongs locally to $H^2$ by elliptic regularity.

Here is the required unique continuation argument. In dimension $a=d+1$ write $r$ for distance from a point. For positive half-integers $\tau\in\N+1/2$ and $H^2$ functions $v$ supported on a compact set away from that point,
\[
 (\tau/2)\|r^{-\tau}v\|_{L^2(r^{-a}\dd x\dd y)}
       \le\|r^{2-\tau}\Delta v\|_{L^2(r^{-a}\dd x\dd y)} .
\]
In the variable $\log r$ and angular harmonics of degree $l$ the conjugated multiplier is $(\I\xi+\tau-l)(\I\xi+\tau+l+a-2)$, proving the bound. Center inside the open set of vanishing. Cut $u$ off in a large ball with cutoff one up to radius $b$, and absorb the bounded potential times $r^2$ for large $\tau$. The commutator has weighted norm $O(b^{-\tau})$. Comparing inside $r<b'<b$ and letting $\tau\to\infty$ forces vanishing there. As $b$ is arbitrary, $f=u(\cdot,0)=0$.

For $E\in I\setminus B_\infty(q)$ choose any ball containing $\supp c$ and the source of interest. Regard $K=qt c^2$ as a map back into this ball. By Section~\ref{right} the operator $1+K G_E$ on the ball's $L^2$ space is identity plus compact. If it is invertible, $G_E(1+KG_E)^{-1}$ is a right inverse on the ball for $H_{q,t}-E$. If it is not invertible its nonzero kernel vectors $f$ produce nonzero eigenfunctions $G_E f$. Conversely every such eigenfunction $u$ is $G_E(-K u)$ since $H_{q,0}-E$ has trivial kernel. This identifies the eigenspace with the finite-dimensional kernel and gives all polynomial weights. If all derivatives of the potential are bounded, interior elliptic estimates on translated balls of radius two bound each $H^l$ norm on the unit ball by a constant times the larger-ball $L^2$ norm. Sobolev embedding with arbitrary weights gives the Schwartz assertion.

At every remaining energy the right inverse exists on every such ball, so the carrier argument of Section~\ref{right} gives zero projection there. Eigenvalues are countable by separability. This proves part (ii), with the exceptional set in energy already eliminated by averaging and unique continuation.
\end{proof}

\input{byuniform}

%% file: zero.tex
\subsection{An exceptional set of couplings of Hausdorff dimension zero}
\label{sec:zero-couplings}

We give the parameter estimate separately. Only the coupling $q$
is discretized. The second parameter $t$ is integrated over a fixed
interval, so the resulting covers are directly on the $q$ axis.

\begin{lemma}\label{lem:zero-couplings}
Let $U$ be bounded and real, $D$ a fixed bounded real compactly
supported multiplier, $c\in C_c^\infty(\R^d)$ real and nonzero,
$J=M_c$ multiplication by $c$, and
\[
  H_{q,t}=-\Delta+D+q(U+tJ^2).
\]
Fix a compact interval $Q\subset(0,\infty)$ and a bounded interval
$I_t\subset\R$. Let $R_j$ grow at least geometrically,
$\alpha_j\to\infty$ and $\varepsilon_j=R_j^{-\alpha_j}$.
Assume that for $q\in Q$,
\[
  B_j(q)=\bigcup_{a=1}^{n_j}
   [E_{ja}(q)-\varepsilon_j,E_{ja}(q)+\varepsilon_j],
  \qquad n_j\le R_j^{C_0},
\]
where the real centers are uniformly Lipschitz on $Q$ and
independent of $t$. Put $B_\infty(q)=\limsup_j B_j(q)$.
Then for almost every $t\in I_t$ there is $N_t\subset Q$ of
Hausdorff dimension zero such that
\begin{equation}\label{eq:zero-proj}
  \mathbf 1_{B_\infty(q)}(H_{q,t})J=0
       \qquad(q\in Q\setminus N_t).
\end{equation}
One may require $N_t$ to avoid any prescribed countable subset
of $Q$.
\end{lemma}

\begin{proof}
For fixed $q$ and $z=E+\I\varepsilon$ with $\varepsilon>0$ the
spectral averaging bound is
\begin{equation}\label{eq:zero-avg}
 \int_{\R}\operatorname{Im}\langle Jf,(H_{q,t}-z)^{-1}Jf\rangle
       \dd t\le \frac{\pi}{q}\|f\|_2^2 .
\end{equation}
Here is a short justification. For $\operatorname{Im}s\le0$ write
$u=(H_{q,0}+sJ^2-z)^{-1}Jf$ and $F(s)=\langle Jf,u\rangle$.
The operator being inverted and its adjoint are bounded below in
norm by $\varepsilon$ times the input norm, by the imaginary part
of the form. Closedness and the adjoint kernel criterion give
invertibility. Thus $F$ is bounded and analytic on the lower
half-plane and continuous to the boundary, and
\[
 \operatorname{Im} F(s)
  =\varepsilon\|u\|_2^2-(\operatorname{Im}s)\|Ju\|_2^2\ge0 .
\]
At $s=-\I y$, $y>0$, Cauchy--Schwarz gives
$y\operatorname{Im}F(-\I y)\le\|f\|_2^2$ since
$|F|\le\|f\|_2\|Ju\|_2$.
The Poisson formula for this bounded harmonic imaginary part gives
\[
 \frac1\pi\int_\R\frac{y^2}{y^2+s^2}\operatorname{Im}F(s)\dd s
       = y\operatorname{Im}F(-\I y).
\]
Letting $y\to\infty$ and setting $s=qt$ proves \eqref{eq:zero-avg}.

Fix $f\in L^2$. Abbreviate $\varepsilon=\varepsilon_j$ and
$G_a(q,t)=(H_{q,t}-E_{ja}(q)-\I\varepsilon)^{-1}$ for this stage.
Define a continuous majorant of the spectral mass by
\[
  M_j(q,t)=2\varepsilon^2\sum_{a=1}^{n_j}\|G_a(q,t)Jf\|_2^2
  \ \ge\ \|\mathbf1_{B_j(q)}(H_{q,t})Jf\|_2^2 .
\]
This follows from the spectral theorem since
$2\varepsilon^2/(x^2+\varepsilon^2)\ge1$ on $|x|\le\varepsilon$.
Also $\varepsilon\|G_a Jf\|_2^2=\operatorname{Im}\langle Jf,G_a Jf\rangle$,
so \eqref{eq:zero-avg} implies
\[
 \int_{I_t} M_j(q,t)\dd t\le C_{Q,f}n_j\varepsilon
 \qquad(q\in Q).
\]

For $q,q'\in Q$ with $|q-q'|\le\varepsilon$, the difference
$G_a(q',t)^{-1}-G_a(q,t)^{-1}$ has norm at most
$C\varepsilon$ on the Hilbert space, by the common Lipschitz
bound and boundedness of $U+tJ^2$ for $t\in I_t$. The resolvent
identity and $\|G_a(q,t)\|\le\varepsilon^{-1}$ give
\[
  \|G_a(q,t)Jf\|_2\le(1+C)\|G_a(q',t)Jf\|_2.
\]
Thus $M_j(q,t)\le C_1 M_j(q',t)$ with $C_1$ independent of
$j,a,t$.

Partition $Q$ into at most $C_Q/\varepsilon$ intervals of length
at most $\varepsilon$ for large $j$. For each interval $L$ choose
a point $q_L\in L$. At a given $t$ retain $L$ if
$M_j(q_L,t)\ge C_1^{-1}j^{-2}$. These intervals cover every
$q$ with $M_j(q,t)\ge j^{-2}$. For any $s>0$ their total
$s$-power of lengths has integral in $t$ bounded by
\[
 \int_{I_t}\sum_{L\ \mathrm{retained}} |L|^s\dd t
  \le C_{Q,f,I_t}\varepsilon^{-1}\varepsilon^s j^2 n_j\varepsilon
  \le C_{Q,f,I_t} j^2 R_j^{C_0-s\alpha_j}.
\]
This is summable in $j$. By Tonelli, for almost every $t$ the
cost of the covers summed over $j\ge j_0$ tends to zero as
$j_0\to\infty$, simultaneously for $s=1,1/2,1/3,\ldots$.
Their maximum diameter tends to zero too. Hence the set of $q$
with $M_j(q,t)\ge j^{-2}$ infinitely often has Hausdorff
dimension zero. Outside that set the masses of $B_j(q)$ for
$Jf$ are summable, so $B_\infty(q)$ has zero mass.

Intersect the full-measure sets of $t$ for a countable dense
family of $f$ and take the countable union of the corresponding
exceptional sets of $q$. Boundedness of the spectral projection
and of $J$ gives \eqref{eq:zero-proj}. For each prescribed $q$
the bound on $\int_{I_t}M_j(q,t)\dd t$ itself is summable, so
the same conclusion holds there for almost every $t$ by Tonelli.
Intersecting countably many such sets of $t$ proves the final
assertion.
\end{proof}

The lemma permits countably many choices of the intervals, the
families of centers and the fixed perturbation $D$, by the same
intersection and union argument. In particular one may exhaust
the positive axis by $Q=[1/k,k]$. The assertion is for the
spectral projection applied to $J$. Passing to the full space
uses cyclicity, since the kernel of a compactly supported multiplier
can be nontrivial.

%% file: byuniform.tex
\subsection{Construction of the potential}\label{byclip}

We adapt the construction of Becker and Yang \cite{BY}. The analytic inputs are their transport recursion and Bessel matching \cite[Lemmas 3.2--3.5 and proof of Proposition 3.1]{BY}, their axial barrier \cite[Lemma 4.2]{BY} and the separation argument in \cite[Proposition 4.3]{BY}. We detail the uniform estimates required to change the blocks. Cutting off the transverse potential in the added coordinate allows all derivatives to vanish at infinity in every dimension. All references to numbered formulas and results in \cite{BY} refer to version 1.

\begin{theorem}\label{by:result}
Fix $d\ge2$ and a countable set $\mathcal Q\subset(0,\infty)$. There is a bounded nonnegative smooth potential $V$ on $\R^d$ such that for some $N\subset(0,\infty)$ of Hausdorff dimension zero disjoint from $\mathcal Q$, for every $q>0$ outside $N$ the operator $-\Delta+qV$ has spectrum and essential spectrum $[0,\infty)$ and a complete orthonormal basis of eigenfunctions, with all eigenvalues of finite multiplicity and all eigenfunctions in the Schwartz class. For \emph{every} $q>0$ and every bounded real compactly supported multiplier $D$, the positive spectral projection of $-\Delta+D+qV$ has a carrier of Hausdorff dimension zero. For any prescribed countable list of such $D$ one can also ensure pure point type and finite multiplicities on $(0,\infty)$ for the whole list outside the same $N$. For every multi-index $\beta$, including zero,
\begin{equation}\label{by:cost}
 \cost_{p,\sigma}(\partial^\beta V)<\infty
 \qquad(1<p<\infty,\quad 0\le\sigma<\min\{p-1,1/2\}).
\end{equation}
All these derivatives vanish at infinity. Any prescribed finite list of the integrals and supremum norms can be made arbitrarily small.
\end{theorem}

\subsection{Planar blocks}
Use the notation of \cite[\S3]{BY} locally in this appendix. In particular $b$ is a source radius and $\mu=\kappa^2$ is the energy. Fix an integer ceiling $k\ge1$ and put
\begin{equation}\label{by:scales}
\begin{gathered}
 \ell=\ell_k=\frac1{32(k+1)},\quad r_*=1+4\ell,\quad \eta=2\ell,\\
 R=b^3=A^{r_*},\quad M=\lceil A^{(r_*+\ell)/2}\rceil,\quad d_A=A^\ell.
\end{gathered}
\end{equation}
Only $M$ needs to be an integer. All estimates at this ceiling are uniform in $q\in J_k=[1/k,k]$. The block itself is independent of $q$. The operator always uses $q$ times its potential. In the schedule of \cite[(3.5)]{BY}, $t=r/R$, $v=1+a(t)$ and $a$ runs from zero to $A$. 

Let $\chi_1$ be an even smooth function with values in $[0,1]$, equal to one on $[-1,1]$ and zero outside $[-2,2]$. In the \emph{physical potential only}, replace the periodic lens profile $W_a$ by
\begin{equation}\label{by:cut}
 \widehat W_a(\varphi)
 =W_a(\varphi)\chi_1\!\left(2\sqrt{1+a}\,A^{-\eta}\sin(\varphi/2)\right).
\end{equation}
Evenness gives a smooth periodic multiplier. Use the same cutoff factor at $a=A$ for the barrier profile $F_A$, allowing fixed constants in the angular widths of \cite[\S3]{BY}. In detail, for $t=r/R$, $x=r-2R$ and $\varphi=M\vartheta$, the block on $r>R$ is
\[
  V_{b,k}=\frac{M^2}{r^2} e_{d_A}(x)\widehat W_{a(t)}(\varphi)
           +F_A(\varphi)q_A(x).
\]
Extend it by zero to $r\le R$. Here $W_a(\varphi)=2a(1-\chi(\varphi)\operatorname{sech}^2(\sqrt a\,\varphi))$ on the principal period, with $\chi$ as in \cite[\S3]{BY}. The parameter $a$ stays at $A$ for $t\ge2$. The smooth cutoff $e_{d_A}$ equals one up to $d_A+1$ and vanishes from $d_A+2$ on. The weak barrier $q_A$ is supported in $(0,d_A)$. We construct all approximate solutions using the \emph{full} angular operator $K_{a,\zeta}=(D+\zeta)^2+qW_a$, $D=-\I\partial_\varphi$. Thus no gap for the operator with $\widehat W_a$ is needed.

\paragraph{Uniform angular gap.}
We verify the replacement for \cite[(3.3)]{BY}. Write $s=s(q)>0$ in this paragraph for the root of $s(s+1)=2q$. For $a$ large the rescaled line well is
\[
 H_q=-\partial_y^2+2q\tanh^2 y,\qquad
 H_q-s=C_s^* C_s,\quad C_s=\partial_y+s\tanh y.
\]
The normalized ground state is a positive multiple of $\operatorname{sech}^s y$, with exponential decay uniform on $J_k$. Moreover
\[
 C_s C_s^*=-\partial_y^2+s^2-s(s-1)\operatorname{sech}^2 y
       \ge\min(s^2,s).
\]
By polar decomposition the line gap above $s$ is at least this last quantity, uniformly positive on $J_k$.

For $\zeta=0$ use the same smooth quadratic partition as in \cite[\S3.1]{BY}, equal to the inner piece on $|\varphi|\le\pi/2$ and the outer piece on $|\varphi|\ge3\pi/4$. The inner piece extends to the line and $q W_a\ge 2qa\tanh^2(\sqrt a\,\varphi)$ there. On the outer piece $qW_a=2qa=a(s+s^2)$. Orthogonality to the rescaled line ground state multiplied by the inner cutoff gives the line gap for the inner part. The partition error is bounded, so the second periodic eigenvalue is at least $a(s+c_k)-C$ with $c_k>0$. For any bounded $\zeta$ the same argument works after gauging the inner piece by $\ee^{\I\zeta\varphi}$ and adjusting the single orthogonality condition. Cutting off the rescaled line state inside $|\varphi|<\pi/3$ and multiplying by $\ee^{-\I\zeta\varphi}$ gives the upper bound $as+O_k(1)$ on the first eigenvalue $\Lambda$. For bounded $a$ the ground state at zero shift is simple by positivity, so compactness and continuity give a uniform gap for small $|\zeta|$. Thus for some $c_k,\zeta_k>0$ we have
\[
 \lambda_2(K_{a,\zeta})-\Lambda\ge c_k(1+a)\qquad
 (q\in J_k,\ |\zeta|\le\zeta_k,\ a\ge0).
\]
The differentiated projection, reduced inverse and graph estimates in \cite[(3.6) and \S3.2]{BY} use this gap, $\Lambda=O_k(1+a)$ and the multiplier derivative bounds, all uniform here. In particular every differentiated contour argument there is made with $q$ fixed and constants independent of $q$ on $J_k$.

\paragraph{Small reflecting potentials.}
We can require the one-dimensional barrier $q_A$ in \cite[Lemma 3.4]{BY} to obey $\max_{0\le j\le k}\|q_A^{(j)}\|_\infty\le2^{-k}$. Constants and thresholds may depend on $k$. Here is one explicit choice of gaps for its proof. Choose $h>0$ small and use a constant $3h$ for $0\le\mu\le2qh$. For each target $(q_0,\mu_0)$ in the compact set $q_0\in J_k$, $2q_0h\le\mu_0\le k$, set $\xi^2=\mu_0-q_0h$ and use the periodic profile
\[
 h\big(1+\delta\cos(2\xi x)\big)
\]
with a small fixed $0<\delta<1$. At $(q_0,\mu_0)$ the equation in $y=\xi x$ becomes
$u_{yy}+u=\tau\cos(2y)u$ with $0<\tau=\delta q_0 h/\xi^2\le\delta$. Variation of constants over $[0,\pi]$ in the frame rotating by the free fundamental matrix gives the monodromy in $(u,u_y)$ as
\[
 -\left(I_2+\frac{\pi\tau}{4}\begin{pmatrix}0&1\\1&0\end{pmatrix}
          +O(\tau^2)\right).
\]
Indeed the two off-diagonal integrals are $-\int_0^\pi\cos(2y)\sin^2 y\dd y$ and $\int_0^\pi\cos(2y)\cos^2 y\dd y$. Both diagonal integrals vanish. For $\delta$ small the product of the off-diagonal entries is positive. Determinant one implies strict hyperbolicity, and the unstable line has nonzero first coordinate. Both properties persist on an open neighborhood in the two parameters. Choose a finite cover by smaller compact rectangles in these neighborhoods as in \cite[Lemma 3.3]{BY}. Each rectangle supplies uniform dichotomy constants and a uniform lower bound on the absolute first coordinate of the unit unstable eigenvector. The constant piece has a uniform gap $qh\ge h/k$ on its assigned parameter set. All profiles and their derivatives through order $k$ have suprema $\le C_k h$, also after fixed smooth transitions by convex interpolation. Choose $h$ accordingly. The growth rates and lengths in \cite[(3.11)--(3.14)]{BY} may now depend on this finite family. Their proof only needs positivity of the minimum rate and $M^2(1+A)/R^2=o(1)$ for the centrifugal perturbation. Thus it gives (3.13) there with the stated smallness of $q_A$. Use this same weak family in the axial barriers below.

\paragraph{Cost of one block.}
Write $V_{b,k}$ for the resulting potential. It is smooth, nonnegative, bounded by $4$ and supported in $R<r<9R/4$ for large $b$. Its lens part has height bounded by $C(M^2/R^2)v$ and relative angular support at most $C A^\eta v^{-1/2}$. These bounds apply to every fixed Cartesian derivative up to a change in constants. Indeed radial differentiation of the scaled profile costs at most $C_j(v/R)^j$ by \cite[(3.5)]{BY} and the bounds on the derivatives of $W_a$. Angular differentiation of order $j$, including $r^{-j}$, costs at most $C_j(M\sqrt v/R)^j$. The mixed bounds follow by the chain rule, since each $v\partial_v$ applied to the cutoff in \eqref{by:cut} produces a bounded function of its argument and the corresponding derivatives of $\operatorname{sech}^2(\sqrt a\,\varphi)$ have the same bounds for $a\ge1$. For bounded $a$ use smoothness at zero and the fact that the cutoff is then identically one. Both $v/R$ and $M\sqrt v/R$ are bounded. The outer radial cutoff has bounded derivatives. The barrier obeys the corresponding support and derivative estimates with $v=1+A$ and height bound $C_j2^{-k}$ for derivatives of order $j\le k$.

Since $A(d_A+2)/R=o(1)$ and $\int_1^2v^{p-1/2}\dd t\le C_p(1+\log A)A^{(p-3/2)_+}$ by \cite[(3.5)]{BY}, we obtain, for each fixed $\beta,p,\sigma$,
\begin{align}
 \cost_{p,\sigma}(\partial^\beta V_{b,k})
 &\le C\left((1+\log A)A^{e_1}+A^{e_2}\right),\label{by:exps}\\
 e_1&=p\ell+\eta-r_*(p-1-\sigma)+(p-3/2)_+,\qquad
 e_2=r_*\sigma+\ell+\eta-1/2 .\nonumber
\end{align}
Here the extension of the lens adds at most a constant times the displayed lens bound, using $(d_A+2)(1+A)^{p-1/2}/R$. Both exponents are strictly negative for all sufficiently large $k$ for every fixed pair in \eqref{by:cost}. The supremum of each derivative of the lens tends to zero at fixed $k$ because $M^2(1+A)/R^2=O(A^{-3\ell})$.

\paragraph{Exponential tails for the corrections.}
Fix $\mu\in[R^{-\ell},k]$. In \cite[\S3.2]{BY} take $N=\lceil C_0 b+C_1\log R\rceil$, $|m|\le N$, $\zeta=m/M$. We have $N^2/M^2=O(R^{-1/3})$, in particular $|\zeta|\le\zeta_k$. With the notation $\delta=M^2/(R^2\mu)$ and $\varepsilon=R\kappa/M^2$ from that section, \eqref{by:scales} gives
\begin{equation}\label{by:small}
\begin{gathered}
 \delta(1+A)\le C A^{-3\ell+r_*\ell}=o(1),\qquad
 \varepsilon\log(2+A)\le C_k A^{-\ell/2},\\
 \varepsilon\delta(1+A)=\frac{1+A}{R\kappa}\le C A^{-4\ell+r_*\ell/2}=o(1).
\end{gathered}
\end{equation}
Thus the momenta $p_m$ there stay uniformly close to one, with all their differentiated estimates. These inequalities are the smallness conditions in \cite[Lemma 3.2]{BY}. In particular that proof gives the stated profiles $q_s$ for the full potential to any fixed order $P$.

To estimate their tails, abbreviate $K=K_{a(t),\zeta}$, $\Lambda=\lambda_1(K)$ and write $g,\Pi,T$ for the normalized ground state, its projection and the reduced inverse of $K-\Lambda$ as in \cite[\S3.1]{BY}. Let $d(\varphi)$ denote circular distance to zero and put $w=\exp(c_1\sqrt v\,d(\varphi))$. For small fixed $c_1>0$, uniformly in $t,A,\zeta$, one has
\begin{equation}\label{by:agmon}
 \|wu\|_2\le C\big(\|u\|_2+v^{-1}\|w(K-\Lambda)u\|_2\big),\qquad u\in H^2(\mathbb S^1).
\end{equation}
In fact $\Lambda\le a s(q)+O_k(1)$ and $2q-s(q)=s(q)^2$ has positive minimum on $J_k$. For $v$ sufficiently large and $d(\varphi)\ge C_1/\sqrt v$, the potential $qW_a-\Lambda-|\partial_\varphi\log w|^2$ is at least $cv$ by the explicit hyperbolic secant profile. On the remaining arc it is bounded below by $-Cv$ and $w$ is bounded. Use the identity
\[
 \Re\langle w^2u,(K-\Lambda)u\rangle
 =\|(D+\zeta)(wu)\|_2^2+
 \int (qW_a-\Lambda-|\partial_\varphi\log w|^2)|wu|^2\dd\varphi
\]
and Cauchy--Schwarz. For bounded $v$ the claim follows directly.

We claim for every fixed $j\ge0$ that
\begin{equation}\label{by:tails}
 \|w\partial_t^j g\|_2\le C_j v^j,\qquad
 \|w(\partial_t^j T)f\|_2\le C_j v^{j-1}\|wf\|_2 .
\end{equation}
First differentiate $(K-\Lambda)g=0$ and use \eqref{by:agmon} at fixed $t$. All positive-order $t$ derivatives of $K-\Lambda$ are multiplication operators of norm $O_j(v^{j+1})$ and commute with the weight. The unweighted bounds in \cite[(3.6)]{BY} and induction prove the first estimate. They give $\|w(\partial_t^j\Pi)f\|_2\le C_jv^j\|wf\|_2$ by the rank-one formula. Differentiate $(K-\Lambda)T=1-\Pi$ and apply the same induction for the second estimate, using the unweighted $T$ bounds there. No derivative falls on $w$ in this argument.

For the iterates $z_j$ in \cite[(3.9)--(3.10)]{BY}, \eqref{by:tails} implies
\[
 \|w\partial_t^h z_j(t)\|_2\le C_{j,h,k}v^h\qquad(0\le j\le P, h\ge0).
\]
Indeed $z_0=g$. Given the bounds at the previous step, $p_m u'$ and $D_pu$ in (3.9) have weighted derivatives of order $h$ bounded by $C v^{h+1}$ and $C v^{h+2}$, respectively. Using \eqref{by:tails} on $T$ gives $C\varepsilon v^h(1+\varepsilon\delta v)$ for the orthogonal correction. The scalar $\beta_u$ in (3.10) already has unweighted derivative bounds $C_hv^h$ by the proof of that lemma, so its product with $g$ obeys the required weighted bound. This proves the claim and $\|w q_s(t)\|_2\le C_{P,k}$.

Where the cutoff changes the potential, $\sqrt v\,d(\varphi)\ge A^\eta$. Hence the extra lens residual in the transformed $\dd r\dd\vartheta$ norm on $[R,2R]$ is bounded by
\[
 C_{P,k}(M^2 A/R^2)\sqrt R\,\ee^{-c_1 A^\eta}.
\]
In the barrier the same bound on the angular tail of $g(2)$ applies both to the lens cutoff and to $1-F_A$. Multiplying by the bound in \cite[(3.13)]{BY} adds at most
$C_k\sqrt{d_A}\exp(C_kd_A-c_1A^\eta)$
there, since the solution vanishes before the outer cutoff changes. Both errors are smaller than every inverse power of $R$ at fixed $k,P$, because $\eta=2\ell$. They preserve the Fourier class $m+M\Z$.

\paragraph{Matching and exclusion of energies.}
We record the precise replacement for \cite[Proposition 3.1]{BY}. For any fixed $B,T>0$ the same conclusion holds on $[R^{-\ell},k]$ with residual $\le R^{-B}$ and excluded measure $\le R^{-T}$ for all sufficiently large $b$. Here $T$ now denotes an exponent. To see this, put $L=T+3$ and choose $P$ with $\ell P/2>r_*(B+L+4)$. After undoing the scaling in \cite[Lemma 3.2]{BY}, the residual of one wave on the lens is at most
\[
 C_{P,k}\kappa R^{-1/2}(1+A)^{1/2} A^{-\ell P/2}
\]
plus the extra cutoff error above. The normalized reflected waves $\Psi_m$ in \cite[Lemma 3.5]{BY} therefore have residual at most $\delta_P=o(R^{-B-L-3})$, including the barrier error. In detail the matching and mass estimates there require
\[
 (1+N^2)/(\kappa R)=O(R^{-1/3+\ell/2}),\qquad
 A/(\kappa R)=o(1),\qquad \kappa R\ge R^{1-\ell/2}.
\]
These follow from \eqref{by:small} and $b=R^{1/3}$. They give the same normalized coefficients $|\gamma_m/d_m|\asymp1$, $|d_m|\ge c$, and the oscillatory error $O(A/\kappa)=o(R)$ in the mass estimate. In particular $\int_R^{2R}\|\Psi_m(r)\|_2^2\dd r\ge c R$.

For clarity, the Dirichlet operator on the disk of radius $3R$ in \cite[\S3.5]{BY} now uses the \emph{cut} potential. With the coupling $q$ included, its $R^{-L}$ spectral neighborhoods remove at most $C_kR^{2-L}$ in the indicated interval by nonnegativity. Off these neighborhoods the regular continuation of $\Psi_m$ used there gives
\[
 c R^{1/2-L}\le\delta_P+C|1-j_m\rho_m|\kappa R^{-1/2}.
\]
Here $\rho_m$ is the unit-modulus reflection phase and $j_m$ is the regular Bessel phase. The commutator on $[R/2,R]$ is unchanged. Absorption gives $|1-j_m\rho_m|^{-1}\le C\kappa R^{L-1}$, so for a source $f$ supported in $B_b$ the matching coefficients have $\ell^2$ norm at most $C b\kappa^{1/2}R^{L-1}\|f\|_2$. Disjoint Fourier classes give an error bounded by this expression times $\delta_P$. For the discarded modes the analytic-strip estimate there gives
\[
 C_k b\kappa^{-1/2}R^{-1/2}\exp(C_k b-cN)\|f\|_2=o(R^{-B})\|f\|_2
\]
by choosing $C_0,C_1$ sufficiently large, since $b\kappa^{-1/2}R^{-1/2}\le R^{-1/6+\ell/4}$. The interfaces and $H^2$ construction in that proof use only the profiles, which were left unchanged. This verifies the replacement, with support inside $B_{9R/4}$, a common exceptional set for all sources at each $q$ and a potential independent of $q,B,T$. Its exceptional set has a Borel graph in $(q,\mu)$ since the ordered Dirichlet eigenvalues are Lipschitz in $q$ by the min--max principle.

\subsection{A finite cylinder in each new dimension}\label{by:induct}

For fixed $k$ define integers
\[
 a_{2,k}=3,\qquad a_{m+1,k}=2D_{m,k}a_{m,k},\qquad
 D_{m,k}=
 \begin{cases}
 \lceil 2/\ell_k\rceil+10,&m=2,\\
 2,&m\ge3 .
 \end{cases}
\]
Here $m$ denotes a dimension. We will construct a nonnegative smooth block $V_{m,b,k}$ on $\R^m$ for large $b$ with outer scale $R=b^{a_{m,k}}$ and
\begin{equation}\label{by:block}
 \operatorname{supp} V_{m,b,k}\subset\{b^2<|x|<9R/4\}.
\end{equation}
For $m=2$ take $V_{2,b,k}=V_{b,k}$ above. The assertion for every $m$ is the following. For any fixed $B,T>0$ and all sufficiently large $b$, each $q\in J_k$ admits an exceptional set in $[0,k]$ common to all sources, of measure at most $R^{-T}$, with Borel graph in coupling and energy. Outside this set, for $R^{-\ell_k}\le\mu\le k$ when $m=2$ and for \emph{all} $\mu\le k$ when $m\ge3$, there is a bounded linear map
\begin{gather*}
 Q(\mu)\colon L^2(B_b)\longrightarrow H^2(\R^m),\qquad
 \operatorname{supp} Q(\mu)f\subset B_{9R/4},\\
 \|(-\Delta+qV_{m,b,k}-\mu)Q(\mu)f-f\|_2\le R^{-B}\|f\|_2 .
\end{gather*}
Here $f$ is extended by zero. The potential is independent of $q,B,T$.

\paragraph{Axial barriers.}
We use \cite[Lemma 4.2]{BY} at ceiling $k$, length $Z$ and order $L>2$, with the weak periodic family above. Write $w_Z=(\log Z)^2$. Its potential $v_Z$ is supported in $Z<|z|<Z+w_Z$, with $\max_{0\le j\le k}\|v_Z^{(j)}\|_\infty\le2^{-k}$ after choosing $h$ sufficiently small in the construction of the family. The transitions have fixed smooth cutoffs, or cutoffs spread over length at least one. We detail why the change in height works. For $\nu\le2qh$, including all negative energies, the first piece is constant $3h$. Use a weight of slope $a$ with $a^2<h/(2k)$ in the proof of (4.7) there. The positive coefficient on the first piece is now at least $h/(2k)$, and the negative part of the unweighted coefficient elsewhere is at most $2kh$. The Dirichlet inverse bound for negative energies follows from Poincar\'e. For $2qh\le\nu\le k$ the argument of (4.8) there uses only the finite cover, hyperbolicity and a nonzero first coordinate on the unstable line, all established above. Thus, outside an exceptional set in $[0,k]$ of measure $\le C Z^{1-L}$, the axial inverse applies to every $\nu\le k$. For sources in $(-Z,Z)$ its residual is at most $CZ^L\ee^{-c w_Z}$ times the source norm, and its output vanishes for $|z|\ge Z+w_Z/3$. Constants may depend on $k,L$. As in that lemma the axial exclusion is a finite union of Dirichlet spectral neighborhoods, now with potential $qv_Z$ on intervals independent of $q$, so its graph is Borel. The potential $v_Z$ is independent of $q,L$.

\paragraph{Construction.}
Assume the assertion in dimension $m$. In $\R^{m+1}$ write $x=(\rho,z)$ with $\rho\in\R^m$. At source radius $b$ set
\[
 b'=b^{D_{m,k}},\qquad S=(b')^{a_{m,k}},\qquad Z=S^2=b^{a_{m+1,k}}.
\]
Use the transverse block $V'=V_{m,b',k}$. Only for $m=2$ we also use the inner barrier
\[
 S_0=b^2,\qquad P(\rho)=S_0^{-1} p_0(|\rho|/S_0),
\]
where $0\le p_0\le1$ is smooth, compactly supported in $(1,2)$ and equal to one on $[5/4,7/4]$. For $m\ge3$ put $P=0$. Let $0\le\chi,\chi_0\le1$ be smooth cutoffs, with $\chi$ equal to one on $[-3/2,3/2]$ and supported in $(-2,2)$, and $\chi_0$ equal to one on $B_3\subset\R^m$ and supported in $B_4$. Define
\begin{equation}\label{by:finite}
 V_{m+1,b,k}(\rho,z)=\chi(z/Z)\big(V'(\rho)+P(\rho)\big)
                       +\chi_0(\rho/S)v_Z(z).
\end{equation}
On the support of \eqref{by:finite}, $|\rho|\le4S$ and $|z|\le2Z$, whence $|x|\le(16Z+4Z^2)^{1/2}<9Z/4$ for large $Z$. Each nonzero summand requires $|\rho|>(b')^2$, $|\rho|>b^2$ or $|z|>Z$, respectively. This proves \eqref{by:block} with $R=Z$. Throughout the cylinder
\[
 \mathcal D=B_{3S}\times(-Z-w_Z,Z+w_Z)
\]
both cutoffs equal one because $w_Z<Z/2$. Thus even where the caps meet the transverse block the potential equals $V'(\rho)+P(\rho)+v_Z(z)$, preserving separation of variables in the Dirichlet problem.

\paragraph{Low transverse energies when $m=2$.}
The inner barrier lies entirely in $B_{b'}$, far inside the support radius of $V'$. By the definition of $D_{2,k}$ we have
\[
 S^{-\ell_k}=b^{-3D_{2,k}\ell_k}\le b^{-6}=o(S_0^{-2}).
\]
For all $\mu<S^{-\ell_k}$ we obtain an approximate solution of the planar equation supported in $B_{2S_0}$ for sources in $B_b$, with residual $\le C\ee^{-c b}$ times the source norm. Indeed let $u$ solve the Dirichlet equation with potential $qP$ on $B_{2S_0}$ and source $f$. Its form $q_D$ satisfies
\[
 q_D(w)\ge c S_0^{-2}\|w\|_2^2
             +(2kS_0)^{-1}\|\one_{\mathcal A}w\|_2^2,
 \qquad \mathcal A=\{5S_0/4<|\rho|<7S_0/4\},
\]
by using half of the Poincar\'e bound and half of the potential bound. Choose a radial Lipschitz $\Phi$ which is zero before $\mathcal A$, has slope $(4\sqrt{k S_0})^{-1}$ there and is constant afterwards. For $w=\ee^\Phi u$ the weighted identity is
\[
 q_D(w)-\mu\|w\|_2^2-\|w\nabla\Phi\|_2^2
     =\Re\langle w,f\rangle .
\]
Here $\Phi=0$ on the source support. As $\mu\le b^{-6}$, the left side controls $c' S_0^{-2}\|w\|_2^2+(4kS_0)^{-1}\|\one_{\mathcal A}w\|_2^2$ uniformly for large $b$. Consequently $\|w\|_2\le CS_0^2\|f\|_2$ and $\|w\nabla\Phi\|_2\le C S_0\|f\|_2$. The identity then gives $\|\nabla w\|_2\le C S_0\|f\|_2$ as well. Since $\ee^\Phi\nabla u=\nabla w-w\nabla\Phi$, a smooth cutoff $\theta$ after the annulus and before $2S_0$ with derivatives of order $j=1,2$ bounded by $C_j S_0^{-j}$ gives
\[
 \|[-\Delta_\rho,\theta]u\|_2
 \le C\ee^{-\sqrt{S_0/k}/8}
      ( S_0^{-1}\|\ee^\Phi\nabla u\|_2+S_0^{-2}\|w\|_2 )
 \le C'\ee^{-\sqrt{S_0/k}/8}\|f\|_2 .
\]
The zero extension of $\theta u$ is in $H^2$, and $V'$ vanishes throughout this smaller disk. This proves the claim uniformly down to $-\infty$.

\paragraph{Exclusions and transverse estimates.}
For the requested $B,T$ in dimension $m+1$ take
\[
 L=\lceil T+m+4\rceil,\qquad T'=2(T+3),\qquad B'=2(B+2L+3).
\]
Use the transverse assertion with $B',T'$ and the axial lemma with $L$. As in \cite[Proposition 4.3]{BY}, let $A,A^0$ denote the Dirichlet operators on $B_{3S}$ with potentials $q(V'+P),qV'$ respectively and $H_z$ the axial Dirichlet operator on $(-Z-w_Z,Z+w_Z)$ with potential $qv_Z$. Use the product sums $A+H_z$ and $A^0+H_z$ on $\mathcal D$, suppressing tensor identities. Their eigenbases are tensor products of Dirichlet eigenbases, with sums of eigenvalues. For instance, each product solves the weak Dirichlet equation with the summed eigenvalue, and completeness follows from Fubini's theorem. From $[0,k]$ exclude the union of three sets.
\begin{itemize}
\item the $Z^{-L}$ neighborhoods of both product spectra,
\item the transverse exceptional set translated by each eigenvalue of $H_z$ up to $k$,
\item the axial exceptional set translated by each eigenvalue of $A$ up to $k$.
\end{itemize}
All three exclusions have Borel graphs. Indeed the ordered Dirichlet eigenvalues vary continuously with $q$ and the translated exclusions are countable unions of inverse images of Borel sets under $(q,\lambda)\mapsto(q,\lambda-\epsilon(q))$ for the corresponding eigenvalue functions $\epsilon$. By comparison with the free Dirichlet operators the numbers of eigenvalues up to $k+1$ are at most $C S^m$ in the transverse disk and $C Z$ on the axis. The total excluded measure is at most
\[
 C\big(S^m Z^{1-L}+Z S^{-T'}\big)\le Z^{-T}
\]
for large $b$. Both product resolvents have norm at most $Z^L$ for every $\lambda\le k$ outside this set, since even for $\lambda<0$ the product operators have lower bound $c Z^{-2}$ by Poincar\'e.

Let $u=(A+H_z-\lambda)^{-1}f$ for $f$ supported in $B_b\subset\R^{m+1}$. In the axial eigenbasis, with eigenvalues $\epsilon_j$, each component solves
$u_j=(A-\mu_j)^{-1}f_j$, $\mu_j=\lambda-\epsilon_j$, and $f_j$ is supported in the transverse $B_b$. Both transverse resolvents have norm at most $Z^L$ by the product exclusions. On the collar $\mathcal O=\{9S/4<|\rho|<3S\}$ the transverse approximate inverse vanishes. Whenever the transverse assertion applies, let $v$ denote its approximate solution for $g$ supported in $B_{b'}$. The support and regularity place $v$ in the Dirichlet domain on $B_{3S}$ and give
\[
 \one_{\mathcal O}(A^0-\mu_j)^{-1}g
 =-\one_{\mathcal O}(A^0-\mu_j)^{-1}\big((A^0-\mu_j)v-g\big).
\]
This bounds the collar norm by $Z^L S^{-B'}\|g\|_2$. Now $u_j=(A^0-\mu_j)^{-1}(f_j-qPu_j)$ and $f_j-qPu_j$ has support in $B_{b'}$ and norm at most $(1+C Z^L)\|f_j\|_2$. Thus
\[
 \|u_j\|_{L^2(\mathcal O)}\le C Z^{2L} S^{-B'}\|f_j\|_2 .
\]
For $m=2$ and $\mu_j<S^{-\ell_k}$ compare instead directly with the low-energy approximate solution to get $C Z^L\ee^{-cb}\|f_j\|_2$ on the collar. These alternatives cover all $j$, including arbitrarily negative $\mu_j$, by the translated exclusions.

\paragraph{Cutting off the product resolvent.}
Use smooth radial $\Theta$ equal to one on $B_{5S/2}$ and supported in $B_{11S/4}$, and smooth $\zeta$ equal to one for $|z|\le Z+9w_Z/16$ and zero for $|z|\ge Z+11w_Z/16$. On a neighborhood of the transverse cutoff derivatives the homogeneous equation gives $\|\nabla u_j\|\le C_k\|u_j\|_{L^2(\mathcal O)}$. This follows by testing with the solution times a squared cutoff in $\mathcal O$, using $\mu_j\le k$ and nonnegativity. The derivatives of $\Theta$ cost $O(S^{-1})$ and $O(S^{-2})$. In the eigenbasis of $A$, for every eigenvalue $E_i$ the energy $\nu_i=\lambda-E_i$ is allowed in the axial inverse. The source component is supported in $(-b,b)$. By resolvent comparison the solution component on $Z+w_Z/2<|z|<Z+3w_Z/4$ has norm at most $C Z^{2L}\ee^{-c w_Z}$ times the corresponding source norm. The same localized estimate on the axis controls the derivative near the cutoff, where the derivatives of $\zeta$ are uniformly bounded. Parseval's identity separately in the two bases gives
\[
 \|[-\Delta,\Theta\zeta]u\|_2
 \le C\left(S^{-1}\big(Z^{2L}S^{-B'}+Z^L\ee^{-cb}\big)
                  + Z^{2L}\ee^{-c w_Z}\right)\|f\|_2 .
\]
Indeed the two commutators act on different coordinates, and each series converges in $L^2$ by the same estimate on partial sums. The first term uses $Z^{2L}S^{-B'}=Z^{-B-3}$. Both exponential terms are $o(Z^{-B})$, since $Z$ is a fixed power of $b$ for fixed $m,k$. This gives the required $Z^{-B}\|f\|_2$ bound for large $b$. Extend $\Theta\zeta u$ by zero. Its support is strictly inside $\mathcal D$ and inside $B_{9Z/4}$. It belongs to $H^2$ by the distributional equation, which gives boundedness of the map for each fixed choice of parameters. This proves the inductive assertion.

\subsection{Summing the finite blocks}\label{by:sum}

We check costs before choosing the scales. For every fixed derivative order $j$ and dimension $m$ the supremum of each derivative of $V_{m,b,k}$ through order $j$ is at most $C_{j,m}2^{-k}$ for $k\ge j$ and all sufficiently large $b$ depending on $k,m$. This follows by induction from the small periodic profiles, the vanishing lens bounds at fixed $k$, and the cutoffs in \eqref{by:finite}, whose derivatives of positive order have size $O_j(1)$. For the integral bounds use
\[
 \int_\R (|\rho|^2+z^2)^{(\sigma-m)/2}\dd z
    =c_{m,\sigma}|\rho|^{1-m+\sigma},\qquad \sigma<m-1.
\]
Consequently each derivative of the first term of \eqref{by:finite} costs at most a constant times the sum of the corresponding transverse costs through that order. The additional barrier $P$ when present contributes at most $C S_0^{1+\sigma-p}$. Each derivative of the axial cap term costs at most
\[
 C (\log Z)^2 S^m Z^{\sigma-m}
   = C (\log Z)^2 Z^{\sigma-m/2}
\]
because its support has volume $O(S^m w_Z)$ at distances comparable to $Z$.

For clarity, exhaust the pairs in \eqref{by:cost} by compact sets
\[
 \mathcal C_i=\{1+1/i\le p\le i,\quad 0\le\sigma\le\min(p-1,1/2)-1/i\},
 \qquad i\ge2.
\]
For each $i$ and all sufficiently large $k$ both exponents in \eqref{by:exps} are uniformly negative on $\mathcal C_i$. For a bound uniform near $p=3/2$ use $\int_1^2v^{p-1/2}\dd t\le (1+A)^{(p-3/2)_+}\int_1^2v\dd t$. Thus, for each such $k$, all the costs through order $i$ tend to zero at least as a negative power of $b$ uniformly on $\mathcal C_i$ in each fixed dimension. The exponents just estimated for $P$ and the caps are also uniformly negative.

Fix the desired dimension $d$. Write $P_k=a_{d,k}$ and choose
\[
 \alpha_k=d+k+1,\quad \beta_k=2\alpha_{k+1}(P_{k+1}+4),\quad
 T'_k=2\beta_k+4\alpha_k+10.
\]
Choose thresholds $T_k\to\infty$, strictly increasing and satisfying $T_{k+2}>3T_{k+1}^{P_k}$. For all $b\ge T_k$ impose the following requirements.
\begin{itemize}
\item The block assertion in dimension $d$ holds with orders $B=\beta_k$, $T=T'_k$, and $R=b^{P_k}$ satisfies $R\ge3^{P_{k+1}}$ and $R^{-\ell_k}\le1/k$.
\item The supremum bounds through order $k$ hold. For every $2\le i\le k$ with the two planar exponents uniformly negative on $\mathcal C_i$, all costs on $\mathcal C_i$ through order $i$ are at most $1/\log b$.
\end{itemize}
There are only finitely many uniform estimates at each fixed $k$, so these thresholds can be chosen successively.

Starting with $b_1\ge T_1$ sufficiently large, put
\[
 k_j=\max\{k:T_k\le b_j\},\qquad R_j=b_j^{P_{k_j}},\qquad b_{j+1}=3R_j,
 \qquad U=\sum_j V_{d,b_j,k_j}.
\]
The supports are disjoint by \eqref{by:block}. We have $k_j\to\infty$ and $k_{j+1}\le k_j+1$ by the threshold condition. The sum is smooth, all derivatives vanish at infinity, and $\sum_j(\log b_j)^{-1}<\infty$ proves \eqref{by:cost} for $U$. On each compact interval in $(0,\infty)$ the block assertion applies for all sufficiently late stages with summable exceptional measures. Taking $k=k_j$ gives
\[
 R_{j+1}\le (3R_j)^{P_{k+1}}\le R_j^{P_{k+1}+1},
 \qquad \beta_k\ge 2\alpha_k+2(P_{k+1}+1)\alpha_{k+1} .
\]
Thus Theorem~\ref{avg} applies with $U_j=V_{d,b_j,k_j}$, growth power $P_{k+1}+1$, spectral exclusion exponent $\alpha_k$ and residual order $\beta_k$ at this stage (the next ceiling is at most $k+1$). The intervals $J_{k_j}$ and $[R_j^{-\ell_{k_j}},k_j]$ eventually contain any prescribed compact positive coupling and energy windows. In part (ii) use any nonzero real $c\in C_c^\infty$ and a list containing $D=0$. Choose $t>0$ in the full-measure set for the given list and $\mathcal Q$. This yields the assertions on $(0,\infty)$ for $V=U+t c^2$. For the carrier at every coupling apply part (i) with $D+qt c^2$ in place of $D$.

For $D=0$, nonnegativity excludes negative spectrum and a zero eigenfunction. Balls of radius $R_j$ centered at $5R_j e_1$ avoid $U$ for large $j$, since the next block starts beyond $b_{j+1}^2$. Cutoff plane waves in these balls give the full essential spectrum $[0,\infty)$. Finally $V_a(x)=a V(\sqrt a\,x)$ scales the operator by $a$ up to unitary equivalence. For a prescribed list of perturbations fix $a$ before choosing $t$, and use $a^{-1} D(\cdot/\sqrt a)$ in the list before scaling. We may choose $0<t<1$, so uniform bounds for the given finite list of norms and integrals are available before this choice. The cost of $\partial^\beta V_a$ scales by $a^{p(1+|\beta|/2)-(1+\sigma)/2}$ and its supremum by $a^{1+|\beta|/2}$. These exponents are positive in the asserted range. This proves Theorem~\ref{by:result}.

%% file: evolution.tex
\section{Concentration in Denisov's angular evolution}\label{angular}
\newcommand{\ii}{\mathrm i}
\newcommand{\eps}{\varepsilon}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\logm}{\log^-}
This appendix concerns a time-dependent problem. Here $r=1+t$ is a time variable and $k$ denotes the dispersion parameter.

On $\T=\R/(2\pi\mathbb Z)$ use probability measure $\dd\mu=\dd\theta/(2\pi)$, write
$\av{h}=\int_\T h\dd\mu$, and put $r=1+t$. Consider
\begin{equation}\label{model}
 \ii u_t=\frac{k}{r^2}u_{\theta\theta}+qV(t,\theta)u,\qquad
 t\ge0,\quad u(0)=f\in L^2(\T),\quad k,q\in\R .
\end{equation}
All potentials in this appendix are real and smooth. Norms without a specified domain are angular.
Denisov \cite[\S7, (11), pp.~9--10]{survey} considers $q=1$ and
$|V|\lesssim r^{-\gamma}$, $1/2<\gamma<1$. He asks how much the solution can concentrate in angle and suggests three possible bounds for typical $k$. We give a single example in which all three fail. The argument extends to closed manifolds. We also obtain a sharp criterion for decreasing envelopes in Section~\ref{envelope}.

\begin{theorem}\label{neg}
Fix any Borel $G:[1,\infty)\to[1,\infty)$ tending to infinity. There is a smooth $V\ge0$ such that
\begin{align}
 r\|V(t)\|_\infty&\longrightarrow0,\qquad
 \int_0^\infty \big(r\|V(t)\|_\infty\big)^p\frac{\dd t}{r}<\infty\quad(p>2),\label{int1}\\
 \int_0^\infty\frac{(r\|V(t)\|_\infty)^p}{G(r)}\frac{\dd t}{r}&<\infty \quad(p\ge1),
 \qquad \int_0^\infty r\|V(t)\|_2^2\dd t=\infty.\label{int2}
\end{align}
For every $kq\ne0$ and every $f\in L^2(\T)$,
\begin{equation}\label{collapse}
             \lim_{t\to\infty}\|u(t)\|_1=0 .
\end{equation}
The convergence is locally uniform in $(k,q)$ with $kq\ne0$ for fixed $f$.
\end{theorem}

For $f\ne0$ the $L^2$ norm is constant and positive. Thus, for every $p>2$ and $0<\delta<1$,
\[
 \|u(t)\|_p\longrightarrow\infty,\qquad
 \av{\log|u(t)|}\longrightarrow-\infty,\qquad
 \inf_{\mu(E)>\delta}\int_E |u(t)|^2\dd\mu\longrightarrow0 .
\]
These follow by interpolation, Jensen's inequality, and taking $E=\{|u|\le1\}$, whose complement has measure at most $\|u\|_1$. Norms and logarithms here may take extended values. Even $f=1$ gives all three conclusions. For $f\in H^1$ our example has $\|u_\theta(t)\|_2=o(\sqrt r)$, so this phenomenon is compatible with the scaled Sobolev bound discussed in \cite[\S5]{denGeneric}.

\begin{theorem}\label{pos}
Suppose $\int_0^\infty\av{\min\{|V|,r|V|^2\}}\dd t<\infty$.
For any fixed $f\ne0$, $q\in\R$, and prescribed sequence $T_j\to\infty$,
\[
           \limsup_{j\to\infty}\|u(T_j)\|_1>0
                   \qquad\text{for almost every }k\in\R .
\]
\end{theorem}
In particular $\int_0^\infty r\|V(t)\|_2^2\dd t<\infty$ rules out \eqref{collapse} on a positive-measure set of $k$ at fixed $q,f\ne0$. The conclusion allows exceptional parameters and gives no positive lower bound for the limit inferior.

\subsection{Small pulses at increasing frequencies}

On finite time intervals the free propagator from $a$ to $b\ge a$ acts on Fourier mode $\ell$ by multiplication by
$\exp(\ii k\ell^2\int_a^b r^{-2}\dd t)$. Duhamel iteration therefore gives unique solutions in $C_tL^2$ and preserves smooth data. Indeed multiplication by $V$ is bounded on each integer-order Sobolev space on any such interval, and the iterated time integrals have factorial denominators. For real $k$ the norm is conserved by differentiation and density, and reversal on a finite interval gives unitarity.

\paragraph{Two pulse shapes.}
Choose a nonzero nonnegative $h_0\in C_c^\infty(1,2)$ and set
\[
 S_0(k)=\int_1^2 h_0(x)\sin(kx)\dd x .
\]
It is entire with $S_0'(0)>0$. Its real zero set is countable. Pick $a>0$ close enough to $1$ that $h_1(x)=a^{-1}h_0(x/a)$ has support in $(1,2)$, avoiding all ratios of nonzero real zeros. Then $S_1(k)=S_0(ak)$, so $S_0,S_1$ have no common real zero except $0$.

Let $\eps_j=j^{-1/2}$, $j\ge1$, and let $h^{(j)}$ alternate between the two shapes. Choose integers $m_0=1$, $m_j\ge(j+1)^2m_{j-1}$ so large that $G(r)\ge j^2$ for all $r\ge m_j^2/2$. Define
\begin{equation}\label{V}
 V(t,\theta)=\sum_{j\ge1}\eps_j\frac{m_j^2}{r^2}
 h^{(j)}(m_j^2/r)\big(1-\cos(m_j\theta)\big) .
\end{equation}
The disjoint supports lie in $m_j^2/2<r<m_j^2$. The sum is locally finite. On each support $r\|V\|_\infty\le C\eps_j$ and its length in $\log r$ is at most $\log 2$. This gives \eqref{int1} and the finite integral in \eqref{int2}. The contribution to the last integral in \eqref{int2} is exactly
$\tfrac32\eps_j^2\int_1^2 x h^{(j)}(x)^2\dd x$ by $x=m_j^2/r$, proving divergence.

\paragraph{Evolution of a constant on one period.}
For either shape $h$ and $0\le\eps\le1$ let $w$ solve
\[
 \ii w_s=k w_{yy}+q\eps h(2-s)(1-\cos y)w,\qquad
 w(0,y)=1,\qquad 0\le s\le2 .
\]
Fix a compact set $K\subset\{(k,q):kq\ne0\}$ throughout the construction estimates. For real $(k,q)\in K$ we have $\|w(s)\|_2=1$ and a uniform $H^2$ bound by Duhamel iteration, hence uniform bounds on $w,w_y$ in the supremum norm. The linear term of that same iteration gives, uniformly in $s,y$,
\[
 w(s,y)=1-\ii q\eps \int_0^s h(2-b)
 \big(1-\ee^{\ii k(s-b)}\cos y\big)\dd b+O_K(\eps^2).
\]
The remainder estimate follows by summing the terms of order at least two in $H^2$. At $s=2$ this gives
\begin{equation}\label{first}
 |w(2,y)|=1-q\eps S_h(k)\cos y+O_K(\eps^2),
 \qquad S_h(k)=\int_1^2 h(x)\sin(kx)\dd x .
\end{equation}
The coefficient of $\eps$ at general $s$ differs from its value at $2$ by $O_K(2-s)$.

\paragraph{Loss in the first moment.}
Since $\|w(s)\|_2=1$,
\[
  1-\|w(s)\|_1=\tfrac12\big\||w(s)|-1\big\|_2^2\ge0 .
\]
Write $w_j$ for the solution with $h=h^{(j)}$ and $\eps=\eps_j$. Put
$s_j=2-2m_j^2/m_{j+1}^2\to2$ and $\rho_j=\|w_j(s_j)\|_1$.
By compactness, $\min_K |q|\max(|S_0(k)|,|S_1(k)|)>0$ when $K$ is nonempty. For every pair $j=2l-1,2l$ and every $(k,q)\in K$, one of the two first-order coefficients in \eqref{first} has norm bounded below by the same positive constant. The choice may depend on $(k,q)$. Hence for some $c_K>0$ and all sufficiently large $l$,
\begin{equation}\label{decay}
   \rho_{2l-1}\rho_{2l}\le1-c_K/l,\qquad 0\le\rho_j\le1 .
\end{equation}

\paragraph{A slowly varying input.}
First let $f$ be smooth. Put $t_j=m_j^2/2-1$ and $b_j=u(t_j)$. Uniformly for $(k,q)\in K$,
\begin{equation}\label{bnd}
 \|b_j'\|_2\le C_{K,f} m_{j-1},\qquad \|b_j''\|_2\le C_{K,f}m_{j-1}^2 .
\end{equation}
Indeed, on the $i$th pulse $\int\|\partial_\theta^a V\|_\infty\dd t\le C\eps_i m_i^a$ for $a=1,2$. Differentiation of \eqref{model} and unitarity bound the first derivative by
$\|f'\|_2+|q|\|f\|_2\int\|V_\theta\|_\infty\dd t$. For the second derivative the two forcing terms are $qV_{\theta\theta}u$ and $2qV_\theta u_\theta$. Summing the resulting bounds and using geometric growth gives \eqref{bnd}. The same first-derivative estimate through pulse $j$ gives $O_{K,f}(1+\sum_{i\le j}\eps_i m_i)=o(m_j)$ since $\eps_i\to0$. This proves the claimed $o(\sqrt r)$ estimate for $H^1$ data by approximation.

On $[t_j,t_{j+1}]$ set $s=2-m_j^2/r$. Then $0\le s\le s_j$ and the equation becomes
\[
 \ii u_s=k m_j^{-2}u_{\theta\theta}
       +q\eps_j h^{(j)}(2-s)(1-\cos(m_j\theta))u .
\]
Use the approximation $b_j(\theta)w_j(s,m_j\theta)$, exact at $s=0$. The only uncancelled terms are
$-k m_j^{-2}b_j''w_j-2k m_j^{-1}b_j'(w_j)_y$.
The uniform bounds on $w_j,(w_j)_y$ and \eqref{bnd} give by unitarity
\[
 \sup_{t_j\le t\le t_{j+1}}
 \|u(t)-b_j(\cdot)w_j(s,m_j\cdot)\|_2
 \le C_{K,f}\,m_{j-1}/m_j .
\]
To average the product, take the periodic primitive of $|w_j(s,y)|-\|w_j(s)\|_1$ vanishing at $0$. Its supremum is uniformly bounded. Integrating by parts against $|b_j|$ thus gives
\[
 \left|\|b_j(\cdot)w_j(s,m_j\cdot)\|_1-
                \|b_j\|_1\|w_j(s)\|_1\right|
 \le C\,m_j^{-1}\|b_j'\|_1 .
\]

Put $B_j=\|b_j\|_1$ and $d_j=C_{K,f}m_{j-1}/m_j$ with a sufficiently large constant. We have
\[
  B_{j+1}\le \rho_j B_j+d_j,\qquad
  \sup_{t_j\le t\le t_{j+1}}\|u(t)\|_1\le B_j+d_j,\qquad
  \sum_j d_j<\infty .
\]
The product of the $\rho_j$ from any fixed index tends uniformly to zero by \eqref{decay}. Iterating from that index bounds the limiting supremum by the corresponding tail of $\sum d_j$. This proves \eqref{collapse}, uniformly on $K$. Unitarity and $\|h\|_1\le\|h\|_2$ extend the result to all $f\in L^2$ and complete the proof of Theorem~\ref{neg}.

\subsection{A converse by continuation in the dispersion parameter}

We prove Theorem~\ref{pos}. Normalize $\|f\|_2=1$ and choose a smooth $g$ with $\|g\|_2=1$ and $\|f-g\|_2<1/8$. Write $M=\|g\|_\infty$.
For $\Im k\ge0$ the free Fourier multipliers have modulus at most one. For each fixed time the solution is continuous in the closed upper half-plane and holomorphic in its interior as an $L^2$ vector. This follows by truncating the Fourier series for free propagation on fixed vectors, then using Duhamel iteration with locally uniform convergence. The $L^2$ norm is nonincreasing by the energy identity. All these assertions also hold with finitely many time jumps of the smooth coefficients, by composition.

\paragraph{An estimate at $k=\ii\lambda$, $\lambda>0$.}
For a smooth datum $g$ the equation is now
\[
 v_t=\lambda r^{-2} v_{\theta\theta}-\ii q Vv .
\]
Its evolution is contractive on $L^\infty$ and $L^1$. Indeed the imaginary term contributes zero to the time derivative of $(|v|^2+\delta^2)^{1/2}$, and convexity makes this quantity a subsolution of the heat equation. Use the maximum principle or integrate in $\theta$, then let $\delta\downarrow0$.

For $m>0$ let $W=V$ up to time $m$, and afterwards put
$W=V\chi(rV)$ with a smooth $0\le\chi\le1$ equal to $1$ on $[-1,1]$ and zero outside $[-2,2]$. If
$\eta_m=\int_m^\infty\av{\min\{|V|,r|V|^2\}}\dd t$, then
\[
 \int_m^\infty r\|W(t)\|_2^2\dd t\le 2\eta_m,\qquad
 \int_m^\infty \|V(t)-W(t)\|_1\dd t\le\eta_m .
\]
Use $v$ for the solution from $g$ with $W$ and $v_0$ for that with $V$, both at $\ii\lambda$. For every $T\ge m$ the $L^1$ contraction and Duhamel's formula give
\begin{equation}\label{comp}
 \|v_0(T)-v(T)\|_1\le |q| M\eta_m,\qquad
 \|v_0(T)\|_\infty,\ \|v(T)\|_\infty\le M .
\end{equation}

Set $D=\|v_\theta\|_2^2$. Multiplying the equation with $W$ on $[m,T]$ by $r\overline{v_t}$ and taking the integrated real part gives
\[
 r\|v_t\|_2^2+\frac{\lambda}{2r}D'
     =-\Re\av{\ii q rWv\overline{v_t}}
     \le \frac r2\|v_t\|_2^2+\frac{q^2 M^2r}2\|W\|_2^2 .
\]
Integrating by parts in $t$, and using the norm identity, yields
\[
 \|v(m)\|_2^2-\|v(T)\|_2^2
   = 2\lambda\int_m^T\frac{D}{r^2}\dd t
   \le \frac{2\lambda D(m)}{1+m}+4q^2 M^2\eta_m .
\]
For fixed $m$, $D(t)$ on $[0,m]$ stays bounded independently of $\lambda$ by the differentiated equation and $L^2$ contraction, as in \eqref{bnd}. Thus $\|v(m)\|_2^2\to1$ as $\lambda\downarrow0$. Also
$|\|v_0(T)\|_2^2-\|v(T)\|_2^2|\le2|q| M^2\eta_m$ by \eqref{comp}. Taking $m$ large and then $\lambda$ small ensures
$\|v_0(T)\|_2^2\ge3/4$ for every $T\ge m$.

\paragraph{Return to real $k$.}
Let $u_f(T,k)$ denote the solution with the original $V$ and datum $f$. For each $T\ge m$ fix the test vector $v_0(T)$ at the chosen $\ii\lambda$ and put
\[
 F_T(k)=M^{-1}\av{u_f(T,k)\overline{v_0(T)}} .
\]
It is bounded by $1$ on the closed upper half-plane and holomorphic inside, with $|F_T(\ii\lambda)|\ge(3/4-1/8)/M$ by $L^2$ contraction. For real $k$, $|F_T(k)|\le\|u_f(T,k)\|_1$. Hence
\[
 \int_\R \logm\|u_f(T,k)\|_1\,
       \frac{\lambda\dd k}{\pi(k^2+\lambda^2)}
       \le \log(8M/5),\qquad \logm x=\max(0,-\log x).
\]
Indeed use the submean inequality for $\log|F_T|$ after mapping the disc to the upper half-plane by $z\mapsto\ii\lambda(1+z)/(1-z)$, and Fatou's lemma for the negative logarithm as the radius increases to one. Another application of Fatou along $T_j$ proves Theorem~\ref{pos}.

\subsection{Other angular manifolds}

Theorems~\ref{neg} and \ref{pos} extend to any closed smooth Riemannian manifold $X$ of positive dimension, including every sphere. Use normalized volume, the nonpositive Laplace--Beltrami operator $\Delta_X$ in place of $\partial_{\theta\theta}$, and the Riemannian gradient for first derivatives. The proof of Theorem~\ref{pos} is unchanged by the spectral expansion of $\Delta_X$ and integration by parts. We detail how to retain a single potential for all data in Theorem~\ref{neg}.

Choose a finite open cover admitting smooth real functions $\phi_\alpha$ with $|\nabla\phi_\alpha|=1$ on the respective patches. Locally one can use distance from a nearby point in a normal neighborhood away from that point. On pulse $j$, replace $1-\cos(m_j\theta)$ in \eqref{V} by
\[
 P_j=\sum_\alpha\chi_\alpha(1-\cos(m_j\phi_\alpha)),
 \qquad 0\le\chi_\alpha\le1 .
\]
The smooth cutoffs have disjoint compact supports inside the patches and satisfy
$\operatorname{vol}\{\sum_\alpha\chi_\alpha<1\}\le\delta_j$. Indeed, partition the space into measurable pieces assigned to the first covering patch, take compact subsets by inner regularity, and then choose disjoint neighborhoods. Both $\delta_j$ and the cutoffs may depend on $j$.

At each step treat the first $j$ members of a dense list of smooth data and $1/j\le |k|,|q|\le j$. Their input functions $b_j$ have a common bound in $C^2$ independent of $m_j$ before this frequency is chosen. After the preceding pulse the free evolution preserves every Sobolev norm defined by $1-\Delta_X$, and the earlier finite interval has smooth coefficients. On $0\le s\le s_j$ use
\[
 b_j\left[1+\sum_\alpha\chi_\alpha
             \big(w_j(s,m_j\phi_\alpha)-1\big)\right] .
\]
The initial value is exact. The terms with two derivatives on the fast argument cancel by $|\nabla\phi_\alpha|=1$. The product rule leaves $O_j(m_j^{-1})$ in $L^2$, with constants allowed to depend on the cutoffs, and an error bounded by $C_j\sqrt{\delta_j}$ with $C_j$ independent of the cutoffs. The latter comes from the discrepancy between the interpolated and full profiles. Up to sign the term on a patch is
\[
 q\eps_j h^{(j)}(2-s)b_j\chi_\alpha(1-\chi_\alpha)
 (1-\cos(m_j\phi_\alpha))(w_j-1).
\]
Its support lies where $0<\chi_\alpha<1$. To estimate the first moment replace the modulus of the interpolation by $\sum_\alpha\chi_\alpha|w_j(s,m_j\phi_\alpha)|$, at cost $O_j(\delta_j)$ independent of cutoff derivatives. For the same periodic primitive $F$ use
\[
 \operatorname{div}\big(F(m_j\phi_\alpha)\nabla\phi_\alpha\big)
  =m_j F'(m_j\phi_\alpha)+ F(m_j\phi_\alpha)\Delta_X\phi_\alpha .
\]
Testing against $\chi_\alpha|b_j|$ gives averaging error $O_j(m_j^{-1})$. Thus choosing $\delta_j$ small and then $m_j$ large gives the two inequalities for $B_j$ with $d_j=2^{-j}$ for the indicated data and parameters, independently of the next frequency.

The same averaging gives $\|P_j\|_2^2=\tfrac32\sum_\alpha\|\chi_\alpha\|_2^2+O_j(m_j^{-1})$, bounded below uniformly by taking $\delta_j<1/4$ and $m_j$ large. Require also $m_j>\max_\alpha\|\nabla\chi_\alpha\|_\infty$, so $\|\nabla P_j\|_\infty\le C m_j$. The integral estimates follow. For the gradient, differentiating the Dirichlet integral for real $k$ gives
\[
  \left|\partial_t\|\nabla u\|_2^2\right|
   \le 2|q|\,\|\nabla u\|_2\,\|\nabla V\|_\infty\,\|f\|_2 ,
\]
since the free term and the undifferentiated real potential make zero contribution. This gives the earlier first-derivative estimate. Iteration and density finish the proof.

\subsection{A sharp bound for decreasing envelopes}\label{envelope}

\begin{theorem}\label{envel}
On the circle or any closed smooth Riemannian manifold of positive dimension, let $H(r)>0$ be nonincreasing on $[1,\infty)$ and tend to zero. There exists a smooth nonnegative potential with
\[
 r\|V(t)\|_\infty\le H(r),\qquad
 \|u(t)\|_1\longrightarrow0
 \quad\text{for every } f\in L^2\text{ and every }kq\ne0
\]
if and only if $\int_1^\infty H(r)^2\dd r/r=\infty$. The convergence can be taken locally uniform in $(k,q)$ with $kq\ne0$ for fixed $f$.
\end{theorem}

For example, collapse occurs for the envelope $H(r)=[\log(\ee+r)\log\log(\ee^{\ee}+r)]^{-1/2}$. For necessity observe that $\int_0^\infty r\|V(t)\|_2^2\dd t\le\int_1^\infty H(r)^2\dd r/r$. If this is finite, Theorem~\ref{pos} with any nonzero datum and $q=1$ contradicts the asserted convergence. For sufficiency, widely spaced pulses must be chosen without losing the divergence of the square integral. We compare successive solutions by evolving them freely to infinite time after each pulse.

\begin{proof}
Use finitely many patches and local phases $\phi_\alpha$ with $|\nabla\phi_\alpha|=1$ as above. Fix smooth $0\le\chi_\alpha\le1$ compactly supported in the corresponding patches, with $\sum_{\alpha=1}^P\chi_\alpha^2\ge1$. This can be done by taking the cutoffs equal to one on a smaller open cover. In each group of $2P$ consecutive pulses use each patch twice, once for each shape $h_0,h_1$. Only one patch is used at a time. For pulse $j$ on patch $\alpha$ with shape $h$, set
\[
 V_j(t,x)=\eps_j\frac{m_j^2}{r^2} h(m_j^2/r)
                 \chi_\alpha(x)(1-\cos(m_j\phi_\alpha(x))),
 \qquad V=\sum_j V_j ,
\]
with zero extension off the patch.

\paragraph{Choice of frequencies.}
Choose integers $m_0=1$, $m_j=2^{n_j}$ with successive ratios at least four and tending to infinity. In each group $g$, take the same amplitude $\eps_j=e_g=c H(m_{j_{\rm last}}^2)$, where $j_{\rm last}$ is its last index and $0<4c\max_i\|h_i\|_\infty\le1$. This gives the envelope by monotonicity. We require successive finite collections of whole groups, indexed by $s=1,2,\ldots$, satisfying
\[
 1\le\sum_{g\text{ in collection }s} e_g^2\le2,\qquad e_g\le 2^{-s}.
\]
Indeed $\sum_n H(4^n)^2=\infty$ by comparison with the integral. The same holds on every infinite arithmetic progression of positive step by monotonicity. In collection $s$ take the $n_j$ with step $s+1$, starting sufficiently far beyond the preceding collection to ensure the amplitude restriction and at least this step across the join. Stop at the first whole group reaching unit square sum. The indices of the last pulses form an arithmetic progression within this choice, so each collection ends after finitely many groups. The time supports are disjoint, and the sum is smooth and locally finite.

\paragraph{Free evolution to the endpoint.}
Normalize $\|f\|_2=1$ and first assume $f$ smooth. Fix a compact parameter set $K$ as in the first proof. Write $t_j=m_j^2/2-1$ and let $b_j(t)$ be the free solution from $u(t_j)$, for all $t\ge t_j$. Its limit $b_j^*$ in $L^2$ exists by spectral expansion since $\int_{t_j}^\infty r^{-2}\dd t<\infty$. Put $B_j=\|b_j^*\|_1$ and
\[
 D_j=1+\|\nabla u(t_j)\|_2
   \le C_{K,f}\left(1+\sum_{i<j}\eps_i m_i\right)
\]
by the gradient estimate above. The free evolution preserves this gradient norm. The spectral inequality $|\ee^{\ii y}-1|\le 2\sqrt{|y|}$ and Duhamel's formula give
\begin{align}
 \|b_{j+1}^*-b_j^*\|_2&\le C_K\eps_j,\label{env:adj}\\
 \sup_{t_j\le t\le t_{j+1}}\|u(t)-b_j^*\|_2
   &\le C_K(\eps_j+D_j/m_j)=o(1).\label{env:cont}
\end{align}
Indeed after pulse $j$ and before pulse $j+1$ the solution is free. The first comparison uses the unitary free evolution from $t_{j+1}$ to its limiting time, and $D_j/m_j\to0$ by the ratios of frequencies.

Let $w(s,y;e)$ be the one-period solution above with amplitude $e$ and the shape used on pulse $j$. For small $e\ge0$, uniformly on $K$, $w-1=O_K(e)$ with its first two $y$ derivatives, and the first two $e$ derivatives with the same spatial derivatives are bounded. This follows by the same Duhamel series in $H^4$. Continue pulse $j$ without any later potential, using $s=2-m_j^2/r$ through $s=2$. Its exact solution at that endpoint is $b_{j+1}^*$. Approximate it during this evolution by
\[
 b_j(t,x)\, w\big(s,m_j\phi_\alpha(x);\eps_j\chi_\alpha(x)\big).
\]
The multiplier is one off the patch. The free equation cancels all terms with two derivatives on $b_j$. The two derivatives on the fast argument cancel by $|\nabla\phi_\alpha|=1$. The remaining product terms, including derivatives of $\chi_\alpha$, have $L^2$ norm at most $C_K\eps_j D_j/m_j$ in the $s$ equation. This follows from the factor $m_j^{-2}$ in front of $\Delta_X$, with at most one remaining factor $m_j$ from differentiation. Unitarity gives the same order of error at $s=2$.

Put $\rho_j(x)=\|w(2,\cdot\,;\eps_j\chi_\alpha(x))\|_1$, using the normalized circle norm. We obtain
\begin{equation}\label{env:loss}
 B_{j+1}\le\int_X |b_j^*|\rho_j\dd\mu+C_K\eps_jD_j/m_j .
\end{equation}
For averaging, take the periodic primitive in $y$ of $|w(2,y;\eps_j\chi_\alpha(x))|-\rho_j(x)$. With zero value at $y=0$, the primitive and its $x$ derivatives are $O_K(\eps_j)$, since $|w|\ge1/2$ for all late pulses. Apply the chain rule at $y=m_j\phi_\alpha(x)$ along $\nabla\phi_\alpha$ and integrate by parts against $|b_j^*|$. The resulting error is at most $C_K\eps_jD_j/m_j$, as claimed.

\paragraph{Summing the loss.}
Always $\rho_j\le1$. By \eqref{first} and the identity for $1-\|w\|_1$, at least one pulse in each patch pair satisfies $\rho_j(x)\le1-c_K e_g^2\chi_\alpha(x)^2$ for all $x$ in every sufficiently late group, pointwise in the parameters with uniform $c_K>0$. This uses the Taylor estimate at the actual amplitude $e_g\chi_\alpha(x)$. Denote $B_j$ at the start of group $g$ by $B^{(g)}$. Using \eqref{env:adj} to replace the input in the loss term by the group input costs $O_K(e_g^3)$. Summing \eqref{env:loss} over the group and using the cover gives
\[
 B^{(g+1)}\le(1-c_K e_g^2)B^{(g)}
     +C_K\left(e_g^3+\sum_{j\text{ in }g}\eps_jD_j/m_j\right).
\]

The sum of these errors over collection $s$ tends to zero. For its indices $J\le j\le L$ let $\delta=\sup_{j\ge J}m_{j-1}/m_j\to0$. Terms with $i<J$ and the constant in $D_j$ cost $O_{K,f}(\delta)$ by geometric summation. The other terms satisfy
\[
 \sum_{J\le i<j\le L}\eps_j\eps_i\frac{m_i}{m_j}
 \le \sum_{J\le i<j\le L}\frac{\eps_i^2+\eps_j^2}{2}\delta^{j-i}
 \le C\delta\sum_{j=J}^L\eps_j^2\le C_P\delta .
\]
The cubic errors sum to $O_K(2^{-s})$. Across one collection the product of contraction factors is at most $\ee^{-c_K}$, so the norms at the starts of collections tend uniformly to zero. Inside a collection they can increase by at most the total errors, with \eqref{env:adj} for incomplete groups. Thus $B_j\to0$. Equation \eqref{env:cont} and density complete the proof.
\end{proof}

\subsection{Relation to angular evolution estimates}

The question in \cite{survey} concerns concentration in the angular variable for the evolution \eqref{model}. The conclusions here concern this evolution alone. In particular they imply no spectral assertion for a stationary Schr\"odinger operator. Denisov \cite{denGeneric,local} also studies Fourier localization and growth of the scaled Sobolev norms. In \cite[Theorem~2.2]{local} the oscillatory case requires a bound on an angular primitive. After subtracting the mean in \eqref{V}, the primitive of $rV$ at a pulse maximum has oscillation comparable to $\eps_j/m_j$, too large for the required $O(r^{-\gamma})$ with $\gamma>3/4$.

Denisov's wave packet estimates \cite[Theorem~1.3]{packets} apply on finite intervals with additional frequency restrictions. The analytic continuation and multiplier in the converse are related to the arguments for hyperbolic pencils in \cite[Theorem~3.2]{Pencils}.

Siraji \cite{Siraji} uses angular cosine masks, free propagation and widely separated frequencies for concentration. Paper~I's proposition on uniform Riesz concentration treats a finite zonal input space at a reference parameter, with reverse refocusing. Paper~II extends the finite space result to general smooth frames on the sphere and discusses the angular scale $R^{-1/2}$ on distant shells. Here the two profiles give a nonzero first variation for every nonzero $k$, at $q\ne0$, on at least one pulse in each pair. The summable error in the first moment makes it possible to use a single infinite evolution and all times. No refocusing is needed.

%% file: references.tex
\section*{Use of AI tools.}
\addcontentsline{toc}{section}{Use of AI tools}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra. The author is responsible for the content.

\clearpage
\begingroup\small\raggedright
\phantomsection
\endgroup